\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,microtype}
\usepackage[paper=a4paper,left=27.5mm,right=27.5mm,top=27mm,bottom=29mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{booktabs,xcolor,fancyhdr,enumitem}
\definecolor{ink}{RGB}{21,52,79}
\definecolor{ocean}{RGB}{6,99,107}
\usepackage{titlesec,aliascnt}
\usepackage[bookmarksnumbered=true,colorlinks=true,allcolors=ocean,
pdftitle={Tensor recognition for finite simple groups of type ²A},
pdfsubject={Complex fusion categories with the character ring of a finite simple unitary group},
pdfauthor={S\'ebastien Palcoux},
pdfkeywords={fusion categories, character rings, Drinfeld centers, cyclic Sylow subgroups, projective special unitary groups}]{hyperref}
\usepackage{bookmark}
\usepackage[capitalize,noabbrev]{cleveref}
\usepackage{needspace}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{ocean}{\thesection}}{0.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{0.65em}{}
\titleformat{\subsubsection}{\normalsize\bfseries\color{ink}}{\thesubsubsection}{0.65em}{}
\newtheoremstyle{mainth}{9pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{mainth}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}
\newtheorem{corollary}[corollary]{Corollary}
\aliascntresetthe{corollary}
\newtheorem*{mainthm}{Main theorem}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}
\newtheorem{remark}[remark]{Remark}
\aliascntresetthe{remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Rep}{Rep}

\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}

\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\stage}[1]{\par\medskip\noindent{\bfseries\color{ocean}#1.}\enspace}
\setlist[enumerate]{itemsep=3pt,topsep=4pt,parsep=1pt}
\hypersetup{bookmarksdepth=2}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\PSU}{PSU}
\DeclareMathOperator{\GU}{GU}

\newcommand{\FF}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\Aref}[1]{\cite[#1]{A}}
\titleformat{\part}[display]{\bfseries\Large\color{ink}}{\normalsize\color{ocean} PART \thepart}{0.35em}{}
\titlespacing*{\part}{0pt}{0pt}{4pt}
\title{\color{ink}Tensor recognition for\\finite simple groups of type \({}^2A\)}
\author{S\'ebastien Palcoux}
\date{\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}
\begin{document}

\pdfbookmark[0]{Title and abstract}{title-page}
\maketitle
\begin{abstract}
Let \(n\ge3\) and let \(q\) be a prime power with \((n,q)\ne(3,2)\).
We prove that every complex fusion category whose Grothendieck
ring is isomorphic as a based ring to the complex character ring
of \(\mathrm{PSU}_n(q)\) is tensor equivalent to
\(\mathrm{Rep}_{\mathbb C}(\mathrm{PSU}_n(q))\).
We extend the cyclic Sylow methods for projective special
linear groups to even normalizer indices and determine the
interaction of two primes in a cyclic centralizer. For the unitary
groups, a transvection class sum gives signed coordinates via the
content formula at \(-q\). Interpolation recovers their signs.
For composite cycle lengths we compare the moments for a long cycle
with those for shorter prime cycles. The proof uses neither
precomputed character tables nor computer verification.
\end{abstract}
\pdfbookmark[0]{Contents}{contents}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.2em}}
\renewcommand*\l@part[2]{\addpenalty{-300}\addvspace{5pt}\noindent{\color{ink}\bfseries #1}\hfill #2\par\nobreak}
\fontsize{9.25}{10.3}\selectfont\tableofcontents
\makeatother
\endgroup
\clearpage
\section{Introduction}
\label{S:sec:reduction}

For a finite group \(G\) write \(R(G)\) for the complex representation
ring with its basis of irreducible characters. We say that \(G\)
has \emph{tensor recognition} if
\[
   K_0(\mathcal C)\simeq R(G)\text{ as based rings}
   \quad\Longrightarrow\quad
   \mathcal C\simeq_\otimes\Rep_{\CC}G
\]
for every complex fusion category \(\mathcal C\). The equivalence
need not induce the prescribed labeling. This is the question of
\cite[Conjecture 1.2]{PalcouxHexagon} for nonabelian finite simple groups.

For the groups of untwisted type \(A\) the answer is affirmative
by \cite{A}. We prove the corresponding theorem for twisted type
\({}^2A\).

\begin{mainthm}
Let \(q=p^f\) be a prime power and \(n\ge3\), with
\((n,q)\ne(3,2)\). Put \(G={}^2A_{n-1}(q)=\PSU_n(q)\).
If a complex fusion category \(\mathcal C\) satisfies
\(K_0(\mathcal C)\simeq R(G)\) as based rings, then
\(\mathcal C\simeq_\otimes\Rep_\CC G\).
\end{mainthm}

The parameter \(q\) specifies the finite group. All categories
and ordinary representations in the theorem are over \(\CC\).
No braiding, fiber functor or integral form of an associator
is assumed.

\subsection{The unitary argument}
We look for simple objects of the Drinfeld center whose images
under the forgetful functor are irreducible in \(\mathcal C\).
Such a lift of the Steinberg character suffices. Our starting
data are signed columns of integers obtained from a cyclic
Sylow subgroup. They give moment identities for a class sum.
A transvection is useful because the rank of a product of
transvections minus the identity grows by at most one per
factor. This postpones the first nonzero moment. At the same
time the ordinary transvection scalars distinguish particular
irreducibles.

Take the odd length among \(n,n-1\). For a prime length
the moments usually recover the ordinary coordinates and
their signs. In one range only the occurrence of both signs
is needed. The signs matter because the content formula now uses
\(-q\) in place of \(q\). We then use the variance of a class
sum at a simple object of the center to control its constituents.
For composite length we compare with shorter prime cycles.
Their fixed spaces introduce additional terms. We prove a
cancellation for these terms before transferring the vanishing
of the variance to the original cycle.

The last two parameters, \((n,q)=(5,4),(9,2)\), have a common
description. The even cycle has length \(r=n-1\) with
\(q^r=256\), and its torus in the simple group has order \(17m\).
Here \(m\) is an odd prime with \(r=2(m-1)\). Tracking the
action at \(m\) on the columns at \(17\) supplies a further
divisor in the moment estimate and a congruence of class-sum
eigenvalues. This gives a single argument for the two groups.

\subsection{The earlier results and the new hypotheses}
The question and the first forms of the categorical reduction
and rotation identity are due to
\cite[Conjecture 1.2 and Propositions 2.1 and 7.1]{PalcouxHexagon}.
We use the proofs in \Aref{\S\S2 and 4}. We use no earlier
recognition theorem for the unitary groups.

Let \(P\) be a cyclic Sylow \(\ell\)-subgroup, with
\(r=[N_G(P):C_G(P)]\). The local modular action and the
rotation array are constructed in \Aref{\S\S3--6}. For odd
\(r\ge3\) and \((\ell-1)/r\ge2\), \Aref{\S\S7--9} recover
signed columns from this array. Inversion is treated separately
in \Aref{\S10}. The divisibility, the comparison of columns at
different primes with a common centralizer, and the passage to
individual lifts and moments in \Aref{\S\S11--13} already
apply to the odd lengths used in the linear groups.

Part I allows even \(r\ge4\). The distinction that matters
is whether the normalizer acts transitively on the nonidentity
elements of the subgroup of order \(\ell\). In the
nontransitive case \cref{S:thm:even} removes the parity
restriction. For the transitive case, \(r=\ell-1\), we give
the additional hypotheses in \cref{S:sec:transitive}. We also
extend the test of \Aref{Theorem 15.1} to orbits of weights
in arbitrary root systems in \cref{S:sec:sylowdual}.

Part II asks a different question about two primes.
Fix a single Sylow subgroup \(P\) and suppose that all its
nonidentity elements have the same cyclic centralizer
\(T=P\times L\). How does a prime dividing \(|L|\) act on the
columns constructed at \(\ell\)? Its Sylow subgroup in \(G\)
need not be cyclic and it need not have centralizer \(T\).
Under the nontransitivity assumption we describe the
complementary action, the integral columns and their moments
in \cref{P:thm:whole,P:thm:boundary,P:thm:moment}.
We allow arbitrary prime-power order of \(P\). The congruence
in \cref{P:thm:residual} uses an orbit at the second prime.
In \cref{P:sec:companion} we apply it to the two-prime
configuration above.

Part III proves the main theorem. Its ordinary character
calculations, interpolation and comparison of two cycles
build on \Aref{\S\S14--23}. After the categorical input
below one can turn directly to \cref{U:sec:tests}, where
we recall the required form of the column results.
The two-prime argument enters in \cref{U:sec:sylowUnitaryEnd}.
\subsection{The categorical input}\label{S:sec:input}

In Parts I and II, \(G\) can be any finite group unless
further hypotheses are given. Throughout we fix a based
isomorphism as in the main theorem. The category is integral
by the dimension function on \(R(G)\), hence pseudo-unitary
as in \Aref{\S2}.
Let \(\mathcal Z=Z(\mathcal C)\) and \(F\colon\mathcal Z\to
\mathcal C\) denote the Drinfeld center and its forgetful functor.
Use the given based isomorphism to regard \(F\) as a map of rings
on Grothendieck groups. For a simple of the center with label \(i\)
let \(\chi_i=F(i)\) and \(d_i=\chi_i(1)\). Thus \(\chi_i\) is an
actual ordinary character, possibly reducible. We use the positive
spherical structure, the unit label \(0\), and the convention for
the normalized modular matrix \(S\) of \Aref{\S2}, with dual on
the first strand. Put \(D=|G|\) and
\(\lambda_i(j)=D S_{ij}/d_i\).
The \(\lambda_i\) are the ring characters of \(K_0(\mathcal Z)\)
and their values on the ring are algebraic integers. Also
\(d_i\mid D\), since the formal codegree \(D^2/d_i^2\) is
an algebraic integer, as in \Aref{\S3}. Write
\(\OO\) for the ring of all algebraic integers. A vector \(e_i\)
is a simple basis vector, and we also use \(i\) for the corresponding
object. The following facts will be used throughout.
\begin{enumerate}
\item The simple labels whose images contain the unit are exactly
the canonical labels \(X_g\), one per conjugacy class of \(G\).
The multiplicity is one and their twists are trivial. One has
\begin{equation}\label{S:eq:can}
 d_{X_g}=|g^G|,\qquad \lambda_{X_g}(i)=\chi_i(g),\qquad
 \lambda_i(X_g)=|g^G|\chi_i(g)/d_i .
\end{equation}
These are \Aref{(2.1)} and symmetry of \(S\).
\item The product of canonical labels contains the label of every
class meeting the product of the corresponding ordinary classes,
by \Aref{Proposition 22.1}. The assertion concerns occurrence and
does not give the multiplicity.
\item If \(\mathcal Z\) is simple and non-pointed, then it has
no nonunit simple of prime-power degree. Furthermore
\(|\lambda_i(j)|<d_j\) for \(i,j\ne0\), by \Aref{Lemma 2.1}.
\end{enumerate}

\begin{proposition}\label{S:prop:reduction}
Let \(G\) be nonabelian simple, determined among nonabelian simple
groups by its character table, and admitting an ordinary irreducible
of prime-power degree greater than one. If \(\mathcal Z\) has
a nontrivial proper fusion subcategory, then
\(\mathcal C\simeq_\otimes\Rep_{\CC}G\).
In particular this follows from a lift of the indicated irreducible
to an individual simple of the center.
\end{proposition}
\begin{proof}
Here is the scope of the proof of \Aref{Proposition 2.2}. Faithfulness
of every nontrivial irreducible gives simplicity of \(\mathcal C\)
by the matrix coefficient argument there. The category is non-pointed.
By \eqref{S:eq:can} and \(Z(G)=1\), the only simple of the center
with image a multiple of the unit is the unit. Thus both a nontrivial
proper fusion subcategory and its M\"uger centralizer map dominantly
to \(\mathcal C\). Their dimensions multiply to \(D^2\), and each
has dimension at least \(D\), so each forgetful restriction is an
equivalence. This gives a braiding on \(\mathcal C\). Its M\"uger
center is trivial or the whole category. In the first case the
indicated prime-power degree contradicts \Aref{Lemma 2.1}.
In the second, Deligne's theorem gives the underlying tensor category
of representations of a finite group. The group must be nonabelian
simple by simplicity and non-pointedness. Its table is the table of
\(G\), since the columns are exactly the characters of the given
based ring. This proves the result. For the final assertion apply
\Aref{Lemma 2.1} to the center itself, which is non-pointed by
\eqref{S:eq:can}.
\end{proof}

In the applications to simple groups of Lie type arising as the
usual simple central quotients, the Steinberg character supplies
the required degree \(|G|_p\) \cite[Chapter 7]{Carter}. Here \(p\)
is the prime of the finite field of size \(q\). All categories and
ordinary characters are over \(\CC\). The order alone distinguishes
the simple unitary groups in the main theorem among nonabelian
finite simple groups. Indeed the order theorem of Artin and Tits
\cite[Theorem 5.1]{KLST}, recalled also in \cite[\S1]{Garge},
leaves just the nonisomorphic pairs
\(\PSL_4(2),\PSL_3(4)\) and \(B_j(b),C_j(b)\) for \(j\ge3\)
and \(b\) odd. None is a simple unitary group. The same
order argument applies to the simple central quotients of
types \(D,{}^2D\) in rank at least four and to the simple
exceptional groups.
Proper derived groups at the small nonsimple parameters require
separate justification whenever they are included.

\begin{corollary}[Inversion]\label{S:cor:inversion}
Assume the hypotheses on \(G\) in \cref{S:prop:reduction}. Suppose
a nontrivial cyclic Sylow subgroup \(P\) has normalizer acting
by a group of order two, and that \(C_G(t)\) is a fixed cyclic
group \(T\) for every \(1\ne t\in P\). Then \(G\) has tensor
recognition.
\end{corollary}
\begin{proof}
The proof of \Aref{Theorem 10.1} through the contradiction to the
strict eigenvalue bound uses just these local hypotheses and
simplicity of the center. The specialization to projective
linear groups in dimension two occurs in the subsequent corollary
of that paper. Apply \cref{S:prop:reduction} in the last step.
\end{proof}

\clearpage
\part{Cyclic Sylow subgroups and character lifts}
\section{Even normalizer indices}\label{S:sec:even}

Here \(P\) is a cyclic Sylow \(\ell\)-subgroup of order \(R=\ell^e>1\).
Set \(\Gamma=N_G(P)/C_G(P)\), \(r=|\Gamma|\),
\(K=(\ell-1)/r\), \(k=(R-1)/r\). Put \(W=S_\ell\),
\(V=S_{\ell'}\), the commuting local Weyl matrices of
\Aref{\S3}, so that \(S=WV\), and let \(\tau_i\) denote the
\(\ell\)-part of the twist. The principal block \(E_\ell\) is
the support of \(w=RW^{-1}e_0\), by \Aref{Lemma 3.2}. It is a
block for the reduction of the ring characters of the center
at a place over \(\ell\). In particular, no integral form of the
associator enters the definition.

For clarity, we state the part of the local conclusion needed
below. Fix a faithful character \(\xi\) of \(P\) and put
\(\rho_a(t)=\sum_{\gamma\in\Gamma}\xi(t)^{\gamma a}\).
The indices \(a\) on columns run through representatives of the
nonzero \(\Gamma\)-orbits in \(\ZZ/R\). For the precise definition
of the rotation array \(Y(a,b)\) use \Aref{\S5} at \(s=1\)
with the stable character \(\rho_1\).

\begin{theorem}\label{S:thm:even}
Suppose \(r\ge3\) and \(K\ge2\). All the conclusions of
\Aref{Theorem 7.2, Lemma 8.1, Theorem 8.2 and Corollary 8.3}
hold, with either parity of \(r\). In particular
\begin{equation}\label{S:eq:arraylocal}
 Y(a,b)=r e_0-V_a+\sum_{1\ne t\in P}\xi(t)^b f_{a,t},
 \qquad V_0=0,\quad f_{0,t}=e_{X_t}.
\end{equation}
For \(t\) running through nonidentity orbit representatives
and \(a\) through all residues, the \(f_{a,t}\) are distinct signed
coordinates. They are disjoint from the integral columns \(V_a\).
Every position of a column has twist one, lies in \(E_\ell\)
and has degree prime to \(\ell\). For nonzero orbit indices
\[
 V_a(0)=1,\qquad V_a(X_g)=0\ (g\ne1),\qquad
 \langle V_a,V_b\rangle=r+1_{[a]=[b]} .
\]
If \(V_a(i)=c_i\ne0\) for all \(a\ne0\), then
\begin{equation}\label{S:eq:congruence}
 d_i\equiv c_i\pmod R,\qquad
 \lambda_i(J)\equiv d_J\pmod{R\OO}
                      \quad\text{for every simple }J.
\end{equation}
If \(C_G(t)=T\) is cyclic and independent of \(t\ne1\) in \(P\),
then \Aref{Theorem 9.1} holds as well. In particular
\(F(V_a)=\Ind_T^G(1-\xi^a)\), extending \(\xi\) trivially on
the complement in \(T\).
\end{theorem}

\begin{proof}
We give the changes to the referenced proofs. We may take
\(r\ge4\) even. Now \(\ell\ge13\), since \(r\) is a proper
even divisor of \(\ell-1\) at least four. Write \(L=r/2\), the order of \(\Gamma^2\).
Thus \(L\ge2\) and \(\ell-1\ge4L\).

\stage{Height}
Keep the notation \(H,h_a(l),z(l),B_2\) of \Aref{\S7}.
The proof of \Aref{Lemma 7.3} also works for a fixing
subgroup of order two. Indeed a nonzero block of exponents
modulo \(\ell^{d-1}\) away from zero costs at least its orbit
length in the mean square. At conductor \(\ell\), the
coefficients at the nonconstant powers are constant on
subgroup orbits, so two different values there give height
at least \(L(\ell-L)/(\ell-1)\) by counting unequal pairs.
The proof of \Aref{Lemma 7.4} uses \(K\ge2\), independently
of parity. For a primitive \(a\), the fixing subgroup
in the proof of \Aref{Proposition 7.5} has order \(L\).
Equations (7.10) and (7.11) there give
\[
 H(h_a(l)-1)\le
 1+\frac{13}{60}+
 \frac{(r-1)K}{\ell+(r-1)K}
   \frac{13\cdot14}{12^2}\left(\frac{21}{20}\right)^2 .
\]
For \(L\ge3\) the coefficient is less than \(1/2\).
The resulting bound is less than two, whereas
\(L(\ell-L)/(\ell-1)>2\). For \(L=2\) we have \(r=4\)
and the coefficient is less than \(3/7\). The bound is then
less than \(11/6\le2(\ell-2)/(\ell-1)\). In both cases
\(h_a(l)\) is rational. The exclusion of zero in that
proposition uses \(2r\le\ell-1\), so the conclusion
\(h_a(l)=1\) for \(R\nmid l\) follows.

\stage{The two halves of an orbit}
In recovering the coefficients on primitive indices, use
the notation \(U_\alpha,V_\alpha\) of the proof of
\Aref{Theorem 7.2}, with \(\alpha\) a root of unity indexing
a local twist. The action on the nonidentity cosets of
\(\mu_R\) now has order \(L\), still at least two. A nonzero
coset contribution would cost at least \(2R\) in squared
norm, contradicting the bound \(R+r-1\) of (7.12).
Thus \(U\) is the indicator of \(\mu_R\).
The excess \(V_\alpha-U_\alpha\) away from one is
nonnegative and constant on \(\Gamma^2\)-orbits. Its sum
is at most \(r\). Equality is excluded by (7.13) and the
strictly positive real part of \(1-\alpha\), exactly as
in that proof. The sole positive possibility left is
one orbit of length \(r/2\), with all entries one.

In (7.13) with the two input indices equal, subtract the
contribution \(R\) of \(U\). The right side is fixed by
\(\Gamma\), being an integral combination of the orbit
sums \(\rho_a(t)\). Thus the sum of the roots in that
half-orbit would be fixed by \(\Gamma\). This is impossible.
At order \(\ell\), the nonconstant powers of a primitive
root are linearly independent over \(\QQ\). At order
\(\ell^j\), \(j>1\), the powers with exponents from \(0\)
to \(\ell-1\) are independent over \(\QQ(\zeta_{\ell^{j-1}})\).
In the full orbit the exponents are distinct modulo \(\ell\),
since the prime-to-\(\ell\) subgroup embeds upon reduction.
The sums over the two halves are therefore distinct.
This proves vanishing of the excess. The disjointness and
descent arguments following (7.13) use only
\(2r\le\ell-1\) and the primitive conclusions.

\stage{Shape}
The integer \(k\) may now be odd. When \(k=3\), the two
differences from a fixed column have squared norms two
and inner product one. They meet in precisely one coordinate,
with matching signs. This is already the common coordinate
used in \Aref{Lemma 8.1}. The exceptional entry in a varying
row is unique for every \(k\ge3\). For \(k=4\) use the
four-cycle argument there, for \(k\ge5\) the common
coordinate argument, and for \(k=2\) the transposition
argument. All the norm bounds are unchanged. In particular
the shift vanishes when \(e\ge2\).
The remainder of \Aref{\S8} uses \(\varphi(R)/r\ge2\)
to separate canonical positions. The only numerical
requirement on the index in the cyclic centralizer proof
of \Aref{\S9} for \(e\ge2\) is
\(k\ge2(1+\ell+\cdots+\ell^{e-1})\), which holds here.
This yields the asserted conclusions.
\end{proof}
\section{The transitive action}\label{S:sec:transitive}
In this section \(r=\ell-1\ge4\). Assume that \(T=C_G(t)\)
is independent of \(1\ne t\in P\). In particular
\(T=P\times L\), with \(\ell\nmid |L|\), by centrality of \(P\)
and Schur--Zassenhaus. We use the following explicit condition.
\begin{equation}\label{S:eq:centralcondition}
             s\in L,\quad X_s\in E_\ell
                   \quad\Longrightarrow\quad s\in Z(L).
\end{equation}
It is automatic for abelian \(T\). We emphasize the reason
for specifying it. For \(s\in L,\ 1\ne u\in P\), one has
\[
   |(us)^G|=[G:T]\ |s^L|\equiv r |s^L|\pmod{\ell}.
\]
Indeed \(C_G(us)=C_T(s)\), and the class of \(u\) has
exactly \(r\) fixed points for the conjugation action of \(P\).
Only when the additional factor is controlled can we use
the congruence for \(u\) also at \(us\).

\begin{theorem}\label{S:thm:transitive}
Under \eqref{S:eq:centralcondition} the conclusions in
\cref{S:thm:even} hold also for \(K=1\), with the shape
assertion of \Aref{Lemma 8.1} understood only for \(k\ge2\).
\end{theorem}

We prove the theorem in two steps. We first compute the canonical
entries in the unit column of the local Weyl matrix. We then
recover the full signed array by bounding the mean square of the
remaining cyclotomic integers. For later use, when \(e\ge2\)
the chain estimates up to \eqref{S:eq:zp} use no hypothesis
\eqref{S:eq:centralcondition}. Use \(x=\sum_{[t]\subset P}
e_{X_t}\), \(v_a=r e_0+\sum_{[t]\ne[1]}\rho_a(t)e_{X_t}\),
\(n_a=W^{-1}v_a\), \(b_a=n_a-rx\), and the two Gram
identities \Aref{(7.1)--(7.2)}. For \(a\ne0\bmod R\) we have
\[
 h_a(l)=R^{-1}\sum_i (1-\tau_i^l)w_i b_a(i)
                 =r-Y(al,a)_0
\]
by \Aref{(7.7)}. Call a label active when \(\tau_i\ne1\).
Put \(H_i(t)=\lambda_i(X_t)\),
\(E(\alpha)=\operatorname{Av}_b(1-\alpha^b)\) over the units
modulo the order of \(\alpha\), and
\(A_i=E(\tau_i)|S_{i0}|^2\). Thus \(E(\alpha)\) is \(0\) at one,
\(\ell/(\ell-1)\) at order \(\ell\), and \(1\) at higher
\(\ell\)-power orders. On an active label
\(\sum_{[t]\subset P}H_i(t)=0\), since \(Wx=x\) and \(V\)
preserves local twists. We will first prove
\begin{equation}\label{S:eq:onecolumn}
                        w_{X_t}=1\qquad (1\ne t\in P).
\end{equation}
Here \(\ell^j\)-th powers of a generator and elements of order
\(\ell^j\) will play different roles. Set
\[
 N_j=\ell^{e-j-1}\quad(0\le j<e),\qquad
 k_j=(\ell^j-1)/(\ell-1),\qquad C=\ell/(\ell-1).
\]
There are \(N_j\) nonzero indices \(a\) modulo \(\Gamma\)
with \(v_\ell(a)=j\), and \(k_j\) nonidentity classes in
\(P[\ell^j]\), the subgroup of order \(\ell^j\).
Keep the notation \(H_i(t),A_i,E(\tau_i),h_a(l)\) from
\Aref{\S7}. In sums with weights \(A_i\)
only active labels are used. Define integers
\[
       l_j=r-n_{\ell^j}(0)=h_{\ell^j}(1),\qquad
       U_j=\sum_{a\ne0\bmod\Gamma,\ \ell^j\mid a}h_a(1),
                    \qquad \mu_j=U_j/R.
\]
The sum uses nonzero orbit representatives. By the local
diagonal action \(h_a(1)=l_j\) for all \(a\) of valuation \(j\).
In particular \(l_0\ge1\) by \Aref{Proposition 7.1}.
Let \(t\) represent the unique class of elements of order \(\ell\).

\subsubsection*{The canonical entries and the cumulative sums}

For an element \(u\in P\) of order \(\ell^j\), \(j\ge1\), we have
\begin{equation}\label{S:eq:wj}
       w_{X_u}=N_{j-1}l_{j-1}-(\ell-1)U_j.
\end{equation}
Indeed with \(x_j=\sum_{[u]\subset P[\ell^j]} e_{X_u}\),
summing all orbit characters of order dividing \(\ell^{e-j}\)
except the trivial one gives
\[
        \sum_{\ell^j\mid a,\ a\ne0\bmod\Gamma}v_a
                            =\frac R{\ell^j}x_j-x.
\]
Thus \(U_j=(R/\ell^j)(1-(W^{-1}x_j)_0)\).
Take the difference for successive \(j\), using that
\(w_{X_u}\) depends only on the order of \(u\).
In particular \(w_{X_g}=l_{e-1}\) for a generator \(g\).
This is a unit at \(\ell\) since \(X_g\) is principal of degree
prime to \(\ell\) by \Aref{Lemma 3.2}.

For each \(u\ne1\) in \(P\) there is also the identity
\begin{equation}\label{S:eq:fiberw}
        \sum_{[s]\subset C_G(u)_{\ell'}} w_{X_{us}}=1 ,
\end{equation}
with classes taken in \(C_G(u)\). The vector of these
canonical positions is fixed by \(V\), so we may replace
\(w\) by \(V^{-1}w=R S^{-1}e_0\) in the sum. Since \(C_G(u)=P\times L\), the result is
\(\sum_{[s]_L}|s^L|/|L|=1\).
If \(X_{us}\) is principal, then so is \(X_s\) by
\Aref{Lemma 3.2}. Thus \(s\) is central in \(L\) by
\eqref{S:eq:centralcondition}, and \(X_{us}\) has the
same degree as \(X_g\) for a generator \(g\).
By that same lemma its \(w\)-entry is congruent to
\(l_{e-1}\) modulo \(\ell\).

First consider \(e=1\). In this case write \(l=l_0\).
The entries of \(w\) at the unit and at \(X_t\) are \(\ell-l,l\).
The weighted active squared norm of \(w\) with weights
\(E(\tau_i)\) is \(\ell l\), since the unit entry of
\(S^*\operatorname{diag}(E) S\) on the diagonal is
\(1-W_{00}\), by the averaging in \Aref{Lemma 7.4}.
Thus the active part has squared norm at least \((\ell-1)l\).
The remaining squared norm after removing also the two
indicated entries is at most \(l(\ell+1-2l)\). In particular
\(l<\ell\). If \(l>1\), \eqref{S:eq:fiberw} would require a
negative entry congruent to \(l\) modulo \(\ell\), since
\(C_G(t)=C_G(P)\). But
\[
       (\ell-l)^2-l(\ell+1-2l)=3l^2-(3\ell+1)l+\ell^2>0
\]
by the discriminant. This settles \(e=1\).
For the remainder of the proof let \(e\ge2\).

\subsubsection*{Bounds along the chain}

For each active \(i\), and \(1\le j\le e\), define integers \(u_{ij}\)
by
\[
     -\sum_{1\ne [v]\subset P[\ell^j]} H_i(v)=1+\ell^j u_{ij}.
\]
These are integers by the trace argument in
\Aref{Lemma 7.4}, since the omitted classes have
orders at least \(\ell^{j+1}\) and the sum over all nonidentity
classes is \(-1\). Thus \(u_{ie}=0\). Put \(u_{i0}=-1\).
Let \(B_j=\sum_i A_i u_{ij}^2\), \(A=\sum_i A_i\).
The cumulative formula for the \(v_a\) above and the pairing
in \Aref{(7.7)} give
\begin{equation}\label{S:eq:mu}
    \mu_j=-\sum_i A_i u_{ij},\qquad
    l_j=\ell^{j+1}(\mu_j-\mu_{j+1}),\qquad A=l_0/\ell+\mu_1 .
\end{equation}
In detail, in the pairing of \(W^{-1}e_0\) with \(W^{-1}x_j\)
insert \(V^{-1}\) on both vectors and use
\((S^{-1}x_j)_i=-\ell^j u_{ij}S_{i0}\) on active labels.
Average over powers of the twists prime to \(\ell\). This is
valid since the \(l_j\) are rational integers and gives the
first formula. The second uses the number \(N_j\) of indices.

Unitarity of \(S\), applied to \(x_j-e_0\), gives for \(j\ge1\)
\[
 \sum_i A_i(1+\ell^j u_{ij})^2\le C k_j,\qquad
 |\mu_j|\le B_j\le\frac{\ell}{(\ell-1)^2(\ell^j-1)}.
\]
Here we used \(|1+\ell^j u|\ge(\ell^j-1)|u|\) for integral \(u\).
In particular
\[
  \ell^2 B_2\le \frac{125}{384}<\frac13,\qquad
  \ell^2 B_1\le C-\frac1\ell+(2\ell-1)\mu_1
         \le\frac{21}{20}+\frac{9}{25}\ell^2B_1.
\]
Consequently \(\ell^2 B_1\le105/64\). We obtain
\begin{equation}\label{S:eq:Tsum}
    D_j:=\ell^{j+1}(B_j+B_{j+1})<2\quad(1\le j<e),
                      \qquad |l_j|\le1 .
\end{equation}
For \(j=1\) use \(105/64+1/3<2\). For \(j\ge2\) the bound is
\((\ell/(\ell-1))^2(1+1/\ell)/(1-\ell^{-2})\le125/64\).
The last assertion follows from \eqref{S:eq:mu} and integrality.

\subsubsection*{Comparing averages at different depths}

For \(0\le a<j<e\), let \(M_{aj}\) denote the Galois mean of
\(h_{\ell^a}(\ell^{j-a})=r-Y(\ell^j,\ell^a)_0\). We claim that
\begin{equation}\label{S:eq:deep}
          M_{aj}=l_j\quad(1\le a<j),\qquad
          M_{0j}\in l_j+\tfrac \ell2\ZZ.
\end{equation}
Here is the comparison in detail. Denote by \(L(\xi)\) the
average of \(\xi\) over raising to unit squares. The average
of \(h_{\ell^a}(\ell^{j-a})\) under these squares is
\begin{equation}\label{S:eq:squaresdeep}
 \ell^{a+1}\sum_i |S_{i0}|^2
       (u_{i,a+1}-u_{ia})(1-L(\tau_i^{\ell^{j-a}})).
\end{equation}
Indeed the local diagonal action permutes the \(n_b\)
transitively for indices of valuation \(a\) and raises the
twists by unit squares. In \Aref{(7.7)} first average
the twists over squares, so the average is unchanged if we
then average the indices independently. Insert \(V^{-1}\)
in both vectors and subtract the two cumulative sums as in
\eqref{S:eq:mu}. For \(a\ge1\), the absolute sum of the weights
with \(E(\tau_i)\) in place of the final parenthesis is at most
\(D_a\), by integrality of \(u_{ia}\). The signed sum with
this replacement is \(l_a\). In particular
\begin{equation}\label{S:eq:rangeM}
  -C(D_a-l_a)/2\le M_{aj}\le C(D_a+l_a)/2
                        \qquad(a\ge1),
\end{equation}
since \(0\le E(\tau_i^{\ell^{j-a}})/E(\tau_i)\le C\) for
active \(i\).

Write \(Z_c\) for the sum of the integral entries
\(z_{\ell^j,\omega}(0)\) at roots of order \(\ell^c\), \(1\le c\le j\).
There are no higher orders at this coordinate.
The average over all units gives
\begin{equation}\label{S:eq:MZ}
            M_{aj}=l_j+\frac \ell{\ell-1}Z_{a+1}
                             +\sum_{c>a+1} Z_c .
\end{equation}
Under the square average the only additional term comes from
\(c=a+1\). The two square orbits of the nontrivial \(\ell\)-th
roots have averages \((-1\pm\sqrt{\ell^*})/(\ell-1)\), as in
\Aref{\S7}. In the powers \(\omega^{\ell^a}\),
the coefficients after grouping equal roots are constant on
each of those two orbits, since \(\Gamma^2\) fixes the
Fourier expansion at the unit under the corresponding
power action. This follows from the simultaneous
\(\Gamma\)-invariance of the array and diagonal covariance.
Thus \(Z_{a+1}\) is a multiple of \((\ell-1)/2\), and the
coefficient of \(\sqrt{\ell^*}\) in the square average is a
half-integer. When \(a\ge1\) its absolute value is at most
\(D_a/(\ell-1)<1/2\) by \eqref{S:eq:squaresdeep}. The two orbit
coefficients agree and \(Z_{a+1}\) is a multiple of \(\ell-1\).
Now descend from \(a=j-1\) to \(a=1\) in \eqref{S:eq:MZ}.
The bound \eqref{S:eq:rangeM} gives \(|M_{aj}-l_j|<\ell\), so
\(Z_{a+1}=0\) at each step. Taking \(a=0\) proves
\eqref{S:eq:deep}.

We now show \(l_1=1\). If \(l_1=0\), then
\(\ell^2|\mu_1|=\ell^2|\mu_2|<1/3\), so
\[
                 D_1\le21/20+(1+9/25)/3<8/5 .
\]
If \(e=2\) this case contradicts \(l_{e-1}\ne0\) directly.
Otherwise \eqref{S:eq:rangeM} and \eqref{S:eq:deep} give
\(|l_{e-1}|\le C D_1/2<1\), again impossible.
If \(l_1=-1\), then for \(2\le j<e\) we have
\[
 l_j=M_{1j}\le C(D_1-1)/2<C/2<1
\]
by \eqref{S:eq:deep} and \eqref{S:eq:rangeM}. Thus every later \(l_j\)
is nonpositive. Summing \eqref{S:eq:mu} and using \(\mu_e=0\)
gives \(\mu_1\le-1/\ell^2\), also when \(e=2\). Since
\(B_1\ge|\mu_1|\), this contradicts
\[
\begin{aligned}
 C &\ge \sum_i A_i(1+\ell u_{i1})^2
    = l_0/\ell-(2\ell-1)\mu_1+\ell^2 B_1\\
   &\ge 1/\ell+(\ell^2+2\ell-1)|\mu_1|
    \ge 1+3/\ell-1/\ell^2>C .
\end{aligned}
\]
This proves \(l_1=1\). Now \eqref{S:eq:rangeM} with \(a=1\)
shows \(l_j\ge0\) for all \(j\ge2\).
In particular \(l_{e-1}=1\) and
\begin{equation}\label{S:eq:mu1}
            \frac1{\ell^2}\le\mu_1\le\frac{R/\ell-1}{R(\ell-1)} .
\end{equation}

We next show \(l_0\le2\). The positive matrix
\[
 \sum_i A_i
 \begin{pmatrix}
    1&-(1+\ell u_{i1})\\
    -(1+\ell u_{i1})&(1+\ell u_{i1})^2
 \end{pmatrix}
\]
is at most \(C I\), by unitarity on \(0,X_t\).
If \(l_0\ge3\), its second diagonal entry is at least
\[
       l_0/\ell+(\ell-1)^2\mu_1
                  \ \ge\ 1+1/\ell+1/\ell^2.
\]
Its off-diagonal entry has absolute value
\(l_0/\ell-(\ell-1)\mu_1\ge2/\ell\).
The determinant inequality for its difference from \(C I\)
would give \(4/\ell^2\le C/(\ell^2(\ell-1))\), a contradiction.

For \(a=0\) the weights in \eqref{S:eq:squaresdeep} with \(E\)
in the last position have signed sum \(l_0\), and their
negative part has total absolute value at most \(\ell B_1/4\),
using \(-1-u\le u^2/4\). Hence
\[
       -C \ell B_1/4\ \le\ M_{0j}\ \le\ C(l_0+\ell B_1/4).
\]
When \(l_j=1\) this forces \(M_{0j}=1\) by
\eqref{S:eq:deep} and \(\ell^2B_1\le105/64\). In particular
\begin{equation}\label{S:eq:zp}
                       z_{\ell,1}(0)=r-1 .
\end{equation}
When \(l_0=1\) the bounds are strictly between
\(-\ell/2\) and \(\ell/2\), so a zero \(l_j\) would give
\(M_{0j}=0\). Then all \(Z_c\) vanish by \eqref{S:eq:MZ},
giving \(z_{\ell^j,1}(0)=r\), contrary to
\Aref{Proposition 7.1}. Thus \(l_0=1\) implies that
every \(l_j=1\), and \eqref{S:eq:wj} gives the required column.

\subsubsection*{Excluding the remaining value}

Suppose \(l_0=2\), and write \(n=R/\ell=N_0\).
We compare the total absolute weight of \(w\) on canonical
positions outside the original section, denoted by \(B_{\rm out}\),
in two ways. At \(X_t\), \eqref{S:eq:wj} and \eqref{S:eq:mu1}
give \(w_{X_t}\ge n+1\). Thus \eqref{S:eq:fiberw} requires
absolute weight at least \(n\) on the other positions there.

For each generator \(g\), the corresponding sum in
\eqref{S:eq:fiberw} has a term \(w_{X_g}=1\). Every nonzero
additional term is congruent to \(1\) modulo \(\ell\).
At least one such term occurs. To justify this point, take
a nonzero additional entry at \(X_{ts}\) from the preceding
paragraph. Its label belongs to the principal block, and
then so does \(X_s\). By \eqref{S:eq:centralcondition}, \(s\in Z(L)\).
Then \(X_{gs}\) is principal by \Aref{Lemma 3.2}
and has degree prime to \(\ell\), so its \(w\)-entry is a unit.
The additional terms sum to zero. Some term is negative,
of absolute value at least \(\ell-1=r\), so their absolute
values sum to at least \(2r\). There are \(n\) generator
classes, disjoint from the class of \(t\). We have proved
\begin{equation}\label{S:eq:outlower}
                       B_{\rm out}\ge (2r+1)n .
\end{equation}

For the upper bound apply \Aref{(7.2)}, so it suffices to
bound the sum of the absolute values on these positions for
each \(n_a\). First let \(a\) be primitive. Put
\[
    T_a=\sum_{\tau_i=1} n_a(i)^2,\qquad
    P_a=\sum_{\operatorname{ord}\tau_i=\ell} n_a(i)^2,\qquad
    D'=n_a(X_t).
\]
There are at least \(R\) frequencies by
\Aref{Proposition 7.1}, and for primitive \(a\)
the frequency is determined by the twist. Hence
\(T_a+P_a\le r(r-1)+\ell=r^2+1\).
Moreover
\[
                 T_a=r(r-2)-D'+P_a/r .
\]
Indeed \(n_a^{\mathsf t} \mathsf T_\ell n_a=v_a^{\mathsf t}W v_a\) by
the modular relation used in \Aref{(7.13)} and inversion
in \(\Gamma\). On Galois averaging the left side gives
\(T_a-P_a/r\). On the right \(W v_a=n_a\), the unit term
is \(r(r-2)\), the order-\(\ell\) orbit sum is \(-1\), and
the higher orbit sums have mean zero. These two bounds give
\[
 T_a-(r-2)^2-(D')^2
      \le 2r-2-\frac{1+rD'}{r+1}-(D')^2 < 2r-2 .
\]
For the strict inequality use integrality of \(D'\).
Removing just the unit and \(X_t\) therefore bounds the sum of
absolute values on the required positions by \(2r-3\).

For an arbitrary nonprimitive column use instead the frequency
expansion of \(Y(a,b)\). Each coefficient has sum zero on
every other canonical \(\ell\)-section by invariance of its
section vector. If it meets the positions in question it
therefore has squared norm at least two. Its absolute sum there
is at most twice its squared norm minus two. Summing and using
\Aref{Proposition 7.1} bounds the contribution of the
column by \(2r(r-1)\). When \(v_\ell(a)=1\), the bound improves
to \(2r\). Indeed at frequency one the entry at the unit is
\(r-1\) by \eqref{S:eq:zp} and diagonal covariance. Its square
alone uses \((r-1)^2-1\) of the excess. The remaining excess
is \(r\), and any contribution of that same frequency to the
other sections is bounded by the remaining squared norm.

There are \((n-1)/r\) nonprimitive columns, of which
\((n/\ell-1)/r\) have valuation at least two. It follows that
\[
 B_{\rm out}\le (2r-3)n+2(n-1)+2(r-2)(n/\ell-1)
                                  < (2r+1)n .
\]
This contradicts \eqref{S:eq:outlower} and completes the proof of
\eqref{S:eq:onecolumn}.
\subsection{From the canonical entries to signed positions}

We explain why \eqref{S:eq:onecolumn} suffices in this range.
By \(Wx=x\) we have \(w_0=R-k\). Symmetry and the sum of
each orbit character over nonidentity class representatives
give \(n_a(0)=r-1\) for every nonzero index \(a\).
Thus \(h_a(1)=1\) since
\(Y(a,a)=\mathsf T_\ell^{-1}n_a\).
For primitive \(a\) and \(R\nmid l\), the cyclotomic integer
\(\delta_a=h_a(l)-1\) reduces to zero at \(\ell\).
Indeed \(Y(al,a)_0\) reduces to \(Y(al,0)_0=r-1\) by the
integral Fourier coefficients of \Aref{Lemma 5.2}.
It is fixed under the prime-to-\(\ell\) subgroup \(\Gamma^2\)
of order \(r/2\ge2\), by diagonal covariance.

\begin{lemma}\label{S:lem:heightshort}
A cyclotomic integer of \(\ell\)-power conductor fixed by
a prime-to-\(\ell\) subgroup of order at least two, reducing
to zero at \(\ell\), and of mean square less than \(5/2\),
is zero for \(\ell\ge5\).
\end{lemma}
\begin{proof}
In the proof of \Aref{Lemma 7.3}, each nonzero contribution
from a block of exponents modulo \(\ell^{d-1}\) is at least
one. Unless it is a single signed monomial after a common
shift of coefficients, that contribution is at least
\(2(\ell-2)/(\ell-1)\ge3/2\), by counting unequal pairs.
An orbit away from the zero block would thus consist of
two single monomials of matching sign and exhaust all
contributions. Their reduction is \(\pm2\), impossible.
In the zero block, shift the \(\ell\) coefficients \(c_j\)
to sum to zero, possible by the reduction. Its contribution
is \(\ell\sum c_j^2/(\ell-1)\). The only nonzero possibility
is one \(1\) and one \(-1\). Both positions would be fixed,
whereas only exponent zero is fixed.
\end{proof}

Let \(B\) be the matrix of all \(b_a\) restricted to active
labels. Removing the unit row of \(n_a\) gives
\(B^*B\le RI+(r-1)J\), with \(J\) the matrix of ones.
There \(w=B\mathbf1\), by \Aref{(7.2)}. Hence
\(z=\sum_{[a]} h_a(l)=R^{-1}\sum_i(1-\tau_i^l)w_i^2\).
At \(l=1\), averaging gives
\(\sum_{\tau_i\ne1}w_i^2\le Rk\). The contraction
\((RI+(r-1)J)^{-1/2}B^*\) applied to
\(((1-\tau_i^l)w_i)_i\) gives
\[
 \sum_a |h_a(l)|^2
 -\frac{r-1}{R+(r-1)k}|z|^2\le2\operatorname{Re}z .
\]
In \(z\) one can replace \(\tau_i^l\) by its average under
unit squares, since the diagonals fix \(w\). For this
average \(L(\alpha)\) we have
\(H(1-L(\alpha))\le\ell(\ell+1)/(\ell-1)^2\le15/8\)
by the Gauss sum in \Aref{\S7}. Here \(H\) denotes
mean square over conjugates. The triangle inequality yields
\(H(z)\le(15/8)k^2\). Since \((r-1)k<R\),
\[
             \sum_a H(h_a(l)-1)<(31/16)k .
\]
The primitive indices form a fraction greater than
\(1-1/\ell\) of the total and have equal heights. Thus
\(H(\delta_a)<5/2\) for each of them, and
\cref{S:lem:heightshort} gives \(h_a(l)=1\).

We now apply the recovery and descent proof in
\Aref{\S7} with the half-orbit correction of
\cref{S:thm:even}. Two numerical details in the descent
deserve mention. An imprimitive index of gcd \(\alpha\)
has \(\alpha\ge\ell\ge5\), so the \(\alpha-1\) two-element
supports used there still have a common vertex.
The squared norm available on nontrivial local twists is
at most \(R+r-1\), since \(n_a(0)=r-1\) is now known at
every index. After subtracting the minimum \(R-\alpha\),
the remainder is bounded by
\(\alpha+r-1<\alpha(\alpha-2)\). This gives precisely the
strict bound required to exclude a translated set of
coordinates. The other steps of the descent use the
pairing \Aref{(7.14)} and Fourier inversion.

For \(e>1\), \(k\ge\ell+1\), so the shift in the shape
lemma is zero since \(k-2>r-1\). For \(e=1\) there is
a single column and every nonzero row is constant. The
degree assertion for \(e=1\) follows from \Aref{Lemma 3.1(2)}
as in \Aref{Theorem 8.2}. For \(e>1\) the unit entry \(R-k\),
the signed entries and the entries \(-k c_i\) of \(w\)
are all prime to \(\ell\). The fixed-vector argument of
\Aref{(8.6)} and the proof of \Aref{Corollary 8.3} apply.
For \(e>1\) the generator orbit has length
\(\varphi(R)/r\ge\ell\), so the original proof separates
the canonical positions. If \(e=1\), any extra section
would give a nonzero \(w_{X_{ts}}\) with \(t\ne1,\ 1\ne s\in L\).
By \eqref{S:eq:centralcondition} this entry is congruent to
one modulo \(\ell\), and it is at most \(\sqrt r<\ell-1\)
in absolute value by the column norm. Hence all such
nonzero entries would be positive, contrary to
\eqref{S:eq:fiberw} and \eqref{S:eq:onecolumn}.

Finally suppose \(T\) cyclic. In the proof of
\Aref{Theorem 9.1} only the case \(e\ge2\) needs a change.
In the notation used there, on \(J_t\) one has
\[
 \epsilon_i\ell^{h_i}=1+k C_i+\delta_i,\quad
 0\le h_i<e,\quad C_i,\delta_i\in\ZZ,\quad |\delta_i|\le2.
\]
Both \(C_i\) and \(\delta_i\) sum to zero on the block,
by orthogonality of their source vectors to the
\(X_t\)-column before the complementary transform.
If \(\delta_i>0\), then \(C_i\ge0\) is impossible since
\(1<1+\delta_i<\ell\) and \(k>\ell^{e-1}\).
Also \(C_i\le-2\) is impossible since \(2k-3>\ell^{e-1}\).
For \(C_i=-1\), the absolute value \(k-1-\delta_i\)
is strictly between one and \(\ell\) for \(e=2\),
and exceeds \(\ell^{e-1}\) for \(e\ge3\). Thus
\(\delta_i\le0\) and all \(\delta_i\) vanish. Now
\(C_i\le0\) for every \(i\), so all \(C_i\) vanish too.
This proves \(h_i=0\), and the rest of that proof applies.
This completes the proof of \cref{S:thm:transitive}.
\subsection{Removing the centrality condition with a second prime}

\begin{theorem}\label{S:thm:cross}
Suppose \(r=\ell-1\ge4\), \(P=P_\ell\) is cyclic Sylow of
order \(R=\ell^e\), and \(C_G(t)=T\) for \(1\ne t\in P\).
Suppose that there is a second cyclic Sylow subgroup \(P_\nu\)
of order \(Q=\nu^f\), at a different prime, such that
\(C_G(u)=T\) for all \(1\ne u\in P_\nu\).
If the normalizer index at \(\ell\) is \(r\), then
\[
       y\in L,\quad X_y\in E_\ell\quad\Longrightarrow\quad y=1.
\]
In particular \cref{S:thm:transitive} applies without any
additional hypothesis on \(L\).
\end{theorem}

\begin{proof}
Both normalizers equal \(N_G(T)\), since each primary subgroup
is central and characteristic in \(T\). Their common quotient
\(\Gamma=N_G(T)/T\) acts freely on the nonidentity elements of
each subgroup. Thus \(\nu\ge 2r+1\). Use \cref{S:thm:even} at
\(\nu\). We will not use any conclusion at \(\ell\) that depends
on \eqref{S:eq:centralcondition}.

Write \(W_j=S_j\) for the local Weyl element, \(j=\ell,\nu\).
Fix an exponent \(b\) prime to \(\nu\) for the \(\nu\)-array,
and put
\[
                 H=R W_\ell^{-1}V^\nu_b .
\]
We first show that \(H_0=1\). For \(1\ne u\in P_\nu\) the
\(W_\ell\)-block \(J_u\) at \(X_u\) is the block of
\Aref{Theorem 5.1}, since \(P\) is central in \(T\).
Its canonical labels are the \(X_{ut'}\), \(t'\in P\).
The only one in \(E_\nu\) is \(X_u\). Each noncanonical label
moves in an orbit of length at least \(r\) under the local
diagonals at \(\ell\), by its nonzero first index in the
array of \Aref{\S5}. But in \(E_\nu\) the signed positions
and varying rows are fixed by these diagonals. The number
of remaining positions other than \(0\) is at most \(r-1\),
since a column has squared norm \(r+1\), uses one at \(0\)
and at least one on varying rows. Consequently
\[
    E_\nu R W_\ell^{-1} e_{X_u}= e_{X_u},
\]
where \(E_\nu\) also denotes the coordinate projection.
The entry at \(X_u\) is one since the submatrix on canonical rows and columns of
\(R W_\ell\) on that free block consists of ones.
This equality extends to \(V^\nu_b\) by commutation with the
local representation at \(\nu\) and the generation argument
in \Aref{\S8}. Thus \(H_0=1\). By \Aref{Lemma 3.2}, for
\(i\in E_\ell\),
\begin{equation}\label{S:eq:Hresidue}
          H_i/d_i\equiv H_0=1\pmod{\mathfrak l}.
\end{equation}
Indeed columns outside \(E_\ell\) have zero entry in both rows.

Suppose that \(1\ne y\in L\) and \(X_y\in E_\ell\).
Then \(\nu\nmid |y|\), for otherwise \(C_G(y)\le T\), and
the free block of \Aref{Theorem 5.1} at \(X_y\) excludes
\(0\). This is impossible since \(w_{X_y}\ne0\).
For a generator \(t\) of \(P\) put \(i=X_{ty}\).
This is a principal label of degree prime to \(\ell\), so
\(H_i\ne0\). The \(W_\nu\)-block \(K_i\) of \(i\) is again
the block of \Aref{Theorem 5.1}, since \(C_G(ty)=C_T(y)\)
and \(P_\nu\) is central there. Its canonical labels
\(X_{tyu'}\), \(u'\in P_\nu\), are disjoint from the
canonical labels of every \(J_u\), by taking the part
prime to \(\ell\nu\). For fixed \(t\), distinct \(L\)-classes
of \(y\) give disjoint blocks \(K_i\), by taking the
\(\nu\)-regular part and using \(C_G(t)=T\).

Here are the possible intersections \(J_u\cap K_i\). Let
\(g\) be the orbit length of \(y^L\) under \(\Gamma\).
The \(\ell\)-diagonals take the block \(K_i\) through
\[
               \frac{\varphi(R)}r g=\ell^{e-1}g
\]
distinct blocks. Indeed these are indexed by the classes of
\(t^a y\) for unit exponents \(a\), and an exponent stabilizes
the class of \(ty\) precisely when it acts on \(t\) by a
member of the stabilizer of \(y^L\) in \(\Gamma\). The
diagonals preserve \(J_u\). Every point of the intersection
has trivial \(\ell\)-twist by \Aref{Theorem 5.1} at \(\nu\).

The phase \(\beta\) of \Aref{Corollary 5.5} on \(J_u\) is
one. To see this, take a generator of \(\Gamma\), acting
as \(\gamma\) on \(P\). A local diagonal at \(\nu\) fixes
\(X_u\) and realizes \(t'\mapsto (t')^\gamma\) on
\(X_{ut'}\), by choosing the inverse power on \(u\) and
conjugating back. It commutes with the \(\ell\)-action.
It sends \(W_\ell^{-1}v_1\) of that free array to
\(W_\ell^{-1}v_{\gamma^{\pm1}}\). The eigenvalues of
\(\mathsf T_\ell^{-R}\) on these vectors are respectively
\(\beta,\beta^{\gamma^{\pm2}}\), by the translation formula.
Since \(\gamma^2\ne1\bmod\ell\), the claim follows.

Consequently in the coordinates \((c,\omega)\) of that array
we have \(\omega^R=1\), and the diagonal action is simultaneous
unit powering of the two coordinates (up to inverting the
unit), by covariance. A noncanonical position of trivial
\(\ell\)-twist has \(c\ne0\), \(\omega^c=1\). If
\(\ell\mid c\), then \(e\ge2\) and both coordinates have order
at most \(\ell^{e-1}\). Its orbit has size at most
\(\varphi(\ell^{e-1})<\ell^{e-1}g\). Hence all intersections
in question use the single orbit
\[
                 c\in(\ZZ/R)^\times,\qquad \omega=1 .
\]
Whenever \(J_u\cap K_i\ne\varnothing\), the entire orbit is
distributed over the translates of \(K_i\), with \(r/g\)
points in each.

Let \(m_u\) be the scalar product of the two signed vectors
\(R W_\ell^{-1}e_{X_u}\) and \(Q W_\nu^{-1}e_i\). By the
preceding count
\[
                    m_u\in\{0,r/g,-r/g\}.
\]
Indeed their entries on the intersection are signs constant
under the stabilizer of \(i\) in the \(\ell\)-diagonals.
This uses the identity interchanging a diagonal and its inverse
across \(W_\ell\). The same identity at \(\nu\) shows that
\(m_u=m_j\) depends only on the order \(\nu^j\) of \(u\).

We need the full force of the count even if \(f>1\).
Let \(P_0^\nu\) project onto the positions of trivial
\(\nu\)-twist. The expansion \eqref{S:eq:arraylocal} for
primitive \(b\) gives
\[
 V^\nu_b=P_0^\nu W_\nu^{-1}
      \sum_{[u]\ne[1]}(r-\rho_b(u))e_{X_u}
                   - r\sum_{[u]\ne[1]} e_{X_u}.
\]
In fact the \(f^\nu_{b,u}\) for \(u\ne1\) all have
nontrivial twist. Applying \(R W_\ell^{-1}\) and taking
coordinate \(i\), the last sum contributes zero. In the
first term \(W_\nu^{-1}\) can be replaced by \(W_\nu\)
since the input is invariant under inversion at \(\nu\).
As \(i\) has trivial twist, we obtain
\[
 H_i=\frac1Q\sum_{[u]\ne[1]}(r-\rho_b(u))m_u
    =\frac{\nu m_1+\sum_{j=2}^f(\nu^j-\nu^{j-1})m_j}{Q}.
\]
Here the orbit sums over elements of order \(\nu^j\) add
to \(-1\) for \(j=1\) and zero otherwise. This is a convex
combination of the \(m_j\). It is integral at \(\nu\) by
\Aref{Lemma 3.1}, so belongs to \((r/g)\ZZ\), since
\(\nu\nmid r\). By \eqref{S:eq:Hresidue} it is nonzero.
Thus all \(m_j\) are the same signed \(r/g\).

In particular every such \(y\) uses the single orbit in
\(J_u\) for any one fixed generator \(u\) of \(P_\nu\).
There is room for at most one \(\Gamma\)-orbit of classes
\(y^L\ne1\) with \(X_y\in E_\ell\). All \(g\) entries of
\(w\) at the corresponding \(X_{ty}\) are equal, by the
\(\ell\)-diagonals. They are nonzero by \Aref{Lemma 3.2}.
If \(e\ge2\), the bounds through \eqref{S:eq:mu1} already
gave \(w_{X_t}=1\), independently of \eqref{S:eq:centralcondition}.
This contradicts \eqref{S:eq:fiberw}. If \(e=1\), put
\(l=w_{X_t}\). Then \(w_0=\ell-l\), and
\eqref{S:eq:fiberw}, \Aref{Lemma 3.2} and \eqref{S:eq:Hresidue}
give
\[
      1-l=g w_i\equiv -glH_i=\pm rl\pmod\ell .
\]
Hence \(2l\equiv1\bmod\ell\). The bound
\(0<l\le(\ell+1)/2\) in the proof of \cref{S:thm:transitive}
forces equality at the upper endpoint. But the remaining
squared norm there is at most \(l(\ell+1-2l)=0\), excluding
\(i\). This proves the assertion.
\end{proof}
\subsection{A cyclic Sylow subgroup of order the square of a prime}

\begin{theorem}\label{S:thm:square}
In \cref{S:thm:transitive}, if \(R=\ell^2\), the conclusions
hold with no condition \eqref{S:eq:centralcondition}.
\end{theorem}
\begin{proof}
We use only the chain estimates in that proof down to
\eqref{S:eq:zp}. Their derivation for \(e\ge2\) is independent
of \eqref{S:eq:centralcondition}. Thus \(l_1=1\) and \(l_0=1\)
or \(2\). It suffices to exclude the latter. Indeed the
subsequent deduction of the signed array from the canonical
entries uses the condition only for \(e=1\).

Suppose \(l_0=2\) and abbreviate \(b=n_\ell\). We first
prove that every twist \(\tau_i\) on the support of \(b\)
has order at most \(\ell\). We must justify this without
assuming that the local modular level divides \(R\).
For \(a\) prime to \(\ell\), \(n_a\) is fixed by the
local diagonals of parameters reducing into \(\Gamma\)
modulo \(\ell^2\), by covariance. Their squares acting
on a twist of order at least \(\ell^4\) have orbit of
size at least \(\ell^2 r/2\). This exceeds
\(\|n_a\|^2=\ell^2+r(r-1)\) for \(\ell\ge5\).
By integrality such twists are absent.

For \(u\) prime to \(\ell\), inversion belongs to \(\Gamma\),
so the array is unchanged by simultaneously negating both indices.
The swap relation therefore expresses
\(Y(\ell,u)\) as \(W^{-1}Y(u,-\ell)\). The latter input
is a twist power of \(n_u\), with exponent
\(\ell/u\) interpreted modulo the local level, by
\Aref{Lemma 5.2} and translation. Replacing \(u\) by
\(u+\ell^2\) preserves \(n_u\), and changes the exponent
by a multiple of \(\ell^3\). Hence
\[
          Y(\ell,u+\ell^2)=Y(\ell,u)
                           =\mathsf T_\ell^{-\ell}Y(\ell,u).
\]
At a position of twist order exceeding \(\ell\), the
coordinate of \(Y(\ell,u)\) is therefore zero whenever
\(\ell\nmid u\). Its Fourier coefficients have frequencies
satisfying \(\omega^\ell=\tau_i^{-1}\), and are integral.
The vanishing forces all \(\ell\) coefficients equal,
by factoring off one frequency and inverting on
\(\ZZ/\ell\). Thus \(b_i\) is divisible by \(\ell\).
The vector \(b\) is fixed by all local diagonals, so
a nonzero such entry occurs at least \(\ell r/2\) times.
This contradicts the same squared norm bound and proves
the assertion.

Let \(t\) have order \(\ell\) and \(g\) generate \(P\).
The unit entry of \(b\) is \(r-1\), and
\(\langle b,x\rangle=r-1\). Its entries on the \(\ell\)
generator classes are the same integer \(v\), and hence
\(b(X_t)=-\ell v\). But
\[
       \|b\|^2-(r-1)^2=\ell^2+\ell-2,
\]
so \(v=0\). For primitive \(a\), the unit entry of
\(n_a\) is \(r-2\) and \(n_a(X_t)=1\). Indeed this last
entry is independent of \(a\) by diagonal transitivity,
and \eqref{S:eq:wj} and \Aref{(7.2)} give
\(w_{X_t}=\ell+1=1+\ell n_a(X_t)\).

Write \(P_0\) for projection to trivial local twist.
For the real vectors here the modular relation gives
\[
       n_a^{\mathsf t}\mathsf T_\ell b=v_a^{\mathsf t}b,
       \qquad b^{\mathsf t}\mathsf T_\ell b=v_\ell^{\mathsf t}b.
\]
Indeed this is the same calculation as for \(T_a\)
above, using inversion in \(\Gamma\). Both right sides
are \(r(r-1)\). The first equals \(n_a^{\mathsf t}b\),
whereas \(\|b\|^2=r(r-1)+\ell^2\).
On averaging over Galois the nontrivial twists on \(b\)
have mean \(-1/r\), so
\[
 \langle P_0 n_a,P_0 b\rangle=r(r-1),\qquad
                       \|P_0 b\|^2=r^2+1.
\]
As in the proof of \cref{S:thm:transitive}, the norm
\(T_a=\|P_0 n_a\|^2\) and the squared norm \(P_a\)
at order \(\ell\) satisfy
\[
   T_a+P_a\le r^2+1,\qquad
   T_a=r(r-2)-1+P_a/r .
\]
Thus \(T_a\le(r-1)^2\). Removing the unit and \(X_t\)
from these two projections leaves inner product \(2r-2\)
and squared norms at most \(2r-4\) and \(2r\).
This violates Cauchy--Schwarz since
\((2r-2)^2-(2r-4)2r=4\).
\end{proof}
\section{Several primes and a common centralizer}\label{S:sec:combine}
Let \(\pi\) be a finite nonempty set of primes. The following
notation replaces the one-prime notation of the preceding sections.
Suppose that, for each \(\ell\in\pi\), there is a cyclic Sylow
subgroup \(P_\ell\) of order \(R_\ell>1\) satisfying
\begin{equation}\label{S:eq:common}
 C_G(t)=T\quad(1\ne t\in P_\ell),\qquad [N_G(P_\ell):T]=r\ge3
\end{equation}
with the same \(T\) and \(r\) throughout. Only if \(\pi=\{r+1\}\) and \(R_{r+1}\ne(r+1)^2\)
do we assume \eqref{S:eq:centralcondition} at that prime. Write
\[
 R=\prod_{\ell\in\pi}R_\ell,\qquad d=[G:T],\qquad
 k_\ell=(R_\ell-1)/r,\quad N=\sum_\ell k_\ell .
\]
Use indices \(\alpha=(\ell,a)\), where \(a\) labels a nonzero
charge orbit at \(\ell\), meaning an orbit of exponents in
\(\ZZ/R_\ell\). Write \(V_\alpha=V^\ell_a\) and
\(D_\alpha=\Ind_T^G(1-\xi_\ell^a)\). Here \(\xi_\ell\)
is faithful on \(P_\ell\) and trivial on its direct complement
in \(T\). A constant row is a position of common nonzero
coefficient \(c_i\) in all columns. Their set is \(I\), including
the unit with \(c_0=1\). A varying row has at least two
different entries.

\begin{proposition}\label{S:prop:common}
Under \eqref{S:eq:common}, the columns satisfy
\[
 \langle V_\alpha,V_\delta\rangle=r+1_{\alpha=\delta},
 \qquad
 \lambda_i(H)\equiv\deg H\pmod{R\OO},\quad
 d_i\equiv c_i\pmod R\quad(i\in I)
\]
for every integral test \(H\) in the fusion ring of the center.
For \(Z=V^\ell_a\) or any signed coordinate \(f^\ell_{a,t}\),
\begin{equation}\label{S:eq:whole}
           d\ \Bigm|\ \mathfrak m_Z(H)
      :=\sum_i Z(i)d_i\lambda_i(H)=\sum_j H(j)d_j\lambda_j(Z).
\end{equation}
For \(i\) in the union of the supports of the columns at
\(\ell\), one has
\begin{equation}\label{S:eq:pair}
                     \langle\chi_i,D_{\ell,a}\rangle_G=V^\ell_a(i).
\end{equation}
\end{proposition}
\begin{proof}
The one-prime statements on rows and Gram matrices follow
from \cref{S:thm:even,S:thm:transitive,S:thm:cross,S:thm:square}. The congruences combine
by coprimality. Equation \eqref{S:eq:whole} is
\Aref{Proposition 11.1}. Its proof uses only that \(S\)
normalizes the local modular action at \(\ell\), that this
action is integral away from \(\ell\), and that the Fourier
inversions giving these vectors from the \(X_t\) of degree \(d\)
use denominators dividing \(R_\ell\). The proof of
\Aref{Lemma 12.2} gives \eqref{S:eq:pair} verbatim, using that
the canonical positions in \(E_\ell\) are precisely those
of \(\ell\)-elements.

For distinct primes order them as \(\ell<\nu\), so
\(\nu\ge2r+1\). The compression in \Aref{(12.3)} gives
\[
             E_\ell S_\nu e_{X_t}=R_\nu^{-1}e_{X_t}
                          \quad(1\ne t\in P_\ell).
\]
Indeed the \(\nu\)-block of \(X_t\) is the cyclic block
of \Aref{Theorem 5.1}, because \(P_\nu\) is central in \(T\).
Its only principal canonical position at \(\ell\) is \(X_t\).
Noncanonical positions in this block move in orbits of
length at least \(\nu-1\) under the local diagonals at
\(\nu\), by their nontrivial charges. At \(\ell\) all
signed positions and all varying positions are fixed by these
diagonals. At most \(r\) further nonunit positions remain
in \(E_\ell\), by the column norm, including when \(k_\ell=1\).
Thus the compression holds. It extends to every \(V^\ell_a\)
by commutation with the local action at \(\ell\) and generation
as in \Aref{\S8}.

Next \(V^\ell_a\) misses all signed coordinates \(f^\nu_{b,u}\).
For \(b=0\) this follows from canonical separation. For
\(b\ne0\), a stabilizing unit at \(\nu\) reduces to its own
inverse modulo \(\nu\), by the action on the two indices
in \eqref{S:eq:arraylocal}. The orbit has size at least
\((\nu-1)/2\ge r\). Equality would consume the entire
squared norm off the unit. But each signed coordinate has
degree divisible by \(d\) by \eqref{S:eq:whole}, whereas the
column degree is divisible by \(d>1\) and contains the unit
once. Here \(d>1\) follows since \(C_G(P_\nu)=G\) would
give \(r=1\). This excludes equality.

Taking the unit coordinate in the compression on \(V^\ell_a\)
and using \Aref{(8.2)} at \(\nu\) now gives
\(\sum_{[b]}\langle V^\ell_a,V^\nu_b\rangle=r k_\nu\).
If \(R_\nu=\nu\) all summands agree by transitivity. Otherwise
\(k_\nu\ge2(\nu+1)\), and the shift at \(\nu\) is zero.
The signed contributions from varying positions have total
absolute value at most \(r\), by the integral entries and the
squared norm off the unit. Their sum is a multiple of \(k_\nu\),
hence zero. For indices of additive order at least \(\nu^2\)
the orbit length exceeds \(r\). The remaining indices form
one orbit. Thus every varying contribution is zero, proving
the assertion.
\end{proof}

\subsection{Varying rows and individual lifts}
We record separately the degree hypothesis for lifting. In the
cyclic case one can often prove it directly at the varying row.
This will be useful for groups over \(\mathbb F_2\).

\begin{proposition}\label{S:prop:lift}
Let \(N\ge2\), \(p\notin\pi\) a prime, \(Q_0=d_p>1\)
and \(B=d/Q_0\). Fix a prime \(\nu\in\pi\) with
\(k_\nu\ge2\). Assume
\begin{equation}\label{S:eq:ordinaryinput}
 D_{\nu,a}=R^0-\eta\varrho_a,\qquad
          \langle R^0,\varrho_a\rangle=0 ,
\end{equation}
where \(\eta=\pm1\) and the \(\varrho_a\) are distinct
ordinary irreducibles of degree \(B\). Take the following
hypotheses according to the centralizer.
\begin{enumerate}
\item For \(T\) cyclic, assume a varying row of degree prime
to \(p\), or assume \(p\mid d_i\) on every nonunit constant row.
\item Otherwise, assume \(p\mid d_i\) on every nonunit constant
row, \(Q_0>2r(1+\sqrt\nu)\) if \(\nu>r+1\),
and \(Q_0>r(r+2)(1+\sqrt\nu)\) otherwise.
\end{enumerate}
If \(|\pi|>1\) assume \(k_\nu\ge3\).
Then there are positions \(Y_a\) of twist one with
\begin{equation}\label{S:eq:lift}
 \begin{gathered}
  V^\nu_a=C-\eta e_{Y_a},\qquad
  C=\sum_{i\in I}c_i e_i,\qquad \chi_{Y_a}=\varrho_a,\\
  \sum_{i\in I} c_i^2=r,\qquad
  \sum_{i\in I} c_i d_i=\eta B,\qquad d_i\mid c_i d
       \quad (i\in I).
 \end{gathered}
\end{equation}
If \(T\) is cyclic then \(F(C)=R^0\).
\end{proposition}

\begin{proof}
For cyclic \(T\), every column has degree zero by the
cyclic centralizer result. The proof of \Aref{Lemma 12.3}
uses only the Gram matrix and degree zero. Thus
\begin{equation}\label{S:eq:shape}
 V_\alpha=C+\sigma\left(e_{j_\alpha}+b\sum_\delta e_{j_\delta}\right),
 \quad\|C\|^2=r-Nb^2-2b\le r
\end{equation}
with distinct varying rows of one degree \(d_*\), sign
\(\sigma\) and \(b\in\ZZ\). In particular if one varying degree
is prime to \(p\), all are. Under the alternative hypothesis on
constant rows, at least one varying degree is prime to \(p\)
by \eqref{S:eq:whole} at the unit. This last argument works for
noncyclic \(T\) too. Indeed even before knowing degree zero,
any difference of two distinct columns has two unit entries
up to signs, and degree divisible by \(p\). Thus either both
positions have degree prime to \(p\) or neither does. Differences
from a fixed column meet pairwise in one position by their
inner product one. This propagates the prime-to-\(p\) property
to every varying position.

At \(\nu\), use \Aref{Theorem 11.2 and Proposition 11.3}.
Their proofs use \eqref{S:eq:arraylocal}, integrality and the
principal block conclusions above. The digit separation in
Theorem 11.2 uses linear independence of the nonconstant powers of
a primitive \(\nu\)-th root.
For the single orbit at the first digit the partition at that
digit is automatic. Neither argument uses oddness of \(r\).
In particular, if \(a\) has valuation \(\beta\) and \(t\)
has order \(\nu^{\beta+1}\), then
\[
    \deg f_{a,t}=d A_\beta,\qquad
    \deg V^\nu_a=d(1-A_\beta),\qquad
    A_\beta\equiv1\pmod{\nu}.
\]
The proof of \Aref{(12.6)} gives
\(d_i\mid c'_i d A_\beta\) at a constant row at \(\nu\)
with value \(c'_i\), and \(d_{j_a}\mid d A_\beta\)
at the varying row indexed by \(a\). In fact the first
divisibility follows from \(\lambda_{|f_{a,t}|}(i)=c'_i\),
where \(|f|\) is the unsigned label. For \(\nu^2\mid R_\nu\)
the local shift is zero. The second then uses that a nonzero
orbit sum of \(\nu\)-th roots is primitive in the integral
basis of nonconstant powers. For \(R_\nu=\nu\) one instead
uses a difference of two such orbit sums, available since
\(k_\nu\ge2\).

For cyclic \(T\) we already have \(A_\beta=1\). Suppose
then that \(T\) is noncyclic. At any layer where
\(\left|c'_i d A_\beta/d_i\right|\ge r\)
holds on the nonzero local constant rows, the proof of
\Aref{Lemma 12.4} gives
\[
 |1/A_\beta-1|\le 1-1/r+(1+\sqrt{\nu})/Q_0
                              <1-1/(\nu+1).
\]
Indeed these rows contribute at most \((r-1)/r+1/Q_0\)
after division by the absolute signed degree, separating
out the unit. On the local varying rows the degrees
divide \(B A_\beta\) by the prime-to-\(p\) conclusion.
For \(R_\nu>\nu\) there is just one such term per
column. For \(R_\nu=\nu\) their degrees and signs agree
and the net coefficient has square at most
\(1+k_\nu(r-1)<\nu\), as in that proof. The strict
inequality uses the assumed size of \(Q_0\).
It forces \(A_\beta=1\) by its residue modulo \(\nu\).
When \(\nu>r+1\) the required lower bound follows
immediately by reduction modulo \(\nu\), since the
integer reduces to \(r\) and \(\nu\ge2r+1\).

Here is the modification for \(\nu=r+1\). Necessarily
\(R_\nu>\nu\). Take first a charge of additive order
\(\nu\). At this layer \(A_\beta\equiv1\bmod R_\nu\).
Indeed in the degree formula in the proof of
\Aref{Proposition 11.3},
\[
    \deg V^\nu_a=\sum_{[u]}(r-\rho_a(u))\,
                    b^{\mathsf t}\sum_c f_{c,u},
\]
the integer multiplying the orbit deficit is constant
on generators \(u\) by diagonal covariance, since
\(b\) is the complementary Weyl image of the unit
multiplied by the complementary part of \(|G|\).
Nongenerators contribute zero. For a generator the
deficit is \(r+1=\nu\), and there are \(R_\nu/\nu\)
generator orbits. This proves the congruence.
Also \(d\equiv r\bmod R_\nu\) by the free action
of \(P_\nu\) outside its fixed points on the class of
a generator, using \eqref{S:eq:common}. We can now
reduce \(c'_i d A_\beta/d_i\) modulo \(R_\nu\), since
\(d_i\equiv c'_i\not\equiv0\bmod\nu\). This gives the
required bound and \(A_\beta=1\) at this layer.
The local constant part consequently has absolute
degree at most \(B\), since the local shift is zero.
Every other layer satisfies
\(Q_0|1-A_{\beta'}|\le1+|A_{\beta'}|\),
so again \(A_{\beta'}=1\).
Thus the varying degrees at \(\nu\) divide \(B\).

To use \eqref{S:eq:pair}, subtract its formulas at two charges.
The varying position indexed by \(a\) pairs with
\(\varrho_a-\varrho_b\) to a sign. At least one of these
irreducibles occurs, and its degree exhausts that of the
position. As in \Aref{Theorem 12.5}, reindex the two
positions if the assignment is interchanged when \(k_\nu=2\).
Equation \eqref{S:eq:pair} on single columns then gives the
claimed coefficients, with shift zero at \(\nu\).

If there are other primes, write \(C'\) for the common part
at \(\nu\). For any further column \(U\), \(U-C'\) has squared
distance two from each \(-\eta e_{Y_a}\). Its entries on
these \(k_\nu\) labels are equal to an integer \(b'\), and
\(\|U-C'\|^2=1-2\eta b'\ge k_\nu(b')^2\).
The only nonzero possibility has \(k_\nu=3\),
\(b'=-\eta\), with equality. It would give
\(\langle C',U-C'\rangle=0\) but \(\|U\|^2=r+3\).
Thus \(U-C'\) is a signed coordinate orthogonal to \(C'\).
Consequently \(C'=C\) on exactly the global constant set.
The norm, degree, divisibilities and cyclic image now follow.
\end{proof}

\subsection{Moments in a cyclic centralizer}\label{S:sec:moment}

Assume \(T\) cyclic, \(N\ge2\), without a hypothesis on the
degrees at \(p\). We again have \eqref{S:eq:shape}. Use weights
\[
             W_i=c_i d_i\quad(i\in I),\qquad
                   W_*=\sigma(1+Nb)d_*.
\]
The symbol \(*\) represents the varying positions when their
eigenvalues agree. These weights sum to zero, and have no
proper nonempty zero subsum. Indeed one can omit the star
by taking the complement, and the remaining weights reduce
to the positive integers \(c_i^2\) of sum at most \(r\)
at any \(\ell\in\pi\). In particular \(W_*\) is prime to \(R\).

\begin{proposition}\label{S:prop:moments}
Take a column \(Z=V^\nu_a\) with \(a\) of additive order
\(\nu\). For all simple \(j\), every nonzero \(\lambda_j(Z)\)
has positive real part, absolute value at most \(2r\), and
\(d\mid d_j\). Suppose \(X_e=X_{u_e}\) are canonical labels
of elements of order prime to \(R\). On every one of them
the varying eigenvalues coincide and
\(\lambda_i(X_e)\equiv d_{X_e}\bmod R\OO\) also at \(i=*\).
If \(R\mid d_{X_e}\) and \(d_{X_e}\le M\) for every letter,
then
\begin{equation}\label{S:eq:mombound}
  2r(M/R)^j<d\quad\Longrightarrow\quad
   \lambda_L(Z)=0\quad(L\subset X_{e_1}\cdots X_{e_j}).
\end{equation}
Here \(L\) runs through the simple constituents of any such word.
Consequently \(\mathfrak m_Z\) vanishes on any linear
combination of these constituents.
\end{proposition}
\begin{proof}
The spectral assertion is \Aref{Proposition 13.1}.
At a nontrivial local twist the first digit in
\Aref{Theorem 11.2} fixes the relevant orbit sum. At trivial
local twist only the generators of \(P_\nu\) contribute, and
their complementary blocks are disjoint by the cyclic
centralizer result. The argument gives eigenvalues
\(r-\rho_a(t)\), including zero. For the common value on
varying rows use \(\lambda_{X_e}(V_\alpha)=D_\alpha(u_e)=0\)
and subtract two columns of \eqref{S:eq:shape}. Reducing the
remaining equation using \eqref{S:eq:congruence} and
\((W_*,R)=1\) gives the congruence. Thus for a word \(H\)
of length \(j\) the sum \(\mathfrak m_Z(H)/R^j\) belongs
to \(d\OO\), by \eqref{S:eq:whole} and \((d,R)=1\). In every
embedding its absolute value is at most \(2r(M/R)^j\),
by the spectral assertion and positivity of the multiplicities.
The algebraic norm forces zero. The real parts give the
constituent assertion, as in \Aref{Proposition 13.3}.
\end{proof}

\begin{remark}\label{S:rem:mean}
When the eigenvalues of the letters at the column positions are
rational, the factor \(2r\) in \eqref{S:eq:mombound} may be
replaced by \(r\nu/(\nu-1)\le r+1/2\) if \(\nu\ge2r+1\).
Indeed the moment is then rational, and the Galois mean of every
nonzero value \(r-\rho_a(t)\) is \(r+r/(\nu-1)\) since \(a\)
has additive order \(\nu\).
\end{remark}

\begin{corollary}\label{S:cor:allcyclic}
Suppose \(T\) is cyclic, \(N\ge2\), and
\eqref{S:eq:ordinaryinput} holds at all primes with the
same \(R^0,\eta\) and pairwise distinct irreducibles over
the full list. If a varying degree is prime to \(p\),
or \(p\mid d_i\) on all nonunit constant positions,
then \eqref{S:eq:lift} and \(F(C)=R^0\) hold for the
full list, without a lower bound on any \(k_\ell\).
\end{corollary}
\begin{proof}
Some \(k_\ell\ge2\), since \(k_\ell=1\) forces
\(\ell=r+1\). Use \eqref{S:eq:shape} and the
divisibility \(d_*\mid B\) proved at that prime in
\cref{S:prop:lift}. That part of the proof needs only
two indices at the chosen prime. For different
indices \(\alpha,\delta\) in the full list, applying
\(F\) to their difference gives
\[
       \sigma(\chi_{j_\alpha}-\chi_{j_\delta})
                     =-\eta(\varrho_\alpha-\varrho_\delta).
\]
The degree bound forces equality \(d_*=B\) and identifies
the two irreducible images, up to interchange. If there
are at least three indices, comparison with a third
excludes interchange. For two we may reorient
\eqref{S:eq:shape}. We now have \(\sigma=-\eta\) and
\(\chi_{j_\alpha}=\varrho_\alpha\). The pairing
\eqref{S:eq:pair} at the prime with at least two indices
forces \(b=0\). The divisibility on \(I\) follows at the
same prime and the image assertion follows by subtraction.
\end{proof}

\begin{remark}\label{S:rem:positive}
The word exclusion of \cref{S:prop:moments} applies also
to letters \(X_e-\beta_e\mathbf1\) with \(\beta_e\)
a nonpositive integer when \(R\mid d_{X_e}-\beta_e\)
and \(d_{X_e}-\beta_e\le M\). In fact the congruence
used in its proof is the congruence to the degree,
and the shifted letters are actual objects. Equivalently
one may apply the same argument to the shifted products,
then pass to their constituents.
\end{remark}
\section{A compression on the canonical labels}\label{S:sec:compression}

We give a way to compute the eigenvalue on a varying row
before knowing the ordinary character there. In this section
\(T\) is cyclic of order \(R\), so all its prime divisors
are in \(\pi\). Assume \eqref{S:eq:common}, \(N\ge2\) and
\(r\) even. Every \(1\ne t\in T\) has centralizer \(T\),
by taking a nontrivial prime-power part. Two such elements
are conjugate exactly when they are conjugate under
\(\Gamma=N_G(T)/T\), since a conjugation must preserve the
centralizer. This group acts freely off one on \(T\), since
it acts freely on each \(P_\ell\setminus\{1\}\). It is cyclic
of order \(r\), by restriction to any factor, and contains
inversion. Denote by \(\mathcal T\) a set of representatives
of the nonidentity orbits in \(T\).

For a class function \(c\), write
\(x(c)=\sum_{[g]}c(g)e_{X_g}\). Fix a prime \(\nu\in\pi\)
and a charge \(a\ne0\) there. The ordinary character
difference \(D_a=D_{\nu,a}\) is supported on the classes
indexed by \(\mathcal T\), where it has the real nonnegative
values
\[
             D_a(t)=r-\sum_{\gamma\in\Gamma}
                                      \xi_\nu(t^\gamma)^a.
\]
In particular \(Sx(D_a)=S^{-1}x(D_a)\) since \(D_a\) is
invariant under inversion. For a fusion ring element \(X\)
write \(L_X\) for the matrix of multiplication by \(X\).

\begin{theorem}\label{S:thm:compress}
Let \(X=X_u\) have \(u\ne1\) of order prime to \(R\),
\(R\mid d_X\) and \(d_X<d\). For all \(a,b\ne0\) at \(\nu\),
\begin{equation}\label{S:eq:compression}
  \langle L_X x(D_a),x(D_b)\rangle
      =\sum_i V^\nu_a(i)V^\nu_b(i)\lambda_i(X).
\end{equation}
Moreover \(\chi_X(t)=0\) for \(t\in\mathcal T\).
If \(k_\nu\ge2\) and the multiplicities
\([X X_t:X_s]\) for \(t,s\in\mathcal T\) equal a common
integer \(h\) off the diagonal and \(h-c\) on it, then
\[
                      \lambda_*(X)=-cR .
\]
\end{theorem}
\begin{proof}
For each \(\ell\in\pi\) let \(J^\ell_v\) denote the
\(S_{\ell'}\)-block of \(X_v\), \(1\ne v\in P_\ell\).
By the cyclic centralizer theorem it contains every \(X_{vs}\)
with \(s\) in the direct complement of \(P_\ell\) in \(T\),
and every label in it has degree \(d\). The vector \(e_X\)
is fixed by the \(\ell\)-local group by \Aref{Lemma 3.1(2)}.
Thus \(Se_X=S_{\ell'} e_X\) is supported outside every
\(J^\ell_v\), by \(d_X<d\). Consequently \(\lambda_i(X)=0\)
on all these blocks. This proves also the character assertion.

Put \(W=S_\nu\), \(V=S_{\nu'}\), and
\(T=P_\nu\times L\). The vector \(x(D_a)\) is constant
on the sections with prescribed \(\nu\)-part, so is fixed
by \(V\). Explicitly,
\[
 S^{-1}x(D_a)=W^{-1}x(D_a)
      =\sum_{[v]\ne[1]\text{ in } P_\nu}
       (r-\rho_a(v))\sum_{s\in L}W^{-1}e_{X_{vs}} .
\]
For \(s\ne1\) choose a prime \(\ell\mid |s|\). Then
\(e_{X_{vs}}\) belongs to \(J^\ell_{s_\ell}\).
This block is preserved by \(W\). Indeed its coordinate
space is invariant under \(S_{\ell'}\) and the diagonal
complementary twist, and hence under every local action
away from \(\ell\), by the Chinese remainder description
in \Aref{\S3}. The terms with \(s\ne1\) therefore vanish
after multiplication by \(\operatorname{diag}(\lambda_i(X))\).

For \(s=1\) put \(b_a=W^{-1}v_a-rx\), using the notation of
\cref{S:sec:transitive} at \(\nu\). The sum in question is
\(-b_a\), since \(\sum_{[v]\ne[1]}(r-\rho_a(v)) e_{X_v}
=rx-v_a\) and \(Wx=x\). By \eqref{S:eq:arraylocal},
\[
                    -b_a=V^\nu_a+
                 \sum_{1\ne v\in P_\nu}(e_{X_v}-f^\nu_{a,v}).
\]
Every signed position here has ordinary image induced
from \(T\), by \Aref{Theorem 9.1} in the form proved above.
Its value at \(u\) is zero because \(u\ne1\) and its order
is prime to \(R=|T|\). Hence all terms besides \(V^\nu_a\)
again vanish on the nonzero spectrum of \(X\).
This proves \eqref{S:eq:compression} by unitarity and the
Verlinde formula.

Finally take \(a,b\) from different orbits at \(\nu\).
The difference \(x(D_a-D_b)\) has coordinate sum zero
and squared norm \(2R\), by ordinary Fourier orthogonality
on \(T\) and division by \(r\) for the orbits. The matrix
in the hypothesis gives the value \(-2cR\) for its
quadratic form. On the right of \eqref{S:eq:compression}
the difference of the columns has squared norm two and
is supported on varying rows. Their common eigenvalue
is therefore \(-cR\).
\end{proof}

\begin{remark}\label{S:rem:compress}
The comparison uses a single prime for the charges.
The other primes remove the terms with \(s\ne1\).
Replacing \(R\) by a proper divisor of \(|T|\) without
an additional argument for the omitted elements would
invalidate that step.
\end{remark}

\section{A valuation argument at two coordinates}\label{S:sec:endpoint}

\begin{lemma}\label{S:lem:endpoint}
Let \(I\cup\{*\}\) and \(W_i\) be the positions and
weights of \cref{S:sec:moment}. Suppose \(z_i\in\ZZ\) are
nonconstant, and that
\begin{equation}\label{S:eq:vmom}
     \sum_i W_i z_i^j=0 \quad (0\le j<r),\qquad
                    d\mid\sum_i W_i z_i^r .
\end{equation}
There are exactly \(r\) constant rows, of coefficients
\(\pm1\), and \(r+1\) distinct coordinates in all.
After reindexing if necessary, each column has one varying
entry, of coefficient a sign. For some nonzero \(N_0\in\ZZ\),
\begin{equation}\label{S:eq:derivative}
            W_i\prod_{j\ne i}(z_i-z_j)=N_0d
                             \qquad(i\in I\cup\{*\}).
\end{equation}
If \(z_0=A=p^a>1\), \(z_*=0\), and \(|z_i|<A\)
off the unit, then \(p\nmid d_*\).
\end{lemma}
\begin{proof}
There are at most \(r+1\) positions by \eqref{S:eq:shape}.
Were there at most \(r\) distinct coordinates, Vandermonde
inversion would give a zero subsum at each value, impossible.
Thus \(|I|=r\) and all \(c_i\) are signs. The squared norm
leaves a single signed entry per column. In particular
\(|W_*|=d_*\). Apply the moment functional to
\(\prod_{j\ne i}(T-z_j)\). Only its leading coefficient
contributes, and direct evaluation gives
\eqref{S:eq:derivative}. The product is nonzero.

For the last assertion compare the products at \(0\)
and \(*\). For every other position,
\(0<|z_i|<p^a\) implies
\[
                        v_p(A-z_i)=v_p(z_i).
\]
The factor joining \(0\) and \(*\) has valuation \(a\)
on both sides. The two products thus have equal valuation.
Since \(W_0=1\), the assertion follows. In particular one
does not need the auxiliary order \(R\) to be prime, or
the residues of the different positions to be matched
between its prime factors.
\end{proof}

\begin{lemma}\label{S:lem:signs}
In \cref{S:lem:endpoint} suppose \(r=2n\), \(n\ge2\),
\(z_0=A=q^n\), \(z_*=0\), and \(|z_i|<A\) off the unit.
Assume \(q=p^f\),
\[
 d=A^r L,\quad 1/2<L<1,\quad d_p=q^{n^2},\quad
 (d,R)=1,\quad d\equiv r\pmod R,\quad R\mid A+1.
\]
Suppose \(d_*=d/d_p\), \(\sum_{i\in I}z_i\ge0\),
\(R\ge 2r+1\), and \(R\) contains a prime at which \(p\)
has order \(2nf\). Then \(N_0=1\), and the nonunit
constant coordinates contain both signs.
\end{lemma}
\begin{proof}
Modulo \(R\) all \(W_i\) on \(I\) are one.
The power sums of \(z_i\) there vanish through orders
\(1,\ldots,r-1\). Every prime divisor of \(R\) exceeds \(r\).
Newton's identities and the known root \(A\equiv-1\)
give \(\prod_{i\in I}(T-z_i)\equiv T^r-1\bmod R\).
Differentiate at \(A\) and include the factor \(A-z_*\)
to obtain \(N_0d\equiv r\bmod R\).
Moreover
\[
 0<N_0=L^{-1}\prod_{i\in I\setminus\{0\}}(1-z_i/A)
       \le L^{-1}\exp\left(1-\frac1A\sum_{i\in I}z_i\right)
       <2\exp(1)<6 .
\]
Hence \(N_0=1\). At the star,
\(\prod_{i\in I}|z_i|=d_p\), so all these absolute
values are powers of \(p\). Since \(r\) is even, the
residue equation and the indicated prime force every
exponent to be divisible by \(f\). There are only \(n\)
possible absolute values \(1,q,\ldots,q^{n-1}\) off the
unit, but \(2n-1>n\) distinct signed values. This proves
the claim.
\end{proof}
\section{An integral operator from a single orbit of weights}
\label{S:sec:sylowdual}

We prove a version of \Aref{Theorem 15.1} for an arbitrary
root system and a Steinberg endomorphism. The ordinary character ingredient is a central action of
invariant functions on the dual torus. Compare
\cite[Theorem 1.3.9 and Remark 1.3.12]{EteveTrace}
for a categorical version of the central map, and
\cite{LiShotton} for related integrality on the
Gelfand--Graev representation. We give a direct proof
of the particular statement required here. It explains
how the Weyl group denominator disappears, including
at bad primes. All Deligne--Lusztig characters in this
argument are ordinary virtual characters.

Let \(\mathbf G\) be connected reductive in characteristic
\(p\) with Steinberg endomorphism \(F\), so a positive power
is a Frobenius endomorphism. This includes the Suzuki
and Ree endomorphisms. Use \(q\) in this subsection for the
positive scale of \(F\) on the rational root datum, possibly
the positive square root of a field order. Use
\[
 \widetilde G=\mathbf G^F,\qquad Q=|\widetilde G|_p,\qquad
 M=|\widetilde G|/Q.
\]
Choose a reference rational maximal torus \(\mathbf T\)
in a rational Borel. Write \(\mathcal W\) for the absolute
Weyl group and \(Y=X_*(\mathbf T)\) for the cocharacter
lattice, also the character lattice of the dual torus.
Fix compatible identifications of the multiplicative group
of \(\overline{\mathbb F}_p\) with the prime-to-\(p\)
roots of unity in \(\CC\) and with
\((\mathbb Q/\ZZ)_{p'}\). For a \(\mathcal W\)-orbit
\(\Omega\subset Y\), put
\[
        f_\Omega(s)=\sum_{\lambda\in\Omega}\lambda(s).
\]
Here we conjugate the semisimple dual element \(s\) into
the reference dual torus over the algebraic closure, and
read the values as complex roots of unity. The sum is
independent of the conjugation. Let \(s_\rho\) denote a
semisimple parameter of the rational series of
\(\rho\in\Irr\widetilde G\). Only its geometric class
matters.

\begin{theorem}\label{S:thm:sylowdual}
With \(e_\rho\) the ordinary primitive central idempotents,
put
\[
     z_\Omega=\sum_{\rho\in\Irr\widetilde G}
                         f_\Omega(s_\rho)e_\rho .
\]
Then \(Qz_\Omega\in Z(\mathcal O\widetilde G)\), where
\(\mathcal O\) is the ring of algebraic integers. The
same conclusion holds on any central quotient, with
\(s_\rho\) read on the inflated characters.
\end{theorem}

\begin{proof}
Write \(F_*=q\sigma\) on \(Y\otimes\mathbb R\).
Only \(F_*\) needs to preserve \(Y\). A power of \(F_*\)
is a scalar power of \(p\), and \(\sigma\) normalizes
\(\mathcal W\). For \(w\in\mathcal W\)
put \(d=w\sigma\) and \(F_d=\operatorname{Ad}(\dot w)F\).
Transport the torus with this rational structure to
\((\mathbf G,F)\) by Lang's theorem. Denote its finite
group by \(T_d\). To evaluate a weight use the point
of \(T_d\) given by
\begin{equation}\label{S:eq:dualpoint}
         t_{\lambda,d}=(qd-1)^{-1}\lambda\bmod Y .
\end{equation}
Indeed, before transport the torus points are written in
\(Y\otimes(\mathbb Q/\ZZ)_{p'}\), and \(qd-1\) has
determinant prime to \(p\). The quotient
\(Y/(qd-1)Y\) maps isomorphically to the fixed points
by \eqref{S:eq:dualpoint}. With dual torus convention as
in \cite[Chapter 7]{Carter} and \cite{DM}, if \(\theta\) corresponds
to the dual point \(s_\theta\), then
\[
                \theta(t_{\lambda,d})=\lambda(s_\theta).
\]
To see the convention explicitly, the dual point in the
dual coordinates is a homomorphism \(Y\to
(\mathbb Q/\ZZ)_{p'}\) annihilating \((qd-1)Y\).
The character on a fixed point represented by \(y\)
pairs this homomorphism with \((qd-1)y\). This is the
dual isogeny convention, with the transpose on the
opposite lattice. Reversing both identifications has
no effect on the argument.

For a character \(\chi=\sum m_\rho\rho\) of
\(\widetilde G\), write
\[
  P_{d,\chi}(t)=\sum_{\theta\in\Irr T_d}
              \langle\chi,R_{T_d}^{\mathbf G}(\theta)\rangle
                   \theta(t),\qquad
  \eta_d=\epsilon_{\mathbf G}\epsilon_{\mathbf T_d}.
\]
We use the character and Steinberg formulas for a
Steinberg endomorphism \cite[Chapter 7]{Carter}.
See also \cite[Theorem 4.2, (7.6.3), (7.14.2) and \S11]{DL}.
For ordinary Frobenius the regular character formula is
\cite[Proposition 2.8]{GeckGuide}. To recall its derivation,
for each \(T_d\) sum the torus inductions over \(\theta\).
By character orthogonality the sum vanishes off the
unipotents and equals \(|T_d|\) times the Green function
there. Multiply by \(\eta_d M/|T_d|\) and average over \(d\).
On unipotents this gives \(M\) times the Steinberg character,
hence \(MQ\) at the identity and zero elsewhere. Thus one
obtains the regular character. Separating the series now gives
\begin{equation}\label{S:eq:dualaverage}
 \frac{\operatorname{Tr}_\chi(z_\Omega)}{M}
 =\frac{1}{M}\sum_\rho m_\rho\rho(1) f_\Omega(s_\rho)
 =\frac{1}{|\mathcal W|}\sum_{d\in\mathcal W\sigma}\sum_{\lambda\in\Omega}
           \eta_d\frac{P_{d,\chi}(t_{\lambda,d})}{|T_d|},
\end{equation}
where \(d\) runs over \(\mathcal W\sigma\). In fact
each torus character contributes to just its own series,
and \(R_{T_d}^{\mathbf G}(\theta)(1)=\eta_d M/|T_d|\).

Group the pairs \((d,\lambda)\) by the
\(\mathcal W\)-orbit of the indexed sequence
\[
                         ((qd)^j\lambda)_{j\in\ZZ}.
\]
Simultaneous conjugation of \(d\) and translation of
\(\lambda\) by \(b\in\mathcal W\) do not change the
summand. A representative of \(b\) transports the two
twisted torus data into each other, up to a change of
lift in the torus, removed by Lang's theorem there.
After transport into \((\mathbf G,F)\) the pairs are
rationally conjugate.

Using \(qd= w F_*\) ensures that the
span is defined over \(\QQ\) even for the exceptional
isogenies. Fix one sequence. Let \(\mathbf S\subset\mathbf T\)
be the connected torus with rational cocharacter space
spanned by this sequence and put
\(\mathbf L=C_{\mathbf G}(\mathbf S)\). Its Weyl group
\(\mathcal W_L\) is exactly the pointwise stabilizer
of the sequence, by the definition of the centralizer.
The pairs with this very sequence are precisely
\((ad,\lambda)\), \(a\in\mathcal W_L\). Indeed the two
operators must agree on the span, which they preserve.
As there are \(|\mathcal W|/|\mathcal W_L|\) sequences
in the orbit, its contribution is an average over
\(\mathcal W_L\).

Work in the rational structure \(F_d\). The point
\(t=t_{\lambda,d}\) lies in \(\mathbf S\), since the
inverse in \eqref{S:eq:dualpoint} preserves the span.
It is unchanged for all \(ad\). The connected group
\(\mathbf H=C_{\mathbf G}(t)^\circ\) contains \(\mathbf L\),
and \(\mathbf L=C_{\mathbf H}(\mathbf S)\) is a rational
Levi subgroup of \(\mathbf H\). Write \(H=\mathbf H^{F_d}\).
For \(a\in\mathcal W_L\) choose \(b_a\in\mathbf L\)
with \(b_a^{-1}F_d(b_a)=\dot a\). The tori
\({}^{b_a}\mathbf T\) give precisely the terms indexed
by \(ad\), and \(b_a\) fixes \(t\). Their signs are
\(\epsilon_{\mathbf G}\epsilon_{\mathbf L}\) times the
corresponding signs for \(\mathbf L\).

For each resulting torus \(S\) the semisimple character
formula \cite[Theorem 4.2]{DL} gives, in this common rational
structure,
\[
 \frac{P_{S,\chi}(t)}{|S|}=
 \frac1{|H|}\sum_{u\in H_{\rm uni}}
                   \chi(tu)\overline{Q_{S}^{\mathbf H}(u)},
\]
where \(Q_S^{\mathbf H}\) is the Green function. Indeed in
the scalar product defining \(P_{S,\chi}\), decompose the argument
as \(xv\) with \(x\) semisimple and \(v\) commuting unipotent.
Sum the character formula over the characters of \(S\).
Orthogonality forces the conjugate of \(x\) to be \(t\).
The conjugate of \(v\) ranges over the unipotents of \(H\),
since commuting unipotents belong to the connected centralizer.
The sum over conjugators cancels the order of the ambient group
in the scalar product. This gives the displayed normalization. By the uniform expansion of the Steinberg
character of \(\mathbf L^{F_d}\) and transitivity of
Deligne--Lusztig induction \cite{Carter,DM}, the orbit
contribution to \eqref{S:eq:dualaverage} becomes
\begin{equation}\label{S:eq:duallevi}
  \frac{\epsilon_{\mathbf G}\epsilon_{\mathbf L}}{|H|}
     \sum_{u\in H_{\rm uni}}\chi(tu)
             \overline{R_{\mathbf L}^{\mathbf H}
                           (\mathrm{St}_{\mathbf L})(u)} .
\end{equation}
Here the characters of \(\widetilde G\) are pulled back
by the same Lang transport throughout. Explicitly, on
unipotents the Green functions are the values of the
torus inductions of \(1\) in \(\mathbf H\). In the
signed average of those inductions one may first induce
to \(\mathbf L\), where the signed average is
\(\mathrm{St}_{\mathbf L}\), and then induce to
\(\mathbf H\). One can choose parabolics compatibly
for this transitivity. The resulting character is
virtual, which is all that is needed.

Finally sum over \(H\)-classes in \eqref{S:eq:duallevi}.
The coefficient of \(\chi(tu)\), apart from sign and
an algebraic integer, is \(1/|C_H(u)|\).
The trace of a class sum \(K_{tu}\) on \(\chi\) is
\(|\widetilde G|\chi(tu)/|C_{\widetilde G}(tu)|\).
Multiplying \eqref{S:eq:dualaverage} by \(MQ\) therefore
expresses \(\operatorname{Tr}_\chi(Qz_\Omega)\) as
the trace of a combination of class sums with the
integral factors
\[
                    [C_{\widetilde G}(tu):C_H(u)] .
\]
In particular no connectedness of the full semisimple
centralizer was used. Since the irreducible traces
separate central elements, this proves the assertion.
The group algebra map onto a central quotient preserves
integrality and gives the asserted eigenvalues there.
\end{proof}

\subsection{The test for ordinary parameters}

Suppose \(G\) is a central quotient as above. Fix an integer
\(R>1\) prime to \(p\) and a label \(i\) such that
\begin{equation}\label{S:eq:orbitinput}
         \lambda_i(X_g)\equiv |g^G|\pmod{R\OO}
                            \qquad (g\in G).
\end{equation}
This holds on the constant positions of \cref{S:prop:common}.
Let \(u_i=(d_i)_p\), \(n_{i\rho}=[\chi_i:\rho]\rho(1)\) and
\(\mathcal S_i=\{\rho:n_{i\rho}>0\}\).
For any central element \(z=\sum_{[g]}a_g K_g\) written
in ordinary class sums, define \(J(z)=\sum_{[g]}a_g X_g\).
By \eqref{S:eq:can},
\begin{equation}\label{S:eq:mean}
  \lambda_i(J(z))=\frac1{d_i}\sum_{\rho\in\mathcal S_i}
                 n_{i\rho}\,\omega_\rho(z),
\end{equation}
where \(\omega_\rho\) is the ordinary central character.
\begin{theorem}\label{S:thm:syloworbit}
Assume \eqref{S:eq:orbitinput}. For a Weyl orbit \(\Omega\)
of size \(a\), set
\[
      \Delta_j=a-\frac{1}{d_i}\sum_{\rho}
                n_{i\rho}\sum_{\lambda\in\Omega}
                             \lambda(s_\rho)^j
                         \qquad(j\in\ZZ).
\]
Then \(u_i\Delta_j/R\) is an algebraic integer.
In particular
\begin{equation}\label{S:eq:syloworbit}
 R>2a u_i\quad\Longrightarrow\quad
 \lambda(s_\rho)=1\quad
  (\lambda\in\Omega,\ \rho\in\mathcal S_i).
\end{equation}
More precisely, let \(e\) be the least common multiple
of the orders of the values on the right. If \(R>a u_i\)
then
\begin{align}
 \Delta_j&=\begin{cases}
        0&e\mid j,\\ R/u_i&e\nmid j ,
                     \end{cases} \label{S:eq:orbitdisk}\\
 e&\mid R(d_i)_{p'},\qquad
                e\le \frac{R}{R-au_i}. \label{S:eq:orbitorder}
\end{align}
\end{theorem}

\begin{proof}
For \(j\ne0\), use \(z_{j\Omega}\) on \(G\). By
\eqref{S:eq:mean}, \(\Delta_j\) is the difference
of the eigenvalues of \(J(z_{j\Omega})\) at the unit and
at \(i\). Here the trivial character belongs to the series
of \(1\). Theorem~\ref{S:thm:sylowdual} and
\eqref{S:eq:orbitinput} give \(Q\Delta_j/R\in\mathcal O\).
In the definition of \(\Delta_j\) all the weights are
roots of unity, so \(d_i\Delta_j\in\mathcal O\).
Since \(R\) is prime to \(p\), the greatest common
divisor of \(Q\) and \(Rd_i\) is \(u_i\). This proves
the first claim, including \(j=0\) by inspection.

Suppose \(R>a u_i\). The algebraic integer
\[
  1-\frac{u_i\Delta_j}{R}
     =1-\frac{a u_i}{R}+
        \sum_{\rho,\lambda}\frac{u_i n_{i\rho}}{R d_i}
                              \lambda(s_\rho)^j
\]
is a convex combination of roots of unity with a
positive contribution at \(1\). If \(e\nmid j\), a
distinct root occurs, and every conjugate has absolute
value strictly less than one. The norm forces the
integer to vanish. This proves \eqref{S:eq:orbitdisk}.
For \(e>1\) Fourier inversion shows that each nonidentity
\(e\)-th root has mass \(R/(e u_i)\) in the measure
\[
            \sum_{\rho,\lambda}
                   (n_{i\rho}/d_i)\,\delta_{\lambda(s_\rho)} .
\]
The mass at \(1\) is \(a-R/u_i+R/(e u_i)\). Multiplying
the former by \(d_i\) gives an integer and the latter
is nonnegative. This proves \eqref{S:eq:orbitorder}, also
valid for \(e=1\). If \(R>2au_i\) the upper bound is
less than two.
\end{proof}

\subsection{The degrees in the unipotent series}
We spell out the small amount of divisibility needed for
ordinary Frobenius in types \(A,B,C,D\), including graph
twists. Here the connected group is semisimple with irreducible
root system, of rank \(m\). The following proof works whenever
the commutator subgroup of the Sylow group contains the nonsimple
root subgroups in the rational sense made precise below.

\begin{lemma}\label{S:lem:unipotent}
In a simple central quotient in these families, every nontrivial
ordinary unipotent irreducible has degree divisible by \(p\)
when the diagram is simply laced or \(q>2\).
\end{lemma}
\begin{proof}
Work before the central quotient. Write \(P\) for the rational
unipotent radical of a rational Borel, with \(P_2\) its subgroup
of heights at least two. For each Frobenius orbit \(\delta\)
of simple roots the quotient \(P/P_2\) has a coordinate
\((\mathbb F_{q^{|\delta|}},+)\). All these coordinates are
independent, by the root group description and Lang's theorem
on the connected kernel.

First \(P_2\subset[P,P]\) in the stated range. For a simply
laced diagram or odd \(p\), filter the positive radical by
height, and write \(A_j=P_j/P_{j+1}\) for the successive
rational vector groups. Commutation gives a rational
bilinear bracket \(A_1\times A_{j-1}\to A_j\).
Its values span \(A_j\), as one sees by extending scalars in
the linear map on the tensor product. Every nonsimple positive
root is a sum of a simple root and a positive root. The
relevant structure constant is \(\pm1\) in the simply laced
case and can also be \(\pm2\) for a double bond
\cite[Chapters 1--2]{Carter}. Descending on height gives the claim.
For a double bond with \(p=2,\ q>2\), the group is split.
In any rank two subsystem of type \(B_2\), with the short
simple root second, the simple commutator gives the two
higher root parameters \(st,st^2\), up to signs.
As \(s,t\) vary their additive span is the entire plane,
by taking two distinct nonzero values of \(t\).
The two higher subgroups commute. In a subsystem of type
\(A_2\) the single parameter \(st\) suffices. Each nonsimple
root is nonsimple in one such plane by subtracting a
simple root. This proves the claim also in this case.

Let \(\mathcal U\) be the regular unipotent set. Its elements
are in unique Borels and in \(P\) are characterized by
all simple coordinates being nonzero \cite[Chapter 5]{Carter}.
The mean of an ordinary character over \(\mathcal U\)
can thus be computed on this subset of \(P\). Averaging
over \(P_2\) first leaves just the linear constituents
of the restriction. A nonlinear constituent has degree
a multiple of \(p\). Every linear constituent contributes
a product of factors \(1\) or \(-1/(q^{|\delta|}-1)\),
all congruent to one in \(\ZZ_{(p)}\) modulo \(p\).
Consequently the mean is congruent to the degree modulo \(p\).

We verify why the mean is zero for every nontrivial unipotent
irreducible. Index rational torus classes by conjugacy in the
coset \(\mathcal W\sigma\). For a representative \(w\) write
\(t_w=|T_w|\), \(r_w=|C_{\mathcal W}(w)|\), and let \(G_w\)
denote the Green function extended by zero. The semisimple
value formula and torus orthogonality give
\[
   G_w=t_w^{-1}\sum_{\theta\in\Irr T_w} R_{T_w}(\theta),
 \qquad \langle G_w,G_y\rangle=\delta_{wy}r_w/t_w.
\]
Each \(G_w\) is one on \(\mathcal U\)
\cite[Example 3.6]{GeckGuide}. The proportion of
\(\mathcal U\) is \(q^{-m}\), by the Borel count above,
since the split Borel torus has order
\(\prod_\delta(q^{|\delta|}-1)\). Also
\(\sum_w t_w/r_w=q^m\). Indeed average the torus order
\(\det(q-w)\) over the coset. Every positive exterior power
of the reflection representation has zero invariants,
since an invariant belongs to the exterior power of
every reflecting hyperplane, and the simple root normals
span. Thus the norm of the projection of \(1_{\mathcal U}\)
onto the \(G_w\) equals its norm. We obtain
\[
        q^m1_{\mathcal U}=\sum_w(t_w/r_w)G_w .
\]
Projection to the unipotent series leaves on the right
just \(\sum_w R_{T_w}(1)/r_w=1\)
\cite[Remark 4.1]{GeckGuide}. This gives the claimed mean.
Inflation from the central quotient preserves the degree
and the unipotent series.
\end{proof}

\begin{corollary}\label{S:cor:detect}
Under the hypotheses of \cref{S:lem:unipotent}, suppose that
for a nonunit constant position \(i\), the test of
\cref{S:thm:syloworbit} with \(u_i=1\) forces every occurring
semisimple parameter to be the identity. Then \(p\mid d_i\).
\end{corollary}
\begin{proof}
Otherwise all constituents are unipotent, and none is trivial
by canonical separation. Apply \cref{S:lem:unipotent}.
\end{proof}
\section{Passing from moments to ordinary characters}\label{S:sec:variance}

The next criterion separates the task of finding a conjugacy
class from the task of recovering individual ordinary characters.
We first record the dimension argument, following the linear
Kneser inequality in \Aref{Lemma 22.2}.

\begin{lemma}\label{S:lem:quadratic}
Let a set of at most \(r+1\) positions carry weights \(W_i\)
having no nonempty proper zero subsum. Suppose two functions
\(x,y\) satisfy
\[
 \sum_i W_i x_i^a y_i^b=0
 \qquad(a,b\ge0,\ a+2b\le K),\qquad
       K\ge2,\quad 2K-\lceil K/2\rceil\ge r .
\]
If \(x\) is nonconstant, then \(y\) agrees with a polynomial
of degree at most two in \(x\). In particular suppose
\(x_i\) are real, \(y_i\ge0\), \(x_0>0\) is a strict
maximum, \(y_0=x_*=y_*=0\), and positive and negative
\(x_i\) both occur off \(0\). Then \(y=0\).
\end{lemma}
\begin{proof}
Let \(U_j\) be the space of polynomials evaluated in these
two functions with respective weights one and two, of
weighted degree at most \(j\). No \(U_j\) with \(j\le K\)
contains an indicator of a nonempty proper subset. Its
dimension is at most \(r\). At least \(K+2\) distinct
\(x\)-values occur, since otherwise the Vandermonde equations
would give a zero subsum at each value. If \(1,x,x^2,y\)
were independent, multiply \(\lfloor K/2\rfloor\) copies
of \(U_2\) and one copy of \(U_1\) when \(K\) is odd.
At each step the dimension of the space of products is
at least the sum of the two dimensions minus one, by
\Aref{Lemma 22.2}. This gives
\(\dim U_K\ge1+2K-\lceil K/2\rceil>r\), impossible.
Thus \(y\) is quadratic in \(x\). In the final case
it is a multiple of \(x(x_0-x)\), and the signs force
that multiple to vanish.
\end{proof}

We will also use the following direct variant. If in the
same weighted set the moments in two functions \(x,z\)
vanish through total degree \(r-1\) with \(r\ge3\), and
\(x\) is nonconstant, then \(z\) is affine in \(x\).
Indeed if \(1,x,z\) were independent, multiplying their span
\(r-1\) times would give dimension at least \(2r-1>r\).

\begin{proposition}\label{S:prop:separation}
Let \(G\) be nonabelian simple. Suppose \eqref{S:eq:common} holds with \(T\) cyclic, and use
\eqref{S:eq:ordinaryinput} and \eqref{S:eq:lift}. Let \(\mathcal U\)
be an inverse-closed union of nonidentity classes and put
\(K=\sum_{g\in\mathcal U}g\), \(X=J(K)\). Suppose no product
of fewer than \(r\) members of \(\mathcal U\) meets the support
of \(D_{\nu,a}\), and let
\(\beta=\omega_{\varrho_a}(K)\). Impose the following two conditions.
\begin{enumerate}
\item every constituent \(H\) of any word through length \(b\)
in the summands of \(X\) satisfies \(\lambda_H(V^\nu_a)=0\),
where \(2b-\lceil b/2\rceil\ge r\).
\item on the nonunit constant positions the \(\lambda_i(X)\)
take values strictly above and strictly below \(\beta\).
\end{enumerate}
Then the constant positions lift the distinct terms of \(R^0\)
individually. In particular, if \(R^0\) contains a character
of prime-power degree greater than one, this contradicts
simplicity of the center.
\end{proposition}
\begin{proof}
The values of \(D=D_{\nu,a}\) here are zero off the conjugates
of \(t\in T\) having nontrivial \(\nu\)-part. On that set they
are \(r-\sum_{\gamma}\xi_\nu(t)^{a\gamma}\).
The norm squared is \(r+1\) by ordinary orthogonality on \(T\),
since each relevant orbit has size \(r\). Its trivial coefficient
is one. Extending characters linearly to the group algebra,
\[
 0=D(K^j)=\sum_{\rho} [D:\rho]\rho(1)\omega_\rho(K)^j
                        \qquad(0\le j<r).
\]
The trivial character is the only irreducible with class scalar
\(|\mathcal U|\), by faithfulness of the other irreducibles
of the simple group \(G\). Thus at least \(r+1\) distinct scalars
occur by Vandermonde inversion. Equality in the norm bound
shows that every coefficient on the support is a sign, and
all the scalars there are distinct.

On \(I\cup\{*\}\), with the star equal to \(Y_a\), put
\[
      x_i=\lambda_i(X)-\beta,\qquad
      y_i=\lambda_i(J(K^2)-X^2).
\]
By \eqref{S:eq:mean}, \(x_i\) is the mean of
\(\omega_\rho(K)-\beta\) on the constituents of \(\chi_i\),
with probabilities \(n_{i\rho}/d_i\), and \(y_i\) is the
variance. These are real since \(K\) is self-adjoint.
The varying position has \(x_*=y_*=0\) by the individual
lift. At the unit \(x_0>0\) is a strict maximum and \(y_0=0\),
since no other position here has the trivial constituent.
Every canonical term of \(J(K^2)\) occurs in \(X^2\),
by \Aref{Proposition 22.1}. It follows that all the required
mixed moments in \cref{S:lem:quadratic} vanish by \eqref{S:eq:whole}
and the first assumption. The weights are \(W_i=c_i d_i\)
on \(I\) and \(W_*=-\eta B\), with no proper zero subsum
as in \cref{S:sec:moment}. Hence every variance is zero.

All \(r\) terms of \(R^0\) must occur among the \(\chi_i\)
on \(I\), by \(F(C)=R^0\). No such \(\chi_i\) contains two
of them because their scalars are distinct. As \(|I|\le r\),
each has a unique position and those positions have different
scalars. An additional constituent at a position could not
cancel against another position for the same reason. The
coefficients are signs, so the multiplicities are one.
Apply \Aref{Lemma 2.1} to the center for the last assertion.
\end{proof}
\section{An annihilator and a small negative term}\label{S:sec:annihilator}
Keep the hypotheses of \cref{S:prop:moments}. In that proposition
the statement about \(j\) concerns a single value of the ring
character at \(j\). We now give a condition for a product in the
ring itself to vanish.

\begin{proposition}\label{S:prop:annihilator}
Let \(H\) be a simple label with \(R_\nu\mid d_H\) and
\(d_H\ne d\). For a charge \(a\) of additive order \(\nu\)
one has
\[
                    H V^\nu_a=0 .
\]
Consequently \(\chi_H\) vanishes on the support of
\(D_{\nu,a}\).
\end{proposition}
\begin{proof}
Use the local and complementary matrices at \(\nu\).
By \Aref{Lemma 3.1}, the local group fixes \(e_H\).
Thus \(S e_H=S_{\nu'} e_H\) has support at positions of
trivial \(\nu\)-part of twist, since the complementary
action commutes with the local one. By the trivial local
twist part of the proof of \Aref{Proposition 13.1}, on
that set \(\lambda_j(V^\nu_a)\) can be nonzero only on
the complementary blocks at \(X_t\) for generators \(t\)
of \(P_\nu\). Indeed only generators contribute in the
local Fourier formula since \(a\) has additive order \(\nu\).
By the cyclic centralizer theorem of \Aref{Theorem 9.1} as extended above, all
positions in those blocks have degree \(d\).
Thus \(H\) lies outside them, and \(S_{\nu'}e_H\)
vanishes on them. This proves
\(\lambda_j(H)\lambda_j(V^\nu_a)=0\) at every \(j\).
The ring characters separate elements. Applying \(F\)
gives the last assertion.
\end{proof}

Write \([L:i]\) for the multiplicity of a simple label
\(i\) in \(L\). For any labels \(H,L\) we have
\begin{equation}\label{S:eq:projection}
       \langle\chi_H,\chi_L\rangle_G
         =\sum_{[g]}[H X_g:L]
         =\sum_{[g]}[H^* L:X_g].
\end{equation}
In fact the right adjoint of \(F\) applied to the unit
is the sum of the \(X_g\), and the projection formula
and rigidity give the two equalities.

\begin{corollary}\label{S:cor:negterm}
Assume in addition \eqref{S:eq:lift} for this charge, with
\(F(C)=R^0\). Let \(H\) be as in \cref{S:prop:annihilator}
and \(d_H<B\). Assume \(H\) is canonical or \(d_H^2<B\). Then
\begin{equation}\label{S:eq:negterm}
 \sum_{i\in I\setminus\{0\}} c_i [H^*H:i]=-1 .
\end{equation}
If \(H=X_u\) is canonical, there is an \(i\) with
\(c_i<0\), \(d_i\le d_H^2\), such that
\[
  0<\langle\chi_i,\chi_H\rangle_G,\qquad
                   \chi_i\le\overline{\chi_H}\chi_H
\]
in the ordinary character order. Moreover \(\chi_H\)
contains a negative term of \(R^0\) if the coefficient
of the unit in \(R^0\) is one. When \(d_H^2<B\), the
same conclusion about a negative term holds for \(\chi_i\).
\end{corollary}
\begin{proof}
Since \(\chi_{Y_a}\) is irreducible of degree \(B\), it
cannot occur in \(\chi_H\). If \(H=X_u\), the first
sum in \eqref{S:eq:projection} with \(L=Y_a\) is therefore
zero. It includes the multiplicity of \(Y_a\) in \(H H^*\).
This multiplicity is also zero whenever \(d_H^2<B\) by
degree alone. Take the coefficient of \(H\) in
\(H V^\nu_a=0\) and use rigidity, obtaining
\eqref{S:eq:negterm}. Choose any negative term contributing
to this sum. Applying \(F\) gives the character inequality,
and when \(H\) is canonical \eqref{S:eq:projection} gives
the positive inner product. In that case
\(\langle\chi_H,R^0\rangle_G=0\), by
\cref{S:prop:annihilator} and \(d_H<B\). The unit contributes
one under the stated hypothesis, proving the assertion.
Finally when \(d_i<B\) we have
\(\langle\chi_i,R^0\rangle_G=
\langle\chi_i,D_{\nu,a}\rangle_G=c_i<0\)
by \eqref{S:eq:pair}.
\end{proof}
\clearpage
\part{The action at a second prime}
\section{The cyclic centralizer}\label{P:sec:torus}
For this part fix a Sylow prime \(\ell\) and write \(R=\ell^e\) for
the order of a Sylow subgroup \(P\), with \(e\ge1\).
The purpose is to determine how the action at the chosen prime
interacts with the action at the other primes. We keep the
notation of \cref{S:sec:input}. A geometric block at a prime is a
class of labels giving the same reduced fusion character at a
specified place. By \Aref{Lemma 3.2} the local modular group
preserves every such block. Put \(f_u=|C_G(u)|\).
We make two hypotheses.

Assume from now through Part II that \(P\) is cyclic, that
\(3\le r=[N_G(P):C_G(P)]<\ell-1\), and that there is a
cyclic subgroup \(T\) such that
\[
             C_G(t)=T=P\times L\qquad(1\ne t\in P).
\]
We impose no condition on \(C_G(s)\) for \(1\ne s\in L\).
Write \(m=|L|,\ d=D/(Rm),\ k=(R-1)/r,\ \Gamma=N_G(P)/T\).
Again \(W=S_\ell\) and \(V=S_{\ell'}\). Denote the principal
geometric \(\ell\)-block by \(B\). Use a faithful character
\(\lambda\) of \(P\), extended trivially on \(L\), and put
\(\rho_a(t)=\sum_{\gamma\in\Gamma}\lambda(t)^{\gamma a}\)
for \(a\bmod R\). The starting result is
\Aref{Theorem 9.1}, with the parity restriction removed
in \cref{S:thm:even}. We recall it to fix the notation.

\begin{theorem}[Cyclic centralizer]\label{P:thm:torus}
Choose one \(t\) from each nonidentity \(\Gamma\)-orbit in \(P\).
\begin{enumerate}
\item The \(V\)-blocks \(J_t\) containing \(X_t\) are disjoint.
Each consists of \(m^2\) labels of degree \(d\), and
\[
            B\cap J_t=\{X_t\},\qquad
            mV e_{X_t}=\sum_{i\in J_t}e_i .
\]
\item There are \(Rk\) distinct positions \(Z_{a,t}\) in \(B\),
one for every \(a\bmod R\) and each chosen \(t\), with
\[
  Z_{0,t}=X_t,\qquad \chi_{Z_{a,t}}=\Ind_T^G\lambda^a,\qquad
            \tau_{Z_{a,t}}=\lambda(t)^{-a}.
\]
They all have degree \(d\) and include every position of \(B\)
with nonidentity local twist.
\item For nonzero indices modulo \(R\) the integral columns
of \cref{S:thm:even} satisfy
\begin{equation}\label{P:eq:torusind}
  F(V_a)=\Ind_T^G(1-\lambda^a),\quad V_a(0)=1,\quad
       \langle V_a,V_b\rangle=r+1_{[a]=[b]} .
\end{equation}
Each has degree zero. Its support contains at most \(r\)
nonunit labels, all of degree prime to \(\ell\).
\end{enumerate}
\end{theorem}
\begin{proof}
This is \Aref{Theorem 9.1} with its extension to even
\(r\) in \cref{S:thm:even}. We recall the notation for
the formulas from \Aref{\S8} used with this result.
Write \(\mathcal L\) for the set of the \(Z_{a,t}\)
in part (2), and let \(D_0\) be the local subrepresentation
generated by the \(e_{X_t}\) for \(1\ne t\in P\).
It is spanned by the basis vectors in \(\mathcal L\)
and the columns \(V_a\). For \(w=RW^{-1}e_0\) one has
\(w_J=1\) on \(\mathcal L\). The compression of \(V\)
to \(B\) acts by \(1/m\) on \(D_0\), by part (1) and
commutation with the local action. The level of the
local action is \(R\). We take the block of a Weyl
matrix to mean a minimal nonempty set of coordinates
whose span is invariant under it. For the complementary
action these sets are preserved by the full complementary
group, since translations are diagonal and the group is
generated by the Weyl matrix and translations.
\end{proof}

\section{Separating the coordinates with nonidentity twist}\label{P:sec:resolution}

Keep \(T=P\times L\), \(d\), \(m\), \(B\), \(\mathcal L\) from
Theorem~\ref{P:thm:torus}. Fix a generator \(g\) of \(P\) and
write \(\zeta=\lambda(g)\) and \(R=\ell^e\).
In \(Z_{c,t}\), write \(t=g^v\). Thus \(\mathcal L\) is indexed
by pairs \((c,v)\) with \(v\ne0\) in \(\ZZ/R\), modulo
\((c,v)\mapsto(\gamma c,\gamma^{-1}v)\) for \(\gamma\in\Gamma\).
Write \(I_J\) for the \(V\)-block of \(J\in\mathcal L\),
\(E=\bigcup_{J\in\mathcal L}I_J\), and \(s_i=d_i/d\).

\begin{theorem}\label{P:thm:resolution}
The set \(E\) contains every label of nonidentity local twist.
One has
\begin{equation}\label{P:eq:alle}
  m\sum_{J\in\mathcal L} V e_J=\sum_{i\in E}s_i e_i,
  \qquad
  \lambda_i\Big(\sum_{[a]}V_a\Big)=R\,1_{i\in E}.
\end{equation}
If \(J=Z_{c,t}\) and either \(c=0\) or \(\lambda(t)^c\ne1\),
then \(I_J\) is disjoint from all the other \(I_{J'}\), and
\begin{equation}\label{P:eq:res}
 I_J\cap B=\{J\},\qquad
 m V e_J=\sum_{i\in I_J}s_i e_i,\qquad
 s_i\in\mathbb Z_{>0},\qquad
 \sum_{i\in I_J}s_i^2=m^2 .
\end{equation}
For \(i\in I_J\) and \(u\in P\setminus\{1\}\) one has
\begin{align}
 \lambda_i(V_a)&=r-\rho_a(t),&
 \lambda_i(X_u)&=\rho_c(u),\label{P:eq:resolved}\\
 \lambda_i(Z_{b,u})&=\sum_{\gamma\in\Gamma}
                 \lambda(u)^{\gamma c}\lambda(t)^{\gamma^{-1}b}.
                 \label{P:eq:paircharacter}
\end{align}
Off \(E\) one has \(\lambda_i(V_a)=0\).
\end{theorem}

The problem here is that complementary matrix entries may have
either sign. Even orthogonality with a known first moment would
allow fractional mixtures of the coordinates in \(\mathcal L\).
We give the separation argument in detail.

\subsection{The rational matrix and its two moments}

Put \(M=D/R=md\) and, for all labels \(i\), define
\[
             z_{iJ}=\frac M{d_i}V_{iJ},\qquad
             \mu_i=\frac{d_i^2}{M^2}\quad(J\in\mathcal L).
\]
All \(z_{iJ}\) are in \(\ZZ[1/\ell]\). Indeed the complementary
diagonals fix \(J\), so \(V_{iJ}\) is rational. Also
\[
       z_{iJ}=\frac1R\sum_{Y\in B}(W^{-1})_{YJ}\lambda_i(Y)
                                                          \tag{*}
\]
by \(V=S W^{-1}\). The entries of \(W^{-1}\) are integral
away from \(\ell\). On the principal block,
\(z_{iJ}=1_{i=J}\) by the compression in
Theorem~\ref{P:thm:torus}. Orthogonality of the columns of \(V\)
and \(Vw=R S e_0\) give
\begin{equation}\label{P:eq:twomoments}
   \sum_i\mu_i z_{iJ}z_{iJ'}=1_{J=J'},\qquad
   \sum_i\mu_i z_{iJ}=1 .
\end{equation}
For the second equality take the inner product of column \(J\)
with \(Vw\), using \(w_J=1\).

Call a set of labels preserved if its coordinate projection
commutes with every local Weyl matrix at primes different from
\(\ell\). A set cut out by residues of fusion characters at such
a prime \(\nu\) has projection commuting with \(S_\nu\), by
the argument of \Aref{Lemma 3.2}. In particular,
a zero-one function given by a combination of the
\(\lambda_i(Y)\) with coefficients integral away from \(\ell\)
gives a preserved set. We can also use this argument within
a previously preserved set. When a set is preserved,
\(z_{iJ}=0\) if exactly one of \(i,J\) belongs to it.

There are two useful observations about any row \(i\)
having a nonzero entry of \(z\). First, its geometric \(\ell\)-block
meets some \(J_u\) of Theorem~\ref{P:thm:torus}(1). In fact
\(e_J\) is a linear combination of local \(\ell\)-translates
of \(e_{X_u}\), since \(J\) belongs to \(D_0\).
Thus \(V e_J\) lies in the span of the local \(\ell\)-translates
of the vectors \(m^{-1}\sum_{j\in J_u}e_j\), and the local
\(\ell\)-factor preserves the geometric \(\ell\)-blocks.
Second, at every place over \(\ell\),
\begin{equation}\label{P:eq:residue}
 \lambda_i(V_a)\equiv0,\qquad
 \lambda_i(X_u)\equiv r,\qquad
 \lambda_i(Z_{b,u})\equiv r \pmod{\mathfrak l}.
\end{equation}
It suffices to check these at a label \(j\in J_t\).
There the \(V\)-row meets \(B\) only in \(X_t\), with value
\(1/m\). Now use \Aref{(8.3)} and \Aref{(8.4)}
and reduce roots of \(\ell\)-power order to one.

\subsection{A separation lemma}

We use the following elementary argument twice.
Let \(U\) be a preserved set, and attach to each
\(J\in U\cap\mathcal L\) a residue \(v_J\) modulo \(R\)
up to \(\Gamma\). Put
\[
       \mathcal R_a(v)=\sum_{\gamma\in\Gamma}\zeta^{a\gamma v}.
\]
Suppose that for all \(a\bmod R\), the numbers
\[
             G_i(a)=\sum_{J\in U\cap\mathcal L}
                        z_{iJ}(r-\mathcal R_a(v_J)),\quad i\in U,
\]
are algebraic integers reducing to zero at \(\ell\), and that
on \(U\) they are given by combinations of \(\lambda_i(Y)\)
with coefficients integral away from \(\ell\).

\begin{lemma}\label{P:lem:separate}
There are disjoint preserved subsets of \(U\), one per
nonzero orbit of \(v\), containing the corresponding \(J\)'s
and no other elements of \(\mathcal L\). On the subset at \(v\),
\(\sum_{J:v_J\in\Gamma v} z_{iJ}=1\).
Outside all these subsets \(z_{iJ}=0\) whenever \(v_J\ne0\).
\end{lemma}

\begin{proof}
We first distinguish the valuations of nonzero \(v_J\)
and their first nonzero digits up to \(\Gamma\).
Process the valuations \(\beta=0,\dots,e-1\) in increasing
order, removing the sets already found. Because they are
preserved, terms already treated vanish on the remaining
labels. Let \(x\) run over the \(K=(\ell-1)/r\) orbits in
\(\mathbb F_\ell^\times\). Set
\[
      l_{ix}=\sum_{\substack{J\in U\cap\mathcal L\\
              v_\ell(v_J)=\beta,\ (v_J/\ell^\beta)\bmod \ell\in x}}z_{iJ},
            \qquad L_i=\sum_x l_{ix}.
\]
At \(a=b \ell^{e-\beta-1}\), \(b\not\equiv0\bmod \ell\), the function
\(G_i(a)\) is \(r L_i-\sum_x \mathcal R'_b(x)l_{ix}\), where
\(\mathcal R'_b(x)=\sum_{t\in x}\zeta_\ell^{bt}\), \(\zeta_\ell=\zeta^{R/\ell}\).
Summing over the \(K\) orbits of \(b\) gives \(\ell L_i\).
This is a rational integer reducing to zero, so \(L_i\in\ZZ\).
The nonconstant powers of \(\zeta_\ell\) form an integral basis.
The formula at \(b=1\) therefore gives \(l_{ix}\in\ZZ\)
for each \(x\).

Now \eqref{P:eq:twomoments} gives
\(\sum_i\mu_i l_{ix}(l_{ix}-1)=0\), extending by zero on
the removed sets and outside \(U\). Hence these sums are
zero or one. For distinct \(x\) the supports are disjoint
by the mixed second moment. To see preservation, the inverse
of the matrix \((r-\mathcal R'_b(x))_{b,x}\) is
\(-(\overline{\mathcal R'_b(x)})_{x,b}/\ell\) by orbit orthogonality.
Thus the zero-one functions have the required expressions
away from \(\ell\). On each resulting set the whole row of \(z\)
is supported on its own group of columns, since this holds
at the labels \(J\) themselves and \(V\) preserves the set.

Fix one such set. Write \(n=e-\beta\) and choose a single
\(x_0\in x\). Represent the orbit of each \(v_J\) uniquely
as \(\ell^\beta v\) with \(v\equiv x_0\bmod \ell\), modulo \(\ell^n\)
in the variable \(v\). Combine the corresponding entries as
\(y_{iv}=\sum_{J:v_J\in\Gamma \ell^\beta v}z_{iJ}\), so
\(\sum_v y_{iv}=1\). Write
\[
   H_i(a)=\sum_v y_{iv}\zeta_{\ell^n}^{av},\qquad
   \sum_{\gamma\in\Gamma}H_i(a\gamma)=r-G_i(a),
   \qquad \zeta_{\ell^n}=\zeta^{\ell^\beta}.
\]
We claim that every \(H_i(a)\) is a nonzero algebraic integer.
For \(\zeta_{\ell^n}^a\) of order at most \(\ell\) this is immediate
from the common residue and the row sum. At order \(\ell^j\),
\(j\ge2\), group powers of this primitive root by exponent
modulo \(\ell\). The powers of exponents \(0,\ldots,\ell-1\)
form an integral basis over the integers of the \(\ell^{j-1}\)-th
cyclotomic field. The \(r\) terms in the last displayed sum
are in distinct components of this basis, since the first
digits \(\gamma x_0\) are distinct. The integrality of the
sum gives the integrality of each term. They are conjugate,
and the sum reduces to \(r\ne0\), so none vanish.

Averaging over Galois conjugates and using the norm inequality
and Fourier orthogonality yields
\[
         \sum_v y_{iv}^2=\frac1{\ell^n}\sum_{a\bmod \ell^n}
                                      |H_i(a)|^2\ge1.
\]
The weighted mean of the left side with weights \(\mu_i\)
is exactly one. Indeed by \eqref{P:eq:twomoments} its weighted
sum is the number of columns in this set, which is also its
total weight by the first moment. Thus equality holds everywhere
and \(H_i(1)\) is a root of unity by Kronecker's theorem.
It is \(\zeta_{\ell^n}^{v(i)}\) with the positive sign, since its
orbit sum reduces to \(r\) and \(\ell\) is odd. The component in
the power basis gives \(v(i)\equiv x_0\bmod \ell\). For \(n=1\)
this follows directly. For all units \(a\) modulo \(\ell^n\),
\[
                     r-G_i(a)=\mathcal R_a(\ell^\beta v(i)).
\]

These vectors of values distinguish the orbits even after
reduction at any prime \(\nu\ne \ell\). In fact a difference
of two orbit indicators whose Fourier transform vanishes
at all unit indices is constant on fibers modulo \(\ell^{n-1}\),
by Fourier inversion over the residue field. For \(n=1\)
we already have just one orbit in our set. For \(n>1\)
each fiber contains at most one member of each orbit,
and \(2<\ell\). Thus \(v(i)\) up to \(\Gamma\)
gives a preserved partition. At a label \(J\) it is the specified
orbit by \(z_{JJ'}=1_{J=J'}\). Preservation therefore forces
all entries at the other columns to vanish. The row sum proves
the lemma.
\end{proof}

\subsection{Recovering the relative position of the two orbits}

\begin{proof}[Proof of Theorem~\ref{P:thm:resolution}]
Apply Lemma~\ref{P:lem:separate} to all labels with
\(v_J=v\) for \(J=Z_{c,g^v}\). Formula \Aref{(8.3)} gives
\(G_i(a)=\lambda_i(V_a)\), and \eqref{P:eq:residue}
gives the reduction. In each preserved set so obtained the
row sum is one. This set meets \(B\) only in \(\mathcal L\),
since \(z\) vanishes on the remaining rows of \(B\).
The union is exactly \(E\) since each row in it has a nonzero
entry, and each preserved set is a union of \(V\)-blocks.
Summing \(G_i(a)\) over nonzero orbit indices gives
\eqref{P:eq:alle}, using the row sum and \(\sum_{[a]}\rho_a(t)=-1\).
The vanishing off \(E\) follows directly.
For \(i\in E\) and \(Y\in B\) we now have
\begin{equation}\label{P:eq:barlambda}
             \lambda_i(Y)=\sum_{J\in\mathcal L}
                                  z_{iJ}\,R W_{JY}.
\end{equation}
Indeed \(W e_Y\) is supported in \(B\), so this follows from
\(S=VW\) and preservation.

Now apply the lemma inside each set using \(v_J=c\).
For \(a\ne0\), \Aref{(8.4)} gives
\(G_i(a)=r-\lambda_i(X_{g^a})\), with the required reduction.
Take \(G_i(0)=0\). The remaining set after this application
has \(c=0\). We have separated both coordinates up to their
individual \(\Gamma\)-orbits.

We verify the full formula
\begin{equation}\label{P:eq:fourierpair}
 R W_{Z_{c,t},Z_{b,u}}
       =\sum_{\gamma\in\Gamma}\lambda(u)^{\gamma c}
                                      \lambda(t)^{\gamma^{-1}b}.
\end{equation}
Take the coefficient at frequency \(\lambda(u)\) in
\(W^{-1}Y(b,l)=Y(l,-b)\) as \(l\) ranges modulo \(R\).
At row \(Z_{c,t}\) on the right, sum over \(\gamma\in\Gamma\)
with \(l=\gamma c\), each contributing
\(\lambda(t)^{-\gamma^{-1}b}\). This includes \(c=0\).
Fourier inversion and complex conjugation give the formula.

For any \(V\)-block the local twist is constant, since
\(V\) commutes with \(T_\ell\). Impose this further partition
inside each preserved set. If \(c=0\) there is already only
one column. If \(c\ne0\) and \(\lambda(t)^c\ne1\), choose
one representative \(t\). As \(c\) varies in its orbit the
twists \(\lambda(t)^{-c}\) are all distinct, by freeness
on nonidentity \(\ell\)-power roots. Thus in these cases the
row sum one must come from a single column \(J\), so its
support is exactly the block \(I_J\). In particular
\(m V_{iJ}=s_i\) there. This is integral at \(\ell\) by local
integrality of \(V\), and elsewhere by \(V=W^{-1}S\) and
integrality of the \(J\)-column of \(Rm S\).
The norm and value formulas follow from unitarity and
\eqref{P:eq:barlambda}--\eqref{P:eq:fourierpair}.
Finally every active label occurs since \(Vw=R S e_0\)
has full support, \(V\) preserves the local twist, and
every active coordinate of \(w\) belongs to \(\mathcal L\).
\end{proof}

For future use, let \(u\ne1\) in \(P\) and take \(J=Z_{c,t}\)
as in \eqref{P:eq:res}. From \(WV=VW=S\) we have
\begin{align}
      \sum_{i\in I_J}s_i\,R W_{ij}&=\rho_c(u)
                        &&(j\in J_u),\label{P:eq:sumleft}\\
      \sum_{j\in J_u}R W_{ij}&=s_i\rho_c(u)
                        &&(i\in I_J).\label{P:eq:sumright}
\end{align}
Indeed for the first identity use \(Rm S_{Jj}=\lambda_j(J)\),
and for the second use \(Rm S_{i,X_u}=s_i\lambda_i(X_u)\).
We will recover the pairs with \(c\ne0\) but \(\lambda(t)^c=1\)
by a simultaneous construction in Section~\ref{P:sec:model}.
\subsection{A coefficient difference for primitive indices}

We first need only the blocks with \(\ell\nmid c\) when \(R>\ell\).
An exact squared norm will force permutation matrices on them.

\begin{proposition}\label{P:thm:permutations}
Suppose \(R>\ell\). For \(J=Z_{c,t}\) with \(\ell\nmid c\), all
\(s_i\) on \(I_J\) equal one. For each \(j\in J_g\) the
restriction of \(R W e_j\) to \(I_J\) is a vector over
\(\mathbb Q(\zeta^\ell)\) plus the \(r\) monomials
\(\zeta^\alpha\) for \(\alpha\in\Gamma c\), each at one
position with coefficient one. For each such \(\alpha\)
this assignment of a position to \(j\) is a permutation
\(J_g\to I_J\).
\end{proposition}

\begin{proof}
Take any unit \(\alpha\bmod R\) and put \(\beta=\alpha+R/\ell\).
Then
\begin{equation}\label{P:eq:ab}
          \alpha\equiv\beta\bmod R/\ell,\qquad
          \Gamma\alpha\ne\Gamma\beta ,
\end{equation}
by freeness on nonzero residues modulo \(R/\ell\).

Let \(\sigma_a\) act on the \(\ell\)-primary part of the
cyclotomic data by a unit \(a\bmod R\) and fix the complementary
roots of unity. Here the local level is \(R\). For \(j\in J_g\)
put
\[
  D_j=\frac1R\sum_{a\in(\ZZ/R)^\times}
     (\zeta^{-\alpha a}-\zeta^{-\beta a})\,
                       \sigma_a(R W e_j).
\]
These are integral vectors. Indeed \(RW\) is integral at \(\ell\)
by \(W=SV^{-1}\) and integral at all other primes as well.
All entries belong to \(\ZZ[\zeta]\). In an expression in
powers of \(\zeta\), the displayed operation gives exactly
the coefficient at \(\alpha\) minus that at \(\beta\).
The missing nonunit indices in Fourier inversion have zero
multiplier by \eqref{P:eq:ab}.

We compute
\begin{equation}\label{P:eq:2q}
                         \|D_j\|^2=2R.
\end{equation}
By Galois symmetry \(\sigma_a(W)e_j=W e_{\widehat a j}\).
Let \(H\) be the stabilizer of \(j\) in the group of units.
Then \(H\subset\Gamma\), since \(\widehat a\) carries \(J_g\)
to \(J_{g^a}\). The norm squared by unitarity is
\[
 \frac1{|H|}\sum_{a\in(\ZZ/R)^\times}
 \left|\sum_{h\in H}
          (\zeta^{-\alpha ah}-\zeta^{-\beta ah})\right|^2 .
\]
Again we can sum over all residues. The two \(H\)-orbits of
exponents are disjoint and each has size \(|H|\). Ordinary
Fourier orthogonality proves \eqref{P:eq:2q}.

For \(J=Z_{c,t}\) with \(\ell\nmid c\), apply the coefficient
difference to \eqref{P:eq:sumleft} at \(u=g\).
We obtain
\begin{equation}\label{P:eq:difference}
    \sum_{i\in I_J}s_i D_j(i)
         =1_{\alpha\in\Gamma c}-1_{\beta\in\Gamma c}.
\end{equation}
Exactly \(2rk=2(R-1)\) disjoint blocks have nonzero right
side. Each requires at least one unit of squared norm since
the entries of \(D_j\) are integers.

At least two further units of squared norm are required outside
\(E\). To see nonvanishing there, use the vector \(m V V_\alpha\),
supported outside \(E\) by preservation and the support of
\(V_\alpha\) in \(B\setminus\mathcal L\). Its entries are
fixed by the \(\sigma_a\). Moreover
\[
     \sum_i (m V V_\alpha)_i\,R W_{ij}
                  = Rm(S V_\alpha)_j=r-\rho_\alpha(g).
\]
The coefficient difference gives \(-1\). On the other hand the
sum of the coordinates of \(D_j\) outside \(E\) is zero.
Indeed \(\sigma_a(W)\) is also obtained by permuting the rows.
The permutations preserve \(E\), for example by applying
Galois symmetry to \eqref{P:eq:alle}. Thus the sum of the entries outside
\(E\) of \(\sigma_a(R W e_j)\) is independent of \(a\).
The two exponents in \eqref{P:eq:ab} have the same additive
order, so their sums over the units agree.

Equality in \eqref{P:eq:2q} is now forced in all the lower
bounds. In particular \(D_j\) has a single signed unit
entry in each block in \eqref{P:eq:difference} with nonzero
right side. That position has \(s_i=1\). Fix \(c\) prime to \(\ell\),
take \(\alpha=c\), and use any partner \(\beta\). On
\(I_{Z_{c,t}}\) these entries are positive. By
\eqref{P:eq:sumright} their sum over all \(j\in J_g\), in
each row \(i\) of this block, is \(s_i>0\). Therefore all
rows occur and \(s_i=1\) throughout. The resulting matrix
is a permutation matrix, carrying \(X_g\) to \(Z_{c,t}\)
by \eqref{P:eq:fourierpair} and the principal block support of
\(W\).

For a fiber of exponents modulo \(R/\ell\) consisting of units,
there is at most one exponent in \(\Gamma c\). All differences
in this fiber between two exponents outside that orbit
are zero by the norm equality. Here one may use any two
distinct exponents in the fiber in \eqref{P:eq:ab}.
Subtract the common coefficient using the cyclotomic relation.
This leaves exactly the stated monomials, and the exponents
divisible by \(\ell\) give a vector over \(\mathbb Q(\zeta^\ell)\).
\end{proof}
\section{The blocks meeting a cyclic centralizer}
\label{P:sec:intersections}

Keep the hypotheses of Theorem~\ref{P:thm:torus}. We now determine
which labels of the complementary blocks occur together in a
geometric \(\ell\)-block. The result applies also to the
noncanonical labels. As in the preceding section set
\(E=\bigcup_{J\in\mathcal L} I_J\). Write \(\widehat a\)
for the local Galois permutation with power \(a\) at \(\ell\).
In particular \(\widehat a X_{ts}=X_{t^a s}\) for \(t\in P\),
\(s\in L\). Each such permutation preserves every geometric
\(\ell\)-block, since \(\ell\)-power roots reduce to one.

\begin{theorem}\label{P:thm:intersection}
For every \(\ell\)-block \(B'\) meeting \(E\) and \(1\ne u\in P\),
\(B'\cap J_u\) is one orbit of \(\widehat\Gamma\).
Its size \(n\) is independent of \(u\), and
\[
       \sum_{i\in B'\cap I_J}s_i^2=n
\]
whenever \(J=Z_{c,t}\) satisfies \(c=0\) or \(\lambda(t)^c\ne1\).
Put \(h=r/n\). At \(j\in B'\cap J_u\) and \(i\in B'\cap I_J\)
for these \(J\), one has
\begin{equation}\label{P:eq:commonres}
                            R W_{ij}\equiv h s_i\pmod{\mathfrak l}.
\end{equation}
For \(s\in L\), the intersection of the \(\ell\)-block of \(X_s\)
with \(J_u\) consists precisely of the \(X_{u s'}\) with
\(s'\in\Gamma s\), using the normalizer action on \(L\).
\end{theorem}

\subsection{The common squared norm}

The block \(B'\) meets some \(J_u\) by the observation
preceding \eqref{P:eq:residue}, using the row sum in
\eqref{P:eq:alle}. For \(J\) in the statement, sum \(s_i R W_{ij}\)
on \((B'\cap I_J)\times(B'\cap J_u)\) in the two orders.
By \eqref{P:eq:sumleft} and \eqref{P:eq:sumright} this gives
\[
  \left(\sum_{i\in B'\cap I_J}s_i^2\right)\rho_c(u)
                     =|B'\cap J_u|\,\rho_c(u).
\]
The orbit sum reduces to \(r\), hence is nonzero. This proves
the equality and positivity of these integers. All labels
in the \(J_u\) have degree \(d\), an \(\ell\)-unit. The rows of
\(RS\) at those in \(B'\) agree on reduction by the
definition of a geometric block. So do those of \(RW=RS V^{-1}\).
More generally the row at \(i\in B'\cap I_J\) reduces to
\(s_i\) times that common row. By symmetry all \(RW_{ij}\)
between the \(J_u\) inside \(B'\) have a common residue.
The column sum gives \(n\) times this residue equal to \(r\).
This also proves \(\ell\nmid n\).

\subsection{Transitivity at a generator in higher exponent}

Fix \(j\in B'\cap J_g\). Let \(n_0\) be the size of its
\(\widehat\Gamma\)-orbit. Average \(Q=R W e_j\) over
the Galois group of \(\mathbb Q(\zeta)\) over
\(\mathbb Q(\zeta^\ell)\), and denote the average by \(\mathcal R\).
The \(\ell\) conjugates use different columns, since their
indices lie in distinct \(J_{g^a}\) for the \(\ell\) units
\(a\equiv1\bmod R/\ell\). Therefore
\[
                        \|\mathcal R\|^2=R^2/\ell.
\]
On \(I_J\) with \(J=Z_{c,t}\) and \(\ell\nmid c\), this
average removes precisely the monomials in
Proposition~\ref{P:thm:permutations}. Their \(r\) occurrences
use exactly \(n_0\) different positions. Indeed the permutation
at a fixed exponent applied to the \(\widehat\Gamma\)-orbit
of \(j\) gives exactly these positions, by Galois symmetry.
If \(n>n_0\), at least one entry of \(\mathcal R\) in \(B'\cap I_J\)
is therefore a nonzero entry of \(Q\), by the common
nonzero residue and \(s_i=1\). Moreover \(\mathcal R\) on \(I_J\)
has coordinate sum zero, by \eqref{P:eq:sumleft}. It contains
at least two nonzero algebraic integers there, since the
subtraction of the monomials preserves integrality.
Each contributes at least one on averaging squared absolute
values over all conjugates. Every conjugate of \(\mathcal R\) still
has squared norm \(R^2/\ell\). We deduce
\[
  \frac{R^2}{\ell}\ \ge\ 2k\varphi(R)\ \ge\
                              \frac{2(R-1)R}{\ell},
\]
a contradiction. Hence \(n=n_0\).

\subsection{A lattice in the prime-order case}

Here we use all the \(J_u\) at once. Put
\[
       \Omega=B'\cap\bigcup_{u\ne1}J_u,\qquad
       N=|\Omega|=kn,\qquad \ell\nmid N .
\]
Write \(\Lambda\) for the lattice of integral vectors
supported on \(\Omega\), constant on orbits of the full local
diagonal group, and with total sum zero. The ordinary inner
product on this lattice is nondegenerate modulo \(\ell\).
Indeed the orbit indicators have diagonal Gram matrix with
entries dividing \(\ell-1\), and the all-ones vector has squared
norm \(N\), prime to \(\ell\).

For \(y\in\Lambda\), \(W y\) is integral. In fact \(\ell W y\)
is integral and rational by the Galois permutations on columns.
Its reduction is zero by the common column residue on
\(\Omega\) and the zero sum. Also \(W y\) is fixed by the
diagonals, since \(W\) inverts them. Let \(U\) be the
compression of \(W\) to \(\Omega\). It takes \(\Lambda\)
to itself since on \(\Omega\) all row and column sums are
\(kr/\ell=(\ell-1)/\ell\), by \eqref{P:eq:sumright}. On this lattice
\(U\) is symmetric and has operator norm at most one.

Let \(P_*\) project onto the labels of nonidentity local
twist. Averaging \(W^{-1}T_\ell^a W\) over \(a\in\mathbb F_\ell^\times\)
between \(y,z\in\Lambda\) gives
\begin{equation}\label{P:eq:lat}
  \langle y,(I-U)z\rangle
         =\frac \ell{\ell-1}\langle P_*W y,P_*W z\rangle.
\end{equation}
Indeed the upper triangular factorization used in
\Aref{Lemma 7.4} gives \(W\) between these vectors
for each \(a\), as both translations and diagonals fix
them. Also \(W^2\) is a diagonal-group element, so its
inverse convention gives the same pairing. The average of
the nontrivial powers of a primitive \(\ell\)-th root is
\(-1/(\ell-1)\), giving the other side.

Thus \(I-U\) takes \(\Lambda\) to \(\ell\Lambda\),
by integrality of \(W y,W z\) and the nondegenerate reduction.
The endomorphism \((I-U)/\ell\) is integral with all eigenvalues
in \([0,2/\ell]\). These must be zero, since a nonzero algebraic
integer has a conjugate of absolute value at least one.
It follows that \(U=I\) on \(\Lambda\).

If \(O\) were a nonempty proper diagonal orbit in \(\Omega\),
decomposing its indicator into its mean and a vector of
sum zero would give
\[
             \ell U\mathbf1_O
                     =\ell\mathbf1_O-\frac{|O|}{N}\mathbf1_\Omega.
\]
The left side is integral by Galois symmetry, a contradiction.
Thus there is just one orbit. Its intersection with \(J_g\)
is an orbit under the stabilizer of \(J_g\), namely
\(\widehat\Gamma\). This proves transitivity here too.

\subsection{The complementary action on a cyclic block}

We give the argument passing from generators to elements of
smaller order. It also records the pointed modular data that
will be useful below. An abelian group with a nondegenerate
quadratic form will be called a metric group.

For \(J_t\) the complementary action is the modular action
of a metric group of order \(m^2\). The unit is \(X_t\).
The canonical coordinates \(X_{ts}\) form a cyclic subgroup
identified with \(L\). The quadratic form is trivial on \(L\),
and \(L\) equals its own annihilator. Indeed, on a prime-power
factor of order \(l\) in \(L\), \Aref{Corollary 5.5}
supplies a phase \(\beta\) with \(\beta^l=1\) and the coordinate group
\[
     \{(a,\omega): a\in\ZZ,\ \omega^l=\beta^a\}
                 \big/\langle(l,\beta^{-1})\rangle
\]
under addition in the first and multiplication in the second
component. Its twist is \(\omega^{-a}\). For two coordinates
\((a,\omega),(b,\eta)\) the Weyl entry multiplied by \(l\)
is \(\omega^b\eta^a\), by taking a Fourier coefficient in
\Aref{(5.2)}. These expressions descend to the
quotient. The pairing is nondegenerate by unitarity, and the
coordinates with \(a=0\) give the indicated subgroup.
Take the product over the factors, noting that the signs
are all positive by Theorem~\ref{P:thm:torus}(1).

Each \(\widehat\gamma\), \(\gamma\in\Gamma\), acts on this
group by an isometry. It fixes \(X_t\), preserves the pairing
and twist, and additivity follows from nondegeneracy. On \(L\)
it acts by the inverse normalizer power, independently
of \(t\ne1\). Indeed one conjugates \(t^\gamma\) back to \(t\).
We verify that the number of fixed points on the entire group
is the square of the number on \(L\).

Write \(A\) for the metric group, \(u\) for this isometry,
and \(l_0=|\ker((u-1)\vert_L)|\), meaning the number of fixed
elements of \(L\). The quotient \(A/L\) identifies with the
dual of \(L\), so its fixed subgroup is cyclic of order \(l_0\).
Lift a generator to a point \(a\) of \(A\). Then \(u a-a\)
is in \(L\). Invariance of the quadratic form and its triviality
on \(L\) imply that \(u a-a\) pairs trivially with \(a\).
The annihilator of \(a\) in \(L\) has order \(m/l_0\)
and contains \((u-1)L\), so equals \((u-1)L\).
Hence \(a\) can be adjusted by an element of \(L\) to be fixed.
All the fixed quotient elements therefore have fixed lifts,
with \(l_0\) choices each. This proves the claimed count.

By the orbit counting formula \(\widehat\Gamma\) has the
same number of orbits on \(J_t\) and \(J_g\). Each orbit
stays in one \(\ell\)-block. The same \(\ell\)-blocks meet both sets,
and each contributes exactly one orbit at \(g\). There must
be exactly one per block at \(t\) too. This proves transitivity
and \eqref{P:eq:commonres}. Finally \(X_{ts}\) and \(X_s\)
are in the same \(\ell\)-block. The orbit on the former has
precisely the stated description. This completes the proof
of Theorem~\ref{P:thm:intersection}.
\section{Induction from the whole cyclic centralizer}
\label{P:sec:whole}

We continue under the two hypotheses of Theorem~\ref{P:thm:torus}.
The goal is to recover \(\chi_i\) throughout \(E\), including
the coordinates having complementary charge and the pairs
where the two nonzero indices have product zero modulo \(R\).

\begin{theorem}\label{P:thm:whole}
Equations \eqref{P:eq:res}--\eqref{P:eq:paircharacter} hold for
every \(J\in\mathcal L\), and all \(s_i=1\) on \(E\).
For each representative \(1\ne t\in P\) modulo \(\Gamma\)
and each \(c\bmod R\), the multiset of ordinary characters
\(\chi_i\) for \(i\in I_{Z_{c,t}}\) is
\[
       \left\{\operatorname{Ind}_T^G(\lambda^c\nu):
                \nu\in\Irr L,\ \text{each taken }m\text{ times}
       \right\}.
\]
In particular every canonical \(X_{ts}\), \(s\in L\),
has ordinary character \(\operatorname{Ind}_T^G1\).
There is a simultaneous description of the local modular
action on the span generated by these blocks, given in
Section~\ref{P:sec:model}.
\end{theorem}

\subsection{An equality weighted by the local twist}

For this section write \(a\cdot s\) for the normalizer action
of \(a\in\Gamma\) on \(s\in L\), with the choice that it
acts by \(t\mapsto t^a\) on \(P\). This is well defined since
\(C_G(P)=T\) is abelian. At \(j\in J_u\), \(1\ne u\in P\),
let \(\nu_{u,j}\in\Irr L\) be defined by
\[
              m V_{j,X_{us}}=\nu_{u,j}(s).
\]
It is the pairing against \(L\) in the metric group of
Section~\ref{P:sec:intersections}. In particular
\(\nu_{u,\widehat\gamma j}(s)=\nu_{u,j}(\gamma\cdot s)\)
for \(\gamma\in\Gamma\), since
\(\widehat\gamma X_{us}=X_{u(\gamma^{-1}\cdot s)}\).

Fix \(j\in J_u\) and its geometric \(\ell\)-block \(B'\).
Write \(n=|B'\cap J_u|\), \(h=r/n\), and \(Q_i=R W_{ij}\).
We use \(H\) for mean square over cyclotomic conjugates as
in \Aref{Lemma 7.3}, and \(E(\xi)\) for the mean of
\(1-\xi^a\) over the units as in \Aref{\S7}.

\begin{lemma}\label{P:lem:activebudget}
For every \(J=Z_{c,t}\) with \(\lambda(t)^c\ne1\),
all \(s_i=1\) on \(I_J\) and the values \(Q_i\) on \(I_J\cap B'\) divide up the \(r\)
summands of \(\rho_c(u)\). More precisely, if
\(\lambda(u)^c\ne1\), each \(Q_i\) is a sum of \(h\)
of those roots, each root used once overall.
If \(\lambda(u)^c=1\) every such \(Q_i\) equals \(h\).
\end{lemma}
\begin{proof}
By Theorem~\ref{P:thm:intersection} and \eqref{P:eq:sumleft},
on \(I_J\cap B'\) we have
\[
     \sum_i s_i Q_i=\rho_c(u),\qquad
     \sum_i s_i^2=n,\qquad Q_i\equiv h s_i\pmod{\mathfrak l}.
\]
We first establish
\begin{equation}\label{P:eq:aq}
          \sum_i E(\tau_i) H(Q_i)=R(R-h).
\end{equation}
On the \(j\)-diagonal entry of \(W^{-1} T_\ell^a W\)
for a unit \(a\), the upper triangular factorization as in
\Aref{Lemma 7.4} gives an entry of \(W\) at
\(j,\widehat b j\), with \(b\) running through the units as
\(a\) does. Here \(T_\ell\) is the local translation with entries
\(\tau_i\). Its diagonal factors at these labels are one.
The \(\widehat\Gamma\)-average of \(RW_{j,\widehat b j}\)
as \(b\) varies in any coset of \(\Gamma\) is \(h\).
Indeed these positions run over \(B'\cap J_{u^b}\)
by Theorem~\ref{P:thm:intersection}, and their sum over
distinct positions is \(r\) by \eqref{P:eq:sumright} with
\(c=0\). Averaging the identity for the diagonal entry gives
\eqref{P:eq:aq}. Taking a Galois mean does not change the sum,
by the row permutations and invariance of \(E(\tau_i)\).

Let \(l\) be the order of \(\lambda(u)^c\).
For fixed \(J=Z_{c,t}\), we claim
\[
 \sum_{i\in I_J\cap B'} H(Q_i)\ \ge\ b(c):=
 \begin{cases}
   rh & l=1,\\
   r(\ell-h)/(\ell-1)&l=\ell,\\
   r& l>\ell .
 \end{cases}
\]
When \(l=1\) this is Cauchy--Schwarz, with equality only
for \(Q_i=h s_i\).

When \(l=\ell\), consider the projection of \(Q_i\) onto
\(\mathbb Q(\zeta_\ell)\) by averaging over automorphisms
fixing this field. In the block description of
\Aref{Lemma 7.3} it keeps just the zero block, so is
integral. Write it uniquely as
\[
              \sum_{a\in\mathbb F_\ell^\times}v_{ia}\zeta_\ell^a,
                                    \qquad v_{ia}\in\ZZ .
\]
The average of \(Q_i\) over all conjugates equals
\(-h s_i/(\ell-1)\). Indeed, averaging first over \(\Gamma\)
gives \(s_i\rho_c(u)/n\) by transitivity on \(B'\cap J_u\)
and \eqref{P:eq:sumright}. This proves
\(\sum_a v_{ia}=h s_i\). Also \(\sum_i s_i v_{ia}\) equals
one at each of the \(r\) prescribed powers and zero elsewhere.
Consequently
\[
  \sum_i H(Q_i)\ \ge\
  \frac{\ell\sum_{i,a}v_{ia}^2-h^2 n}{\ell-1}
                     \ \ge\ \frac{r(\ell-h)}{\ell-1}.
\]
Equality requires each prescribed power to occur once, with
coefficient one in a row having \(s_i=1\), and every
other coefficient to vanish, including all higher blocks.
As \(h s_i>0\), every row occurs, with exactly \(h\) powers.

When \(l>\ell\), the \(r\) terms occupy distinct blocks of
exponents modulo \(R/\ell\). For each such exponent, its
coefficient difference with any of the other \(\ell-1\)
positions in that block sums with weights \(s_i\) to one.
The sum of squares of the integral differences is at least
one each time. The height formula proves the lower bound.
In equality all differences with zero weighted total vanish,
and a difference of weighted total one occurs in just one
row with value one and \(s_i=1\). Hence each of the \(r\)
terms is assigned to one row. Every row must occur by the
nonzero residue \(h s_i\), since \(s_i\le\sqrt n\) and
\(hn=r<\ell\). Thus again \(s_i=1\) and the number assigned
to a row is \(h\) by reduction.

For every nonzero \(c\), one has
\(\sum_{[t]}E(\lambda(t)^{-c})=R/r\) by character
orthogonality. Also \(\sum_{c\bmod R} b(c)=Rr\).
Indeed the numbers of indices with \(l=1,\ell\) are in ratio
\(1:(\ell-1)\), and the two corrections from the value \(r\)
cancel. Thus the sum of the lower bounds weighted by \(E\)
is \((R/r)(Rr-rh)=R(R-h)\). By \eqref{P:eq:aq}, equality holds
on every block having nonidentity local twist. At \(u=g\)
we always have \(l>1\) for these blocks, so all \(s_i=1\)
there. This settles also the equality conclusion for \(l=1\)
at other \(u\).
\end{proof}

\subsection{Matching the complementary coordinates}

Let \(A\) be the metric group on \(J_g\). Its unit is \(X_g\),
and we write \(\iota(s)=X_{gs}\) for the inclusion \(L\to A\).
Its pairing with \(L\) will be written
\(\nu_x(s)=m V_{x,X_{gs}}\). Write \(D_\gamma\) for the
permutation \(\widehat\gamma\) on \(A\).

\begin{lemma}\label{P:lem:match}
For each \(u\in P\setminus\{1\}\) there is a unique isometry
\(\phi_u:A\to J_u\) carrying \(X_{gs}\) to \(X_{us}\) for
all \(s\in L\). For \(J=Z_{c,t}\) of nonidentity local twist
there is a bijection \(\Phi_J:A\to I_J\) intertwining the
complementary action, taking \(X_g\) to \(J\), such that
\begin{equation}\label{P:eq:match}
          R W_{\Phi_J(x),\phi_u(y)}
            =\sum_{\gamma\in\Gamma}\lambda(u)^{c\gamma}
                              1_{x=D_\gamma^{-1}y}.
\end{equation}
Here one representative \(t\) is fixed per nonidentity
orbit, and the indexing is extended to all \(u\ne1\)
in the second coordinate by the specified \(\phi_u\).
\end{lemma}

\begin{proof}
Fix \(J\) as in the statement and first suppose
\(\lambda(u)^c\ne1\). By Lemma~\ref{P:lem:activebudget},
on the submatrix \(I_J\times J_u\) each power
\(\lambda(u)^{c\gamma}\) occurs once in every column.
It occurs once in every row too, by \eqref{P:eq:sumright}
since those same \(r\) powers are linearly independent.
Its coefficient is therefore a permutation matrix.
Since the submatrix of \(W\) intertwines the complementary
actions, so does each coefficient separately. Indeed the
powers have distinct exponents modulo \(\ell\) at the order
of \(\lambda(u)^c\). They are linearly independent over the
complementary cyclotomic field. For order \(\ell\) use the
nonconstant powers as a basis. At higher order use the
basis over the preceding cyclotomic field. Denote by
\(P_{u,J}:J_u\to I_J\) the coefficient for \(\gamma=1\).
It sends \(X_u\) to \(J\) by \Aref{(8.4)}.
The other coefficients are \(P_{u,J}\widehat\gamma^{-1}\)
on \(J_u\), by Galois symmetry on the columns.

Put \(i\in I_J\), \(j=P_{u,J}^{-1}i\).
Using \(S=WV\) at \(X_{us}\), we obtain
\begin{equation}\label{P:eq:activechar}
          \chi_i(us)=\sum_{\gamma\in\Gamma}
          \lambda(u)^{c\gamma}\nu_{u,j}(\gamma\cdot s).
\end{equation}
We show that \(\nu_{u,j}\) here agrees with its counterpart
\(\nu_{g,P_{g,J}^{-1}i}\) at the generator.
For fixed \(s\in L\), write \(\chi_i(g s)\) as a polynomial
in \(\zeta\) by ordinary restriction to \(P\times L\).
Its coefficients are values of characters of \(L\).
The difference from the expression \eqref{P:eq:activechar}
at \(g\) is divisible by the cyclotomic polynomial
\(\Phi_R\) over the integers of the field of \(m\)-th roots.
This follows by coprimality and division by a monic polynomial.
For \(u=g^a\), evaluation at \(\zeta^a\) thus gives equality
if \(\ell\nmid a\), and equality modulo \(\ell\) otherwise, since
\(\Phi_R(\zeta^a)=\ell\) in the latter case.
In particular the two expressions of the form
\eqref{P:eq:activechar} at \(u\), obtained using the two
characters of \(L\), are congruent modulo the full integer
\(\ell\). Take Fourier coefficients on \(L\), whose order is
prime to \(\ell\). At each one we have a combination of the
\(r\) distinct powers with coefficients \(0,\pm1\), divisible
by \(\ell\). In every block of exponents modulo \(R/\ell\) the
coefficients must agree modulo \(\ell\), by the integral
cyclotomic basis. There is a missing position in each block,
so all coefficients are zero. The term \(\gamma=1\)
proves the character equality.

Apply this first with \(J=Z_{1,g}\). It works at every
\(u\ne1\), and
\(\phi_u=P_{u,J}^{-1}P_{g,J}\) identifies the metric groups,
since it preserves the unit, pairing and twist. It preserves
all pairings against \(L\), so carries \(X_{gs}\) to
\(X_{us}\). Such an isometry is unique. Indeed an isometry
of \(A\) fixing \(L\) pointwise acts trivially on the quotient.
For a lift \(x\) of a generator of \(A/L\), its difference
from \(x\) lies in \(L\) and pairs trivially with \(x\)
by invariance of the twist. Only zero in \(L\) does so.
This proves uniqueness.

For any other \(J\) with \(\lambda(t)^c\ne1\) we therefore
have \(P_{u,J}^{-1}P_{g,J}=\phi_u\) whenever
\(\lambda(u)^c\ne1\). Take \(\Phi_J=P_{g,J}\).
The bijections here preserve geometric \(\ell\)-blocks, since
each occurring entry of \(W\) stays in its block.
Also \(\widehat\gamma\phi_u=\phi_u D_\gamma\) for
\(\gamma\in\Gamma\), by uniqueness on \(L\).
This proves \eqref{P:eq:match} when \(\lambda(u)^c\ne1\).
If \(\lambda(u)^c=1\), its right side counts elements of
\(\Gamma\) carrying one point of \(A\) to the other. By
Theorem~\ref{P:thm:intersection} this is \(h\) in the same
block and zero otherwise, just as in Lemma~\ref{P:lem:activebudget}.
\end{proof}
\subsection{A simultaneous model for the two actions}
\label{P:sec:model}

We now match the remaining coordinates. Knowing only the local
twist does not separate them. We use matrix coefficients of
the local group on the known subspace and then the integral
Fourier coefficients of \Aref{\S4}.

Take the space with orthonormal basis \(e_{c,t,x}\) for
\(c\bmod R,\ t\in P,\ x\in A\), including \(t=1\).
Give it the local action
\[
 \begin{split}
 \mathcal T e_{c,t,x}&=\lambda(t)^{-c}e_{c,t,x},\\
 \mathcal W e_{b,u,y}&=\frac1R\sum_{c,t}
                  \lambda(u)^c\lambda(t)^b e_{c,t,y}.
 \end{split}
\]
Indeed on the basis \(\sum_t\lambda(t)^b e_{a,t,x}\),
\(\mathcal W^{-1}\) and \(\mathcal T^{-1}\) act on
\((a,b)\) by \((b,-a)\) and \((a,b+a)\) respectively.
Give the last coordinate the complementary modular action
of \(A\). Both actions commute with
\[
    (c,t,x)\longmapsto
              (\gamma^{-1}c,t^\gamma,D_\gamma^{-1}x),
                               \qquad\gamma\in\Gamma.
\]
Use the invariant space for this last action. Write
\[
 [c,t,x]=\frac1{\sqrt r}\sum_{\gamma\in\Gamma}
                   e_{\gamma^{-1}c,t^\gamma,D_\gamma^{-1}x}.
\]
For \(t\ne1\) these are unit vectors, and using representatives
for \(t\) gives orthonormal vectors at all \(c,x\).

\begin{proposition}\label{P:prop:model}
There is a unitary identification of the local subrepresentation
generated by all \([0,t,x]\) with \(t\ne1\) with the one
generated by all \(J_t\) in the center. It intertwines both
local actions and takes
\[
          [0,t,x]\longmapsto e_{\phi_t(x)},\qquad
          [c,t,x]\longmapsto e_{\Phi_{c,t}(x)}
                      \quad(t\ne1).
\]
For each \(c,t\), \(\Phi_{c,t}\) is a bijection from \(A\)
to \(I_{Z_{c,t}}\), preserving the complementary action.
\end{proposition}

\begin{proof}
First match only the axes \([0,t,x]\) with \(e_{\phi_t(x)}\)
for \(t\ne1\). This is consistent, since
\(\phi_{t^\gamma}=\phi_t D_\gamma\) for \(\gamma\in\Gamma\)
by uniqueness on the canonical subgroup. The identification
respects the complementary action and the local diagonal
permutations, again by uniqueness on \(L\).
The translations at \(\ell\) act trivially there.

All matrix coefficients of \(W^{-1} T_\ell^b W\) on this
subspace agree with their model counterparts. Indeed subtract
the identity and use only the rows at nonidentity local
twist in \(W\). Those rows on the subspace agree with
\(\mathcal W\) by Lemma~\ref{P:lem:match}, as is seen directly
by expanding the orbit sums. There are no other such rows on
either side. The relation
\[
           W^{-1}T_\ell W=T_\ell^{-1}W^{-1}T_\ell^{-1}
\]
gives agreement for \(W^{-1}\) and hence \(W\) on this
subspace as well, in the sense of matrix coefficients.
These comparisons suffice for all of
\(\mathrm{SL}_2(\ZZ/R)\). A matrix with lower left entry
a unit is a product of an upper triangular matrix, the Weyl
element and an upper triangular matrix. Otherwise its lower
right entry is a unit, and it is a product of an upper
triangular matrix and a lower translation. This proves
the assertion by the triangular actions on the subspace.

Thus all the local translates of the initial vectors have the
same Gram matrix in the two spaces. Mapping translates to
translates defines an isometric isomorphism of their spans.
It also respects the complementary action by commutation.
Denote the resulting map by \(U\).

To show that it takes the specified vectors to coordinates,
consider
\[
     H_x(a,b)=\sum_{t\in P}\lambda(t)^b[a,t,x]
                         -\sum_{t\in P}[0,t,x].
\]
For \(a=0\) this uses only \(t\ne1\). The array transforms
by the rule \Aref{(5.1)}. Every pair modulo \(R\)
is a translate of \((0,l)\) with \(l=\gcd(a,b,R)\).
One can divide out \(l\) and complete a primitive pair
over the local ring. In particular \(H_x(a,b)\) belongs to
the domain of \(U\). Its coefficient at the nonidentity
frequency \(\lambda(t)\) in \(b\) is \([a,t,x]\).

If \(x=X_{gs}\), \(s\in L\), the axis at \(a=0\) maps to
\[
     \sum_{t\ne1}(\lambda(t)^b-1)e_{X_{ts}} .
\]
This is \(v_b^s-r_s x_s\) in the notation of the local
construction in \(C_G(s)\), using \(r_s=|\Gamma_s|\)
and the orbit sum for \(\Gamma_s\), the stabilizer of \(s\)
in \(\Gamma\). Indeed \(P\) is Sylow there and
\(N_{C_G(s)}(P)/T=\Gamma_s\). Thus on all integral pairs
its image is the corresponding array \(Y^s(a,b)-r_s x_s\).
For a nonzero pair use its integral gcd and the covariance
on the axes. The zero pair gives zero. In particular the
Fourier coefficients of its image are integral vectors
by \Aref{Lemma 5.2}. The model makes their period
divide \(R\).

For any \(x\in A\), use \Aref{(6.2)} in the
complementary block \(J_g\) to express \(e_x\) by the
\(e_{X_{gs}}\) with coefficients in complementary group
operators, integral at \(\ell\). This expression works throughout
the array. Indeed one may first apply the operators to
the last coordinate, then project to invariants, as the
complementary action commutes with the isometries
\(D_\gamma\). The Fourier coefficients of \(U H_x(a,b)\)
are therefore integral at \(\ell\). They are integral elsewhere
by direct Fourier inversion, because the axis uses the
\(R\)-th roots and the local matrices have denominators
only at \(\ell\). Moreover, in this last description they belong
to the \(R\)-th cyclotomic field, whereas transport places
them in a field of conductor prime to \(\ell\). Hence they are
rational integers.

We conclude that \(U[a,t,x]\) for \(t\ne1\) is a signed
coordinate by its norm. At \(x=X_g\) it is
\(e_{Z_{a,t}}\) by \Aref{(8.1)}. Applying \(mV\)
to this coordinate sums all the signed coordinates for
this \(a,t\) over \(x\in A\), by the model. Sum over all
\(a\) and nonidentity orbit representatives \(t\).
All these signed coordinates are disjoint by the isometry.
By \eqref{P:eq:alle} their sum is supported exactly on \(E\)
with positive entries \(s_i\). This proves positivity of
all signs and \(s_i=1\) throughout \(E\).
For each \(a,t\) the corresponding coordinates are invariant
as a set for the complementary action in the sense that
their span is invariant. The submatrix of \(V\) there has
no zero entries by the metric group model. They therefore
constitute exactly the block \(I_{Z_{a,t}}\) and give the
required bijection. Their only principal position is \(Z_{a,t}\),
by the compression of \(V\) on \(D_0\) in Section~\ref{P:sec:torus}.
Equations \eqref{P:eq:res}--\eqref{P:eq:paircharacter} now
follow for all indices as in Section~\ref{P:sec:resolution}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{P:thm:whole}]
Fix \(i=\Phi_{c,t}(x)\). At \(us\), \(1\ne u\in P,\ s\in L\),
we obtain from \Aref{(2.1)} and \(S=WV\)
\[
     \chi_i(us)=\sum_{\gamma\in\Gamma}
                    \lambda(u)^{c\gamma}\nu_x(\gamma\cdot s)
                  =\operatorname{Ind}_T^G(\lambda^c\nu_x)(us).
\]
Indeed \eqref{P:eq:match} holds for the bijections of
Proposition~\ref{P:prop:model} at all indices by the orbit
formula for \(\mathcal W\). The complementary pairing on
\(J_u\) is the one on \(A\). The induction formula follows
as in Theorem~\ref{P:thm:torus}, since \(C_G(u)=T\).
This treats all \(\ell\)-singular classes.

For an \(\ell'\)-element \(y\), use the section sum \(x_y\) and
\(S x_y=V x_y\). If \(c\ne0\), the block of \(i\) has
no canonical coordinate. To verify this last point, the
subrepresentation generated by the \(J_u\) is orthogonal
to any canonical coordinate \(X_z\) with \(\ell\nmid f_z\)
outside them, since the local group fixes that coordinate.
The only other possible canonical coordinates outside them
are \(X_s\) up to conjugacy for \(s\in L\).
For any such \(s\), the sum \(x_s\) is locally invariant.
The pairing of \(x_s\) with \(U H_x(a,b)\) at \(a\ne0\bmod R\)
is independent of \(b\). In fact, on passing to the axis
it is a sum of \(\lambda(u)^l-1\) over those \(u\ne1\)
for which \(\phi_u(x)\) belongs to the section. Either all
occur or none occur, by the canonical subgroup identification.
In the former case the sum is \(-R\) for every
\(l\ne0\bmod R\). Taking the coefficient at \(\lambda(t)\)
shows that \(e_i\) is orthogonal to each such section sum.
This proves the point, since the coordinates are positive.
Here the argument applies to an \(\ell'\)-element with
\(\ell\mid f_y\) because it centralizes some nonidentity
\(\ell\)-element and can therefore be conjugated into \(L\).

It follows that the \(i\)-coordinate of \(V x_y\) is zero
for \(c\ne0\). For \(c=0\) it is
\[
                     \frac1m\sum_{s\in y^G\cap L}\nu_x(s)
\]
by the canonical positions in \(J_t\).
These are exactly the normalized sums over this section of the
induced character, by restriction of the section indicator
to \(T\). The \(\ell\)-singular values already agree, so
\(\chi_i(y)\) agrees as well. Each \(\nu_x\) occurs \(m\)
times on \(A\) by nondegeneracy of the pairing with \(L\).
This proves the theorem.
\end{proof}
\section{The remaining labels at the prime}
\label{P:sec:boundary}

Use \(A\), \(D_\gamma\) and the model of
Section~\ref{P:sec:model}. Write \(B_A(x,y)\) for the
nondegenerate symmetric pairing on \(A\) supplied by \(mV\).
For \(x\in A\), set
\[
          \Gamma_x=\{\gamma:D_\gamma x=x\},\quad
          h_x=|\Gamma_x|,\qquad k_x=(R-1)/h_x.
\]
The \(\ell\)-blocks meeting \(E\) are indexed by \(x\) up to
\(\Gamma\), using the intersection with \(J_g=A\).
Write \(B_x\) for the block so indexed and \(O_x=B_x\setminus E\).
We use the notation \([c,t,x]\) for actual coordinates in \(E\)
via Proposition~\ref{P:prop:model}.

\begin{theorem}\label{P:thm:boundary}
Every label outside \(E\) either belongs to one of the \(O_x\)
and has degree prime to \(\ell\), or has degree divisible by \(R\)
and is fixed by the local group at \(\ell\).
In each \(O_x\) there are integer columns \(C_{a,x}\)
indexed by \(a\ne0\bmod R\) up to \(\Gamma_x\), of degree
zero, with
\[
 \langle C_{a,x},C_{b,x}\rangle
       =h_x+1_{a\Gamma_x=b\Gamma_x},\qquad
 F(C_{a,x})=\operatorname{Ind}_T^G((1-\lambda^a)\nu_x).
\]
Their eigenvalues vanish off \(E\), and
\begin{equation}\label{P:eq:Cvals}
       \lambda_{[c,t,z]}(C_{a,x})
         =\sum_{\gamma\in\Gamma}
               (1-\lambda(t)^{a\gamma}) B_A(z,D_\gamma x).
\end{equation}
At \(x=0\in A\) these are the original \(V_a\).
Finally, for every simple \(B\) outside \(E\), the eigenvalues
\(\lambda_Y(B)\) as \(Y\) runs through a fixed \(O_x\)
are all congruent modulo the full power \(R\).
\end{theorem}

\begin{proof}
Use the map \(U\) of Proposition~\ref{P:prop:model} and define
\[
                 C_{a,x}=U\bigl([0,1,x]-[a,1,x]\bigr).
\]
The difference belongs to the domain as the negative of the
constant coefficient of \(H_x(a,b)\) in the variable \(b\).
It is integral by the proof there. It is supported in \(B_x\),
since all the \(\phi_t(x)\) belong to this block.
Here one may use \(\phi_t=P_{t,J}^{-1}P_{g,J}\)
for \(J=Z_{1,g}\). It is orthogonal to the coordinates in
\(E\). The Gram formula follows from the orbit vectors, the
first having squared norm \(h_x\). The construction at \(x=0\)
identifies \(C_{a,0}=V_a\) by \Aref{(8.1)}.

For \(x=\iota(s)\), \(s\in L\), the coefficient of \(X_s\)
in \(C_{a,x}\) is one. Indeed, pair this column with the
sum of the canonical vectors in the \(\ell\)-section of \(s\).
The sum is \(W\)-invariant. Its other terms are \(X_{us}\)
for \(u\ne1\) up to \(\Gamma_x\), all in \(E\). To see
that this is the list, use that \(P\) is Sylow in \(C_G(s)\)
and conjugate any nontrivial \(\ell\)-part into \(P\) there.
A conjugation between two such elements normalizes \(T\),
the common centralizer of their \(\ell\)-parts, and hence
normalizes \(P\). On applying \(W\), the column has no
entry at \(X_s\), and the entries at these other terms
sum to
\[
      \frac1R\sum_{[u]\ne[1]}\sum_{\gamma\in\Gamma_x}
                    \bigl(1-\lambda(u)^{a\gamma}\bigr)=1
\]
by the orbit formula. This proves the assertion.

The local Fourier transform of the difference in the model
is supported entirely at \(t\ne1\). Applying the complementary
action then gives \eqref{P:eq:Cvals}, including the vanishing off
\(E\). Thus the degree is zero, and evaluation at the
canonical labels gives the induction assertion, using the
same formula on \(\ell\)-singular elements as in
Theorem~\ref{P:thm:whole}. At \(\ell'\)-elements both sides vanish.

For clarity, the generated subspace in the model is exactly
the span of the \(t\ne1\) positions together with the displayed
differences at \(t=1\). Indeed the arrays \(H_x\) are translates
of the axes and conversely their coefficients give this span.
More explicitly their span contains all the axes by Fourier
inversion in \(H_x(0,b)\), and every \(H_x(a,b)\) is a
linear combination of the specified vectors. Its orthogonal
complement in the actual space is fixed by the local group,
since the translations are trivial there by Theorem~\ref{P:thm:resolution},
and their conjugates generate the group. This proves that
blocks missing \(E\) are singletons with \(R\mid d_i\),
using \Aref{(3.2)}. No coordinate in \(O_x\) can be
orthogonal to all the columns \(C_{a,x}\), for it would then
be fixed in the same way. To see why this is impossible,
if \(e_i\) is fixed, then \(R/d_i\) is a unit at \(\ell\)
by \Aref{(3.2)}. At every column \(j\), the residue of
\((R/d_i)(W^{-1})_{ij}\) depends only on the geometric
block of \(i\), by the proof of \Aref{Lemma 3.2}.
For \(j=i\) this residue is nonzero at \(i\) and zero
everywhere else. Thus \(i\) is alone in its block.

Let \(C\) be the matrix of these \(k_x\) columns at \(x\).
Write \(\mathbf1\) for the vector of ones and \(t_Y=(C\mathbf1)_Y\).
The compression of \(W\) to \(O_x\) is the orthogonal
projection
\begin{equation}\label{P:eq:orthcomp}
       I-C(C^{\mathsf t}C)^{-1}C^{\mathsf t}
          =I-C C^{\mathsf t}+\frac{h_x}{R}
                               (C\mathbf1)(C\mathbf1)^{\mathsf t}.
\end{equation}
In fact the column span maps entirely into \(E\) under \(W\),
and its orthogonal complement in this coordinate space is
fixed. For \(Y\in O_x\), the model also gives
\[
             RW_{Y,[0,u,x]}
                 =-\sum_{[a]_{\Gamma_x}}
                        C_{a,x}(Y)\sum_{\gamma\in\Gamma_x}
                                       \lambda(u)^{a\gamma}
                        \quad(u\ne1).
\]
To check this, project \(R\mathcal W[0,u,x]\) onto \(t=1\).
The coefficient at \([a,1,x]\) for \(a\ne0\) is the indicated
orbit sum. The sum of all these orbit sums is \(-1\), giving
exactly the difference expression, including the coordinate
at \([0,1,x]\).

For \(R=\ell\), degrees in \(O_x\) are prime to \(\ell\) by
\Aref{Lemma 3.1}(2). For \(R>\ell\), \(k_x\ge \ell+1\).
The squared-distance-two argument in
\Aref{Theorem 8.2} applies to the columns of \(C\).
They have a common integral part with one signed unit added
at a distinct position per column. If the signed value of
the common part at these positions is \(b\), then
\(k_x b^2+2b\le h_x\). In fact \(b=0\). The only possible
exception would have \(k_x=\ell+1\), \(h_x=\ell-1\), \(b=-1\),
with no other nonzero rows. The signs on the exceptional
positions agree by equality of the column degrees, and then
every column has nonzero degree, a contradiction.
It follows that each \(t_Y\) is a signed unit or \(k_x\)
times a nonzero integer of absolute value at most \(\sqrt{h_x}\).
All are units at \(\ell\), and the last displayed formula
shows that \(RW_{Y,[0,u,x]}\) is a unit there. This requires
\(\ell\nmid d_Y\) by \Aref{(3.2)}.

Finally \(V\) preserves \(E\) and its complement.
In \(D S=D V W\), compress to an outside row \(B\)
and a column \(Y\in O_x\). Equation~\eqref{P:eq:orthcomp}
and local integrality of \(V\) give
\begin{equation}\label{P:eq:ratioC}
           d_Y\lambda_Y(B)
              \equiv M h_x\,\bigl(V C\mathbf1\bigr)_B\,t_Y
                                      \pmod R,\qquad M=D/R.
\end{equation}
Here the column from \(O_x\) is extended by zero outside it.
Take \(B\) to be the tensor unit. The left side is a unit at
\(\ell\), so both factors on the right are units. Division of
\eqref{P:eq:ratioC} by this special instance proves the claimed
congruence, at every prime over \(\ell\).
\end{proof}
\section{Positive moments and multiplicities at the first occurrence}
\label{P:sec:moments}

Keep the hypotheses and notation of Sections~\ref{P:sec:whole}
and \ref{P:sec:boundary}. For \(n\ge1\) set
\[
               N_n=|\{x\in A:h_x\ge n\}|.
\]
In particular \(N_r=|L^\Gamma|^2\) by the fixed point
argument of Section~\ref{P:sec:intersections}, since \(\Gamma\)
is cyclic. For a product \(H=B_1\otimes\cdots\otimes B_n\)
of simple labels outside \(E\), write \(d_H=\prod_j d_{B_j}\).
Use multiplicity notation \([H:i]\).

\begin{theorem}\label{P:thm:moment}
The multiplicity \([H:[c,t,z]]\) is independent of \(c\)
and \(t\ne1\). Its value \(n_z(H)\) is constant on
\(\Gamma\)-orbits in \(A\). For every \(x\in A\) and every
\(a\ne0\bmod R\) one has
\begin{equation}\label{P:eq:momx}
   L_x(H):=\sum_Y C_{a,x}(Y)d_Y\prod_{j=1}^n\lambda_Y(B_j)
                = R^2 d\sum_{z\in A} n_z(H) B_A(z,x).
\end{equation}
In particular \(L_0(H)\) is nonnegative and at most \(R d_H/k\).
The element \(R^{-1}\sum_{[a]_\Gamma} V_a\) is a self-adjoint
idempotent of the rational fusion ring with spectral support \(E\).

Suppose now that \(H\) has a constituent in \(E\) and no proper
subproduct does. Then \(2\le n\le r\), and
\begin{align}
             L_x(H)&=0 &&\text{if } h_x<n,\label{P:eq:support}\\
             R^{n-2}&\mid n_z(H) &&\text{for every }z,\label{P:eq:ndiv}\\
             d_H &\ge k R^{n-1}d\,\frac{m^2}{N_n}.
                          \label{P:eq:newbound}
\end{align}
\end{theorem}

\begin{proof}
First the sum defining \(L_x(H)\) is independent of \(a\).
A nonzero difference of two columns with the same \(x\)
has squared norm two and degree zero. Thus it is a difference
of coordinate vectors of equal degree. Its eigenvalue
vanishes outside \(E\). By symmetry of \(S\) the two
corresponding eigenvalues of each \(B_j\) agree. This proves
independence and also shows \(L_{D_\gamma x}(H)=L_x(H)\),
by the simultaneous change of the index \(a\).

For each \(t\ne1\) and \(z\in A\) the model gives, at
\(Y\notin E\),
\begin{equation}\label{P:eq:soutside}
  D S_{Y,[c,t,z]}=
    -d\sum_{x\in A} B_A(x,z)
                \sum_{[a]_{\Gamma_x}} C_{a,x}(Y)
                     \sum_{\gamma\in\Gamma_x}\lambda(t)^{a\gamma}.
\end{equation}
Indeed the last two sums with the minus sign give
\(RW_{Y,[c,t,x]}\), as in Section~\ref{P:sec:boundary}.
The formula is independent of \(c\) because it uses only
the component of the Fourier transform at second coordinate
one. Now apply the complementary matrix.

In the Verlinde formula for the multiplicity in question,
\[
      [H:[c,t,z]]=\sum_Y \frac{d_Y}{D}\,
          \overline{S_{Y,[c,t,z]}}\prod_j\lambda_Y(B_j),
\]
the sum over \(Y\in E\) vanishes. In fact, on \(Y=[b,u,y]\)
the \(B_j\) have eigenvalues independent of \(b\) by
\eqref{P:eq:soutside}, since all the degrees here are \(d\).
On summing \(S_{Y,[c,t,z]}\) over \(b\), each orbit term has
a nontrivial character in \(b\) because \(t\ne1\).
For the remaining terms use \eqref{P:eq:soutside}. The
independence of \(L_x(H)\) from \(a\) and the sum \(-1\)
of the nontrivial orbit sums at \(t\) give
\[
        [H:[c,t,z]]
          =\frac{1}{R^2 d m^2}\sum_{x\in A}
                           \overline{B_A(x,z)} L_x(H).
\]
This proves the multiplicity assertion, and Fourier inversion
proves \eqref{P:eq:momx}. The dimension of the part of \(H\)
in \(E\) is \(k R d\sum_z n_z(H)\), giving the upper bound
for \(L_0(H)\). The assertion about the idempotent follows
by summing \eqref{P:eq:Cvals} at \(x=0\).

Assume now the condition on proper subproducts.
All their moments vanish, including that of the empty product.
Fix \(x\) and \(a\). In the sum for \(L_x(H)\) replace
each factor \(\lambda_Y(B_j)\) by its difference from the
value at a single fixed label in the support of \(C_{a,x}\).
The sum is unchanged, since the other terms are lower moments.
Each difference is divisible by \(R\) at every place over \(\ell\),
by Theorem~\ref{P:thm:boundary}. Thus \(L_x(H)\) is divisible
by \(R^n\) at all these places. The inverse formula gives
\eqref{P:eq:ndiv}, since \(\ell\nmid d m\).

There is also a bound on the number of factors. If \(L_x(H)\)
is nonzero, form the \((n+1)\)-by-\((n+1)\) matrix whose
\((i,j)\)-entry is the moment of the prefix of length \(i\)
times the suffix of length \(n-j\), using \(0\le i,j\le n\).
Here the moment is taken on the product of those two words,
including repeated factors when \(i>j\). This matrix is
triangular with nonzero diagonal \(L_x(H)\), by vanishing
on proper subproducts. On the other hand it factors through
the positions in \(C_{a,x}\) by the left side of
\eqref{P:eq:momx}. There are at most \(h_x+1\) positions by
the squared norm. Hence \(n\le h_x\).
In particular \(n\le r\) by \(L_0(H)>0\), and \(n\ge2\)
since the factors are outside \(E\).

Finally the nonnegative integral function \(z\mapsto n_z(H)\)
has Fourier transform supported at no more than \(N_n\)
positions by \eqref{P:eq:support}. Each transform value has
absolute value bounded by \(\sum_z n_z(H)\). Fourier inversion
therefore gives
\[
          R^{n-2}\le\max_z n_z(H)
             \le \frac{N_n}{m^2}\sum_z n_z(H).
\]
The dimension of the part of \(H\) in \(E\) now gives
\eqref{P:eq:newbound}.
\end{proof}

\begin{corollary}\label{P:cor:individual}
If the center is simple, every nonunit simple \(B\) outside
\(E\) has, for some \(2\le n\le r\),
\begin{equation}\label{P:eq:newgap}
        d_B\ \ge\ R\left(\frac{k d}{R}
                               \frac{m^2}{N_n}\right)^{1/n}.
\end{equation}
If \(n=r\) at first occurrence, the multiplicities on \(A\)
are constant on the cosets of \((A^\Gamma)^\perp\).
\end{corollary}
\begin{proof}
In a simple fusion category every nonunit simple tensor
generates. Positive powers suffice, since the dual occurs
in a positive power. For example multiplication by the
simple, divided by its dimension and conjugated by the
dimension vector, gives a finite Markov chain with strictly
positive stationary measure proportional to squared dimensions.
Hence the edge out of the unit lies on a return path.
Apply Theorem~\ref{P:thm:moment} at the first power meeting
\(E\). For \(n=r\), the Fourier support lies in \(A^\Gamma\),
giving the last assertion.
\end{proof}
\subsection{The varying rows and late occurrence}
Let \(I_x\) denote the nonzero constant rows of these
columns, with entries \(c_Y\), and call the other nonzero
rows varying. A column difference has squared norm two
and degree zero. Thus the proof of \Aref{Lemma 12.3}
gives \(k_x\) varying rows of equal degree, one per column,
with entries \(\sigma_x(1_{a=a'}+b)\) on the orbit indices,
\(\sigma_x=\pm1,\ b\in\ZZ\). In particular
\[
       1\le w_x:=\sum_{Y\in I_x}c_Y^2=h_x-k_x b^2-2b
                                                        \le h_x .
\]
The lower bound follows since the varying part alone
cannot have degree zero. For a simple \(X\notin E\),
all varying rows at \(x\) have a common eigenvalue
\(b_x(X)\), by \cref{P:thm:boundary} and symmetry of \(S\).
The same holds for every power, with value \(b_x(X)^j\).
In the rest of this subsection fix such an \(X\).

At a constant row \(Y\in I_x\) use \eqref{P:eq:soutside}
and the sum \(-1\) of the nontrivial orbit sums to evaluate at \([0,t,0]=X_t\) for \(t\ne1\), obtaining
\begin{equation}\label{P:eq:rowres}
        \chi_Y(t)=(r/h_x)c_Y,\qquad
                     d_Y\equiv(r/h_x)c_Y\pmod \ell .
\end{equation}
Indeed all \(r/h_x\) conjugate points of \(x\) have the
same coefficient there. For the congruence reduce the
ordinary character on an \(\ell\)-element.

\begin{lemma}\label{P:lem:late}
Suppose \(X^j\) misses \(E\) for \(1\le j\le b'\).
If \(h_x\le b'\), then \(\lambda_Y(X)=b_x(X)\)
for all rows occurring in \(C_{a,x}\).
\end{lemma}
\begin{proof}
By symmetry of \(S\) and \cref{P:thm:boundary},
\(\sum_Y C_{a,x}(Y)d_Y\lambda_Y(X)^j=0\)
for \(0\le j\le b'\). At most \(h_x+1\) distinct
values occur. Vandermonde inversion gives a zero sum of
the weights at each. No nonempty subset of the constants
has sum zero by \eqref{P:eq:rowres}, since
\(0<(r/h_x)\sum c_Y^2\le r<\ell\) on that subset.
The claim follows.
\end{proof}

\section{The residue at an arbitrary second prime}\label{P:sec:residual}
We keep the notation of \cref{P:sec:torus}, with
arbitrary cyclic complementary factor \(L\). The prime below need
not occur to exponent one in \(|G|\). We use a single point
of the complementary metric group and the average of the
columns on an orbit.

\begin{theorem}\label{P:thm:residual}
Let \(s\mid m\) be a prime, and suppose a point \(y\)
of the \(s\)-primary subgroup \(A_s\) of \(A\) has orbit
size \(f>1\). If \(X\) is simple and \(X^j\) misses \(E\)
for \(1\le j\le r/f\), then at all positions of \(C_{a,0}\)
\[
                  \lambda_i(X)\equiv b_0(X)
\]
modulo every place over \(s\). In particular when the
values are rational integers the congruence holds modulo
\(s\) in \(\ZZ\).
\end{theorem}
\begin{proof}
Put \(l=|L|_s\) and
\(\bar C_x=(R-1)^{-1}\sum_{a\ne0} C_{a,x}\).
The average is over all nonzero charges and so is
independent of the choice of point in the orbit.
For \(x\in A_s\), \cref{P:prop:model} gives
\[
        l S_s C_{a,x}=\sum_{z\in A_s} B_A(z,x) C_{a,z}.
\]
Indeed the action on this primary factor is its own
Weyl action, leaving all other factors unchanged. The
inverse formula has the conjugate pairing. In particular,
for the coordinate projection \(P\) of any geometric
\(s\)-block at the specified place, one has
\[
          \|P\bar C_0\|^2=f\|P\bar C_y\|^2 .
\]
To see this, pair \(l S_s P\bar C_0\) with
\(\bar C_y\) and move \(S_s\) across. It commutes with
\(P\) by \Aref{Lemma 3.2}. Only the \(f\) points of
the orbit of \(y\) contribute on the first side, and
only zero on the other, by disjoint support.

If \(i\) is a constant row at zero, its block therefore
contains a row occurring at \(y\). By \cref{P:lem:late}
the eigenvalue on that row is \(b_y(X)\), whence
\(\lambda_i(X)\equiv b_y(X)\). To compare the varying
rows, take two charges \(a,b\) in distinct
\(\Gamma\)-orbits. Their column difference at zero is
a difference of varying rows up to sign. In its image
under \(l S_s\), the part supported on \(O_y\) is
\[
           \sum_{z\in\Gamma y}(C_{a,z}-C_{b,z}).
\]
By the orbit rule, the terms of the first kind at \(y\)
run once over the \(f\) distinct \(\Gamma_y\)-orbits
in \(\Gamma a\), and those of the second kind over
the disjoint list for \(b\). The common terms cancel,
leaving \(2f\) nonzero varying entries. As \(S_s\)
preserves blocks, at least one varying row at zero
shares a block with such a row. Thus \(b_0(X)\equiv
b_y(X)\), giving the result.
\end{proof}

\begin{remark}\label{P:rem:point}
One can take \(y=\iota(v)\) whenever some \(s\)-element
\(v\in L\) is moved by the normalizer. One then needs
only the action on the ordinary torus. For several
primes \(s\), the resulting rational congruences combine
by coprimality.
\end{remark}
\subsection{Two divisibilities with the full square}
Let \(s\) be a prime of \(m\), \(l=|L|_s\), and
assume \(\Gamma\) fixes no nonzero point of \(A_s\)
as a group. Equivalently \(L_s^\Gamma=1\), by the
fixed point calculation of \cref{P:sec:intersections}.
Let \(X\) be an integral linear combination of the unit
and simple labels \(X_j\) such that \(X_j^i\) misses \(E\)
for \(1\le i\le\lfloor r/2\rfloor\).

\begin{proposition}\label{P:prop:squarepower}
For every positive integer \(j\),
\[
              \sum_{Y\in I_0}c_Y^2
                  (\lambda_Y(X)-b_0(X))^j\in l^2\OO .
\]
Here \(b_0\) denotes the common varying eigenvalue extended
by linearity. If \(m=l\), then for every word \(H\) in the given
simple labels one also has
\begin{equation}\label{P:eq:fulltransition}
   \frac{1}{R^2m^2}\sum_{Y\in I_0}c_Y^2
       (\lambda_Y(H)-b_0(H))\in\ZZ_{\ge0}.
\end{equation}
\end{proposition}
\begin{proof}
Consider a word \(H\) in the given letters. Write
\[
        \alpha_x(H)=R^{-2}\sum_{Y\in I_x}c_Y^2
                  (\lambda_Y(H)-b_x(H)).
\]
At every \(0\ne x\in A_s\), \(\alpha_x(H)=0\)
by \cref{P:lem:late} for the individual letters.
For \(t,u\ne1\) in different \(\Gamma\)-orbits we claim
\begin{equation}\label{P:eq:trans}
 [H\otimes[c,t,z]:[b,u,w]]
    =\frac1{m^2}\sum_{x\in A}\ \sum_{y\in\Gamma x}
        B_A(x,z)\overline{B_A(y,w)}\,\alpha_x(H).
\end{equation}
For \(Y\in O_x\) write
\[
        f_Y(t,x)=-\sum_{[a]_{\Gamma_x}} C_{a,x}(Y)
                       \sum_{\gamma\in\Gamma_x}\lambda(t)^{a\gamma}.
\]
Extend this by zero outside \(O_x\).
For a fixed \(x\), the weighted column Gram matrix is
\[
  \sum_Y C_{a,x}(Y)C_{b,x}(Y)\lambda_Y(H)
   = b_x(H)(h_x+1_{[a]=[b]})+R^2\alpha_x(H).
\]
Summing a nontrivial orbit character over the orbit indices
gives \(-1\) at \(t\ne1\). The matrix of their inner products
when summing over those indices, evaluated at \(t,u\), has
entries \(R\,1_{u\in t^{\Gamma_x}}-h_x\), by cyclic Fourier
orthogonality. Hence
\begin{equation}\label{P:eq:grammove}
 \sum_Y f_Y(t,x)\overline{f_Y(u,x)}\,\lambda_Y(H)
       =R\,1_{u\in t^{\Gamma_x}}b_x(H)+R^2\alpha_x(H).
\end{equation}
If \(y\) lies in the orbit of \(x\), replacing the second
\(x\) in the left side by \(y\) amounts to changing \(u\)
by a power from \(\Gamma\), by the orbit vectors in
Section~\ref{P:sec:model}. For distinct orbits of \(x,y\)
the corresponding product is zero by disjoint support.

Apply the Verlinde formula to the left hand side of
\eqref{P:eq:trans}. In the spectral sum over \(E\), the
eigenvalue of \(H\) is independent of the first coordinate by
\eqref{P:eq:soutside}. The sum over this coordinate vanishes,
since the two Fourier frequencies belong to different orbits
of \(t,u\). For the other rows insert \eqref{P:eq:soutside},
so each \(S\)-entry is a sum of terms
\(B_A(x,z)f_Y(t,x)/(Rm)\). Formula~\eqref{P:eq:grammove}
gives \eqref{P:eq:trans}. If \(m=l\), then \(A=A_s\),
so only \(x=0\) contributes. This gives \eqref{P:eq:fulltransition}.
In general, average \eqref{P:eq:trans} over \(z\in A_{s'}\), fixing
\(w=0\). The denominator in the average is prime to \(s\).
By orthogonality only \(x\in A_s\) contribute. Hence
\(\alpha_0(H)/m^2\) is integral at \(s\). This holds
for every \(H\), and \(\alpha_0\) vanishes on the unit.
Taking the linear combination giving
\((X-b_0(X)\mathbf1)^j\) proves the claim at all places
over \(s\), since the eigenvalues are integral.
\end{proof}

\begin{proposition}\label{P:prop:squaremoment}
For a word \(H\) of length at least two in simples
outside \(E\), suppose every proper subword misses \(E\).
Suppose either that its length \(j\) exceeds \(r/2\)
or that at least one letter \(X\) has \(X^i\) missing
\(E\) for every \(1\le i\le\lfloor r/2\rfloor\). Then
\[
                         d l^2\mid L_0(H)
\]
in the rational integers.
\end{proposition}
\begin{proof}
If \(H\) misses \(E\) this follows from \eqref{P:eq:momx}.
For \(h_x\le r/2\), \cref{P:thm:moment} gives \(L_x(H)=0\)
in the first case. In the second case write \(H=XH'\)
and use \cref{P:lem:late} for \(X\) to obtain
\(L_x(H)=b_x(X)L_x(H')=0\). Hence the Fourier transform of
\(z\mapsto n_z(H)\) is supported on the points fixed by
\(\Gamma\), which all lie in \(A_{s'}\). By Fourier inversion
\(n_z(H)\) is constant on cosets of \(A_s\), of size \(l^2\).
Use \eqref{P:eq:momx} at zero.
\end{proof}
\subsection{A free orbit and the principal block}
\begin{proposition}\label{P:prop:fullorbit}
Let \(s\) be any prime dividing \(m\).
Suppose a point of \(A_s\) has orbit of size \(r\).
Then every constant row in \(I_0\) belongs to the
principal geometric block at \(s\), at every place
over \(s\). In particular
\[
                    \lambda_i(H)\equiv d_H
\]
at that place for every integral test \(H\) and
\(i\in I_0\). No assumption on first occurrence is
necessary here.
\end{proposition}
\begin{proof}
Use the averages \(\bar C_x\) in the proof of
\cref{P:thm:residual} and take for \(P\) the projection
on the principal block. For the point \(y\) in the
hypothesis we have \(h_y=1\). Thus \(w_y=1\)
by the formula preceding \cref{P:lem:late}.
There is exactly one constant coefficient, a sign.
The squared norms of the averages are
\[
          \|\bar C_y\|^2=1+\frac1{R-1},\qquad
          \|\bar C_0\|^2=r+\frac r{R-1}
\]
by the Gram matrices. The block identity gives
\(\|P\bar C_0\|^2=r\|P\bar C_y\|^2\).
Since the unit contributes one to the left side
and \(r/(R-1)<1\), the constant position at \(y\)
must occur in the block. Hence the left side is
at least \(r\). Its complement has squared norm
less than one, so no nonzero integral constant
coefficient at zero can lie there. This holds at
each choice of place. The congruence extends by
linearity to coefficients integral at that place.
\end{proof}

\begin{proposition}\label{P:prop:fixedgain}
Under the hypotheses of the first-occurrence assertion
of \cref{P:thm:moment}, suppose the length exceeds every proper
divisor of \(r\). Let \(s\mid m\) be a prime and write \(l=|L|_s,\ l_0=|L_s^\Gamma|\). Then
\[
                    d(l/l_0)^2\mid L_0(H).
\]
\end{proposition}
\begin{proof}
By \eqref{P:eq:support} the Fourier transform is supported
on \(A^\Gamma\). Its \(s\)-component has order \(l_0^2\)
by the fixed point calculation of
\cref{P:sec:intersections}. Thus the multiplicities
\(n_z(H)\) are constant on cosets of the annihilator
in \(A_s\), of size \((l/l_0)^2\). Apply \eqref{P:eq:momx}.
\end{proof}
\section{A transitive complementary prime}\label{P:sec:companion}
In this section keep the hypotheses of \cref{P:sec:torus},
take \(R=\ell\), let \(m\) be an odd prime,
and suppose
\[
 r=2(m-1),\qquad d_m=m,\qquad
           \Gamma\text{ is transitive on }L\setminus\{1\}.
\]
The stabilizer of any nonzero point of \(A\) has order at
most \(r/2\), since a generator of \(\Gamma\) has no nonzero
fixed point on \(L\) or its dual \(A/L\).

Let \(X\notin E\) be simple with rational integral eigenvalues
on all the rows of \(C_{a,0}\). Suppose \(X^j\) misses \(E\)
for \(1\le j\le r/2\). Write \(I=I_0\), \(w=w_0\) and
\(*\) for the varying rows at zero, counted together.
Then \(t_i=(d_X-\lambda_i(X))/\ell\) is integral for
\(i\in I\cup\{*\}\), by \cref{P:thm:boundary} at the unit.
Recall the expression
\[
   \alpha_x(X)=\ell^{-2}\sum_{Y\in I_x}c_Y^2
                                (\lambda_Y(X)-b_x(X)).
\]
\begin{theorem}\label{P:thm:companion}
All \(g_i=t_i/m\), \(i\in I\cup\{*\}\), are integers.
If \(b\) is the first exponent for which \(X^b\) meets \(E\), then
\begin{equation}\label{P:eq:first}
             \frac{\ell}{k}(d_X/\ell)^b\ge d m^{b-1}.
\end{equation}
Further,
\begin{equation}\label{P:eq:mass}
      0\le \ell^2\alpha_0(X)
        =\ell m\biggl(w g_*-\sum_{i\in I}c_i^2g_i\biggr),
   \qquad \sum_{i\in I}c_i^2g_i\equiv w g_*\pmod m .
\end{equation}
\end{theorem}
\begin{proof}
Apply \cref{P:thm:residual} at \(s=m\) with any
\(y=\iota(v)\), \(1\ne v\in L\). Its orbit has size
\(f=m-1\ge2\), so \(r/f\le r/2\). Since the unit
occurs at zero, the conclusion
gives \(m\mid d_X-\lambda_i(X)\) at every position. This proves
integrality of the \(g_i\). Equation~\eqref{P:eq:fulltransition} at \(H=X\) makes
\(\alpha_0(X)/m^2\) a nonnegative integer.
Expanding \(\alpha_0(X)\) and cancelling \(m\), using
\((m,\ell)=1\), gives \eqref{P:eq:mass}.

For a column \(Z=C_{a,0}\) the moment
\(\mathfrak m_Z(X^b)=\sum_i Z(i)d_i\lambda_i(X)^b\)
is a positive multiple of \(d\) by \eqref{P:eq:momx} at \(x=0\).
All lower moments vanish by the same identity. Thus this integer equals
\((-\ell m)^b\sum_i Z(i)d_i g_i^b\), and is at least
\(\ell^b m^{b-1} d\). To bound it above use symmetry of
\(S\) and average over the conjugates. On \(E\) the mean
of \(r-\rho_a(t)\) is \(r\ell/(\ell-1)=\ell/k\), giving
\eqref{P:eq:first}.
\end{proof}

\begin{theorem}\label{P:thm:residues}
In addition assume that \(X^j\) misses \(E\) through
\(j=r-1\), and that \(g_i>0\) for \(i\ne0\). Then
\(|I|=r\), all coefficients of one column on its support
are signs, with just one varying position after reindexing,
and the \(r+1\) integers \(g_i\) are distinct. Put
\[
                    N=\frac1d\prod_{i\ne0} g_i .
\]
One has \(N\in\ZZ_{>0}\) and
\[
      d_i\prod_{j\ne i}|g_i-g_j|=dN,\qquad
              N\equiv g_*^r\pmod\ell .
\]
If \(m\nmid N\), then every \(i\in I\) satisfies
\begin{equation}\label{P:eq:principal}
            \lambda_i(X_h)\equiv |h^G|\pmod{\ell m}
                                       \qquad(h\in G)
\end{equation}
in the rational integers.
\end{theorem}
\begin{proof}
Use \cref{S:lem:endpoint} at \(t_i\). The moments through \(r-1\)
vanish, and the next is divisible by \(d\) after division
by \(\ell^r\), since \((\ell,d)=1\).
Scaling then gives the distinctness and product assertions,
initially with \(m^r N\) integral. At the constant positions
the signed degrees are one modulo \(\ell\). Newton's identities
for \(g_i-g_*\) using \(g_0=0\) give
\[
      \prod_{i\in I}(T-g_i)\equiv
                  (T-g_*)^r-(-g_*)^r\pmod\ell.
\]
Differentiate at zero and include the varying factor.
The congruence follows since \(d\equiv r\bmod\ell\)
by the Sylow count. Two of the \(2m-1\) integers coincide
modulo \(m\), so \(m\mid d N\) by the product equations.
Hence \(N\) is integral.

Suppose \(m\nmid N\). No residue modulo \(m\) can occur
three times, since then \(m^2\mid dN\).
Exactly one occurs once and the others twice.
By \eqref{P:eq:mass}, the sum over all positions is
\((r+1)g_*\equiv-g_*\pmod m\). Thus the singleton is
the varying residue. Its degree has \(m\)-part exactly \(m\).

Let \(P_m\) project onto the principal geometric \(m\)-block.
It commutes with \(S_m\) by \Aref{Lemma 3.2}. On the columns
\cref{P:prop:model} gives
\begin{equation}\label{P:eq:dual}
            S_m C_{a,x}=\frac1m\sum_{y\in A} B_A(y,x) C_{a,y}
\end{equation}
and the inverse with conjugated coefficients. Indeed only
\(m\) acts on this complementary factor.

No varying row \(Y\) at zero is principal at \(m\).
Otherwise let \(Y'\) be another such row, meaning another
varying row at zero. Then \(e_Y-e_{Y'}\) is a signed column
difference and its \(S_m\)-image has entry \(1/m\) at \(Y\)
by \eqref{P:eq:dual}. On the other hand \Aref{Lemma 3.2}
gives
\[
       (m^2/d_Y)(S_m)_{Y,J}\equiv0
                    \qquad(J=Y,Y')
\]
at the place over \(m\), since \(m\mid d_J\) on these rows
and a nonprincipal column has zero entry. Here \(|G|_m=m^2\),
and we use the conjugate Weyl matrix in the lemma.
The difference \(m/d_Y\) is a unit, a contradiction.

Take \(x=\iota(s)\), \(1\ne s\in L\), so \(h_x=2\).
The varying rows in \(O_x\) are also outside the principal
\(m\)-block. Indeed apply \(S_m\) to a difference of columns
at zero. Its principal projection is zero. On \(O_x\),
as \(y\) runs over the orbit of \(x\), the charge in
\(C_{a,y}\) runs exactly once through the \(\Gamma_x\)-orbits
in the \(\Gamma\)-orbit of \(a\), by the orbit rule.
Thus the entries at the varying positions of the two charge
orbits are \(\pm1/m\), with the common shift cancelling.
Every orbit is covered since \(k\ge2\).

There are exactly two constant rows at \(x\), with coefficients
signs. Indeed \(k_x\ge4\) and \(w_x>0\) force zero shift,
and two is the sum of their squares. One is \(X_s\),
principal at \(m\) by \Aref{Lemma 3.2}.
If it were the only principal row there, then
\(P_m C_{a,x}=e_{X_s}\). At the unit \eqref{P:eq:dual}
would give \((S_m)_{0,X_s}=1/m\).
This contradicts the principal congruence since
\(m\nmid d_{X_s}\), a Sylow subgroup at \(m\) containing
\(s\) being abelian of order \(m^2\).
Hence both rows are principal.
Pair \(S_m C_{a,0}\) with \(P_m C_{a,x}\), and transfer
\(S_m\) to the other side. Using \eqref{P:eq:dual} both ways gives
\[
                2(m-1)/m=\|P_m C_{a,0}\|^2/m .
\]
Thus all \(r\) constants at zero are principal at \(m\).

The local diagonals permute the columns at zero and fix
the integer eigenvalues on \(X\). Indeed on the complementary
metric group they fix zero, and on the \(\ell\)-coordinates
they rescale the charges. Distinctness of the \(g_i\)
therefore fixes each constant position individually under
all Galois permutations. Its fusion character is rational,
hence integral. The principal congruence at the place over
\(m\) becomes a congruence modulo \(m\) in \(\ZZ\).
Combine with \cref{S:prop:common} to get \eqref{P:eq:principal}.
\end{proof}
\clearpage
\part{The finite simple unitary groups}
\section{The categorical tests for the unitary groups}\label{U:sec:tests}
From now on \(q=p^f\) is the finite field parameter,
\(n\ge3\), and \(G={}^2A_{n-1}(q)=\PSU_n(q)\) is simple.
We keep the notation of \cref{S:sec:input}. Assume for
contradiction that \(\mathcal Z=Z(\mathcal C)\) is simple.
This suffices by \cref{S:prop:reduction}, with the Steinberg
character. The class sizes make the center non-pointed. Thus
every nonunit simple has degree greater than one and different
from a prime power. Also \(|\lambda_i(j)|<d_j\) whenever
\(i,j\ne0\).

For a union of classes let \(K\) denote its class sum and
\(J(K)\) the corresponding sum of canonical labels, extending
linearly. If \(K\) is self-adjoint then
\begin{equation}\label{U:eq:variance}
 \lambda_i(J(K))=\mathbb E_i\omega_\rho(K),\qquad
 \lambda_i\bigl(J(K^2)-J(K)^2\bigr)=\operatorname{Var}_i\omega_\rho(K).
\end{equation}
Here \(\omega_\rho\) denotes the ordinary class scalar, with
probabilities \([\chi_i:\rho]\rho(1)/d_i\) on \(\rho\in\Irr G\).
Both formulas follow from the canonical values. Each canonical
term of \(J(K^2)\) occurs in \(J(K)^2\) by \Aref{Proposition 22.1}.
These facts allow a moment identity for a single canonical object
to be used also for the variance.

\subsection{The cyclic Sylow input}
We give the form of \cref{S:prop:common,S:prop:lift,S:prop:moments} that is needed.
Suppose a set of primes \(\ell\) has cyclic Sylow subgroups
\(P_\ell\) of orders \(R_\ell\), with a common centralizer
\(T=C_G(t)\) for \(1\ne t\in P_\ell\), and common
\(s=[N_G(P_\ell):T]\ge3\). Write
\[
  R=\prod_\ell R_\ell,\quad d=[G:T],\quad Q_0=d_p,\quad B=d/Q_0,
              \quad k_\ell=(R_\ell-1)/s .
\]
We will have \(p\nmid R\), and \(\ell\ge2s+1\) except
in a separate use of \cref{S:thm:transitive} for \(\PSU_4(2)\)
where \(T\) is cyclic. For a generator
\(\xi_\ell\) of the character group of \(P_\ell\), extended
trivially across its complement in \(T\), put
\(D_{\ell,a}=\Ind_T^G(1-\xi_\ell^a)\).
There are integral columns \(V^\ell_a\) in the center indexed
by the nonzero \(a\bmod R_\ell\) up to the normalizer action.
Their Gram matrix has diagonal \(s+1\) and other entries \(s\).
The set \(I\) of their nonzero constant rows includes the unit
with coefficient one, and no other canonical position.
Writing \(c_i\) for the common entry at \(i\in I\), we have
\begin{align}
 d_i&\equiv c_i\pmod R,\qquad
       \lambda_i(H)\equiv\deg H\pmod{R\OO}\quad(i\in I),\label{U:eq:cong}\\
 d&\mid \mathfrak m_Z(H):=\sum_i Z(i)d_i\lambda_i(H)
                    =\sum_j H(j)d_j\lambda_j(Z),\qquad Z=V^\ell_a .
                    \label{U:eq:moment}
\end{align}
Here \(H\) is any integral fusion ring element and \(\OO\)
denotes the ring of algebraic integers. On the union of the
supports at \(\ell\), \(\langle\chi_i,D_{\ell,a}\rangle=V^\ell_a(i)\).
For \(T\) cyclic the columns have degree zero and \(F(V^\ell_a)=D_{\ell,a}\).

We use two further consequences. First, if
\(D_{\ell,a}=R^0-\eta\varrho_{\ell,a}\), with distinct
irreducibles of degree \(B\) orthogonal to \(R^0\) and
\(\eta=\pm1\), then the condition \(p\mid d_i\) on \(I\setminus\{0\}\)
gives
\begin{equation}\label{U:eq:lift}
 V^\ell_a=C-\eta e_{Y_{\ell,a}},\qquad
 C=\sum_{i\in I} c_i e_i,\qquad \chi_{Y_{\ell,a}}=\varrho_{\ell,a},
 \qquad \sum_{i\in I}c_i^2=s,\quad d_i\mid c_i d .
\end{equation}
Here take the largest auxiliary prime \(\ell\) and assume
\(k_\ell\ge2\), with \(k_\ell\ge3\)
if there are several primes in our applications. When \(T\)
is noncyclic we also require \(Q_0>2s(1+\sqrt\ell)\).
For cyclic \(T\) one varying degree prime to \(p\) suffices
instead of the condition on constants.

Second, for cyclic \(T\) with \(\sum k_\ell\ge2\), take \(a\) of additive order \(\ell\).
The nonzero spectrum of \(Z=V^\ell_a\) has positive real part
and occurs only at degrees divisible by \(d\). For \(X=X_u\)
with \(u\) of order prime to \(R\), with rational class and
\(R\mid d_X\), we have
\begin{equation}\label{U:eq:bound}
 (s+1/2)(d_X/R)^j<d\quad\Longrightarrow\quad
                    \lambda_L(Z)=0\qquad(L\subset X^j)
\end{equation}
for every simple constituent \(L\). This is
\cref{S:prop:moments,S:rem:mean}. In fact the moment is
rational and the mean over Galois conjugates of each nonzero
spectral value is \(s\ell/(\ell-1)\le s+1/2\).
The same bound with the exact factor can be used after
subtracting any known contribution to the dimension
outside the spectral support.
\section{A signed content formula for the unitary series}
\label{U:sec:sylowUnitaryData}

The sign change in the field parameter
of the character formulas has two consequences. The
transvection coordinates can have either sign, and
the scalar group now has order \(q+1\). The following
ordinary calculations will let us use both signs.

\subsection{Transvection ratios}

Put \(x=-q,\ T_m=(x^m-1)/(x-1)\), including \(T_0=0\),
and \(\tau_m=|T_m|\). Write \(G_m=\mathrm{GU}_m(q)\)
for the full isometry group. A transvection \(u\)
has class size \(D_m=T_m(x^{m-1}-1)\) in \(G_m\)
for \(m\ge2\). This follows by counting isotropic
lines and then \(q-1\) nonidentity elements at each
line. In dimension at least three there is a single
special unitary class too, by correcting the determinant
on an orthogonal complement of a hyperbolic plane.
The class survives with the same size in the scalar
quotient, by the uniqueness of unipotent lifts.
Write \(\kappa_\rho=D_m\rho(u)/\rho(1)\) for the
ordinary class-sum scalar.

\begin{lemma}\label{U:lem:sylowUnitaryContent}
For an irreducible \(\rho\) of \(G_m\), use the
partitions \(\lambda_\theta\) on the orbits of
multiplicative parameters in the unitary characteristic
map, with the trivial character given by a row on the
trivial parameter. Write \(d_\theta\) for the orbit
length. Then
\begin{align}
 \kappa_\rho+T_m
      &=x^{m-1} S_\rho,\qquad
 S_\rho=\sum_{d_\theta=1}
        \ \sum_{b\in\lambda_\theta}x^{\operatorname{cont}(b)},
                              \label{U:eq:sylowUnitaryContent}\\
 q^{m-1}&\mid \rho(1)-\rho(u). \label{U:eq:sylowUnitaryDiff}
\end{align}
In particular for \(m\ge3\) the only ordinary irreducible
of \(\mathrm{PSU}_m(q)\) vanishing on the transvection
class is the Steinberg character. For every nontrivial
ordinary irreducible of this quotient,
\begin{equation}\label{U:eq:sylowUnitaryBound}
                      |S_\rho|\le \tau_{m-1}+1
                                     \qquad(m\ge4),
\end{equation}
where \(S_\rho\) is computed using any lift to a
full-group irreducible containing the given character.
\end{lemma}
\begin{proof}
We detail the sign convention and the specialization.
Use power sums \(p_j^{(\theta)}\) corresponding to the
Deligne--Lusztig characters of single cycles of length
\(j d_\theta\) with parameter from \(\theta\).
This absorbs the sign \((-1)^{j d_\theta-1}\) of
\cite[Theorem 4.2]{TV}. In each alphabet the change of
variables is the composition of the Schur involution
and scaling the variables by \((-1)^{d_\theta-1}\).
Thus tensor products of Schur functions in these independent
alphabets give the irreducibles up to overall signs,
with the partitions transposed from that convention.
Here we use \cite[Corollaries 4.2--4.3 and Theorem 5.1]{TV}.
The product \(\star\) across ranks is Lusztig induction.
Its class formula distributes the primary partitions between the
factors with Hall polynomials evaluated at \(x^j\) on primary
orbits of length \(j\) under \(x\)-th powering
\cite[Proposition 4.4 and (4.2)--(4.3)]{GLT}.
The degree formula in this convention is
\[
  \rho(1)=\frac{\prod_{i=1}^m|x^i-1|\,
                q^{\sum_\theta d_\theta n(\lambda_\theta)}}
         {\prod_\theta\prod_{b\in\lambda_\theta}
                          |x^{d_\theta h(b)}-1|},\qquad
              n(\lambda)=\sum_{i\ge1}(i-1)\lambda_i ,
\]
where \(h(b)\) is the hook length.

On unipotent elements the parameters disappear. More
explicitly, replace \(p_j^{(\theta)}\) by \(p_{j d_\theta}\)
in one alphabet. The evaluations at \(1,u\) are those
in the general linear characteristic map with field
parameter specialized to \(x\), including the same overall
sign. This is the Green function formula for the power
sums \cite[Theorems 4.1--4.2]{TV}, or the Hall polynomial rule
just recalled. For a homogeneous
function \(P\) of degree \(m\) in the single alphabet
let \(E_m(P)\) denote its degree in this specialization,
and \(U_m(P)\) its value at the transvection. Then
\[
  D_m U_m(P)+T_m E_m(P)
       =x^{m-1}T_m E_{m-1}(\partial P/\partial p_1).
\]
In positive field parameter this follows by averaging
on the line radical for the unipotent basis, with
Pieri removal as derivative. Equivalently use
\Aref{(14.3)} and its derivative calculation.
It is a polynomial identity and hence holds at \(x=-q\).

The degree functional divided by
\(\prod_{j=1}^m(x^j-1)\) is multiplicative, by the
Gaussian degree formula. In the derivative only the
alphabets with \(d_\theta=1\) can contribute, each
through its first power sum. In the quotient
\(T_m E_{m-1}(\partial P/\partial p_1)/E_m(P)\)
all other factors cancel for each term of the derivative.
For that alphabet the Schur specialization in the proof
of \Aref{Lemma 14.1} gives exactly the
indicated sum of powers of \(x\). This proves
\eqref{U:eq:sylowUnitaryContent}.

For \eqref{U:eq:sylowUnitaryDiff} use
\[
  D_m(\rho(1)-\rho(u))=x^{m-1}\rho(1)(T_m-S_\rho).
\]
The degree formula cancels all powers of \(p\) in the
denominators of \(S_\rho\), since a box in row \(i\)
has content at least \(1-i\). Also \(D_m\) is prime
to \(p\), and \(\rho(u)\) is a rational integer.
For vanishing at \(u\), the denominator of
\(T_m/x^{m-1}\) is exactly \(q^{m-1}\), forcing
a box of content \(1-m\). This is a full column
on a linear datum, hence Steinberg up to determinant
twist. Conversely that column gives zero.

For the bound, the transvection ratio is unchanged
on restriction, by the single-class observation.
A row of length \(j\) contributes at most \(\tau_j\)
in absolute value. There is no row of length \(m\)
unless the restriction is trivial. For positive \(j\)
the differences \(\tau_{j+1}-\tau_j\) are nondecreasing
and for \(j\ge2\) are at least one, since they equal
\(\big((q-1)q^j+2(-1)^j\big)/(q+1)\).
Thus if the largest row has length at least two,
move boxes to that row up to the cap \(m-1\), bounding
the sum by \(\tau_{m-1}+1\). One can first add singleton
rows up to total length \(m\). If all rows have length
one use \(m\le\tau_{m-1}+1\) for \(m\ge4\).
\end{proof}

\subsection{Ordinary characters at an odd cycle}

Let \(s\ge3\) be odd, \(n=s+l,\ 0\le l<s\), and
put \(H=\gcd(n,q+1)\). We use
\begin{equation}\label{U:eq:sylowUnitaryData}
 \begin{aligned}
 J&=\{l+1,\ldots,n\}\setminus\{s\},
    & c&=s+2l-1,\quad C_0=q^c,\\
 Q_0&=q^{cs/2},&
 B&=\prod_{j\in J}|x^j-1|,\qquad
 L=\prod_{j\in J}(1-x^{-j}),\\
 d&=Q_0 B=C_0^s L,&
 \eta&=(-1)^{cs/2},\qquad b=x^{n-1}T_l-T_n .
 \end{aligned}
\end{equation}
Thus \(b\le0\) and \(D_n-b=C_0 T_s\). In fact
\(b=-T_s\) for \(l=0,1\) and for \(l\ge2\) the
term \(x^{n-1}T_l\) is negative and has absolute
value at least \(\tau_n\). For this last comparison
use \(\tau_l\ge1\) and \(\tau_n<q^{n-1}\).
Take \(R>1\) to be the product of the full powers
in \(q^s+1\) at primes of order \(s\) on \(x\).
Write \(\mathcal P\) for the subgroup of order \(R\) on
the single-cycle torus, acting trivially on the
complement. This lies in the determinant kernel.
Every nonidentity element has common centralizer
\[
   T=\big((C_{q^s+1}\times G_l)\cap\mathrm{SU}_n(q)\big)
                                   /Z(\mathrm{SU}_n(q))
\]
in \(G\), of index \(d\). In this display \(C_{q^s+1}\)
denotes the cyclic torus. Its elements with nonidentity
part in \(\mathcal P\) have \(s\) distinct conjugates under
\(x\)-th powering, also forming one irreducible orbit
under \(q^2\)-th powering since \(s\) is odd. Determinants
are corrected on the torus by the surjective determinant
map. The full-group centralizer preserves the two blocks,
acting by field multiplication on the first. In the projective
quotient no extra centralizer appears. Indeed the order
of a lift supported on the primes of \(R\) is coprime
to the order of the scalar kernel, so a conjugate differing
by a scalar is equal to it. Each power in the indicated
orbit is realized by isometry, by the unitary class
parametrization, and the determinant is corrected in the
centralizer. There is no other possible power by the eigenvalues.
The index and Sylow assertions follow by cancelling in
\(|G_j|=q^{\binom j2}\prod_{i=1}^j|x^i-1|\), since only
index \(s\) is divisible by \(s\) in this range. Thus
the normalizer quotient has order \(s\) with action by
\(x\), also at each prime in \(R\).

\begin{lemma}\label{U:lem:sylowUnitaryOrd}
Let \(\xi\) be a nontrivial character of \(\mathcal P\),
extended trivially across the other factors of the
cycle torus, and then to \(T\) by projection. Write
\(P_s(\xi)\) for the single-cycle Deligne--Lusztig
character in rank \(s\). Restrict to the special group
and descend after forming the indicated products.
Then
\[
   R^0=P_s(1)\star h_l,\qquad
   \varrho_\xi=\eta P_s(\xi)\star h_l,\qquad
   \operatorname{Ind}_T^G(1-\xi)=R^0-\eta\varrho_\xi .
\]
Here \(\varrho_\xi\) is irreducible of degree \(B\)
and scalar \(\kappa_{\varrho_\xi}=b\). The characters
are distinct for distinct \(x\)-orbits of \(\xi\).
The terms of \(R^0\) are the unipotent irreducibles
obtained by adding an \(s\)-rim hook to \((l)\),
each with a sign. Their ordinary coordinates
\[
                  (\kappa_\rho-b)/T_s=x^{c-j}
                         \qquad (j\in\{0\}\cup J)
\]
are distinct. In particular \(R^0\) is orthogonal
to all the \(\varrho_\xi\).
\end{lemma}
\begin{proof}
Use the preceding characteristic map and the notation
\(h_l\) for the trivial character in rank \(l\).
The parameter of \(\xi\) has orbit length \(s\), so
the first power sum in that alphabet gives an irreducible
up to sign, and the row on the separate trivial datum
preserves this property. The signed degree before
multiplication by \(\eta\) is
\(\prod_{j\in J}(x^j-1)=\eta B\), by the cycle
degree and the Gaussian factor. The scalars in the
kernel act trivially. No nonidentity determinant twist
preserves or relates these data, since the twist on
the long cycle has order dividing \(q+1\) and the
parameters have orders supported on \(R\). The
unipotent data are likewise disjoint from their
nontrivial twists. Thus irreducibility, distinctness
and the orthogonality persist on restriction.

On elements of order prime to \(R\) the two products
before sign correction agree by the Deligne--Lusztig
formula and transitivity. On the other classes write
an element as \(w z\) with \(1\ne w\in \mathcal P\) and
\(z\in T\) of order prime to \(R\), up to conjugacy.
Indeed the part at the primes of \(R\) has just one
nontrivial cycle, since its nontrivial eigenvalues
have orbit length \(s\) and \(n<2s\). On that block
the parameter is regular. The Hall product has only
one distribution of primary data between the two
ranks, with coefficient one. Thus the difference is
\[
                       s-\sum_{j=0}^{s-1}\xi(w)^{x^j}.
\]
This is the induction difference since transfer of
\(w\) into \(T\) preserves its centralizer and hence
acts on \(\mathcal P\) by the indicated normalizer.

Finally apply Murnaghan--Nakayama to the power sum
on the trivial datum, followed by the sign convention
of Lemma~\ref{U:lem:sylowUnitaryContent}. The rim hook
at index \(j\) adds contents \(l-j,\ldots,l-j+s-1\),
as in \Aref{Proposition 14.3}.
The coordinate formulas follow from
\eqref{U:eq:sylowUnitaryContent}, since the row \((l)\)
contributes \(T_l\) and the nontrivial long datum
contributes zero.
\end{proof}
\section{Lifting and the signs of the unitary coordinates}\label{U:sec:sylowUnitaryPrime}
\begin{lemma}\label{U:lem:dual}
Allow any odd \(s\ge3\). If
\(R>n^2\), or \(H=1,\ R>2n\), then every
nonunit constant degree is divisible by \(p\).
The same holds when \(q=2,\ H=1,\ R>3n/2\).
\end{lemma}
\begin{proof}
Suppose \(p\nmid d_i\). Use \eqref{U:eq:cong} and the
orbit test \cref{S:thm:syloworbit}. We recall the test.
For a Weyl orbit of \(a'\) weights on the dual torus,
the degree-weighted mean over \(\chi_i\) of
\(a'\) minus the orbit sum on the ordinary dual
semisimple parameter, divided by \(R\), is an algebraic
integer. In the first case use the roots of the projective
dual group. For a lift of the parameter with eigenvalues
\(z_1,\ldots,z_n\) read as roots of unity the difference is
\(n^2-|\sum z_j|^2\). Every conjugate is in \([0,n^2]\),
so the norm forces zero. The parameter is trivial at
every constituent. For \(H=1\) use the adjoint unitary
group, whose finite group is then \(G\), with dual
special group. Take its \(n\) natural weights. By the
same theorem, when \(R>n\) the order of the eigenvalues
together is at most \(R/(R-n)\). This is less than two
if \(R>2n\), and less than three in the last case, where
the order is odd. Thus all constituents are unipotent.
None is trivial by canonical separation, contradicting
\cref{S:lem:unipotent}.
\end{proof}

Keep the notation of Section~\ref{U:sec:sylowUnitaryData},
with \(s\ge5\) an odd prime, \(0\le l<s\), and put
\[
           h=\gcd(s,q+1),\qquad R=T_s/h,\qquad
           a=h C_0,\qquad X=X_u .
\]
This formula for \(R\) follows by the lifting formula at
\(s\), and \(R\ge2s+1\). Every prime of \(R\) is greater
than \(s\). Assume for the next lemma that
\begin{equation}\label{U:eq:sylowUnitarySize}
       R>n^2\qquad\text{or}\qquad
                 H=1\ \text{ and }\ R>2n .
\end{equation}

\begin{lemma}\label{U:lem:sylowUnitaryPrime}
There are individual lifts \(Y_{\ell,\alpha}\) of
the characters of Lemma~\ref{U:lem:sylowUnitaryOrd}
with parameter of nontrivial \(\ell\)-power order,
for \(\ell\) the largest prime divisor of \(R\). These lifts have twist one. The corresponding columns have
the form
\[
    V^\ell_\alpha=\sum_{i\in I} c_i e_i-\eta e_{Y_{\ell,\alpha}},
    \qquad c_0=1,\quad \sum_{i\in I} c_i^2=s,\quad
             d_i\equiv c_i\bmod R,\qquad d_i\mid c_i d .
\]
At the constant positions and the varying lift, indexed
by \(*\), write
\[
    y_i=(\lambda_i(X)-b)/R,\qquad
    W_i=c_i d_i\quad (i\in I),\qquad W_*=-\eta B .
\]
The coordinates are integers with \(y_0=a,\ y_*=0\)
and
\begin{equation}\label{U:eq:sylowUnitaryScale}
  |y_i|\le \beta a\quad(i\ne0),\qquad
  \beta=\frac1q+\frac{\max(q,3)}{q^s}\le \frac{19}{32}.
\end{equation}
For any integral polynomial \(P\) and any integral
fusion test \(Z\) one has
\begin{equation}\label{U:eq:sylowUnitaryInt}
        d\mid\sum_{i\in I\cup\{*\}}W_i P(y_i)\lambda_i(Z).
\end{equation}
\end{lemma}
\begin{proof}
Use \cref{U:lem:dual} and \eqref{U:eq:lift} with
\cref{U:lem:sylowUnitaryOrd}. Indeed \(k_\ell\ge2\),
and \(k_\ell\ge4\) if there is another prime, since
\(\ell\) is the largest and the prime divisors are
one modulo \(2s\). For \(l\le1\) the torus is cyclic.
If \(l\ge2\) then \(c\ge s+3\) and
\(Q_0/q^{s/2}\ge 2^{s(s+2)/2}>4s\), while
\(\ell\le R<q^s\). This verifies the required size
condition. The twists are one by the column construction
of \Aref{\S8}. Also every signed coordinate
\(f^\ell_{\alpha,t'}\) of \Aref{(8.1)} with \(t'\)
of order \(\ell\) and \(\alpha\ne0\bmod R_\ell\)
is a positive position of degree \(d\), by \Aref{(11.7)}
since the column degree is zero.

Integrality of \(y_i\) follows from
\eqref{U:eq:cong} and \(D_n-b=R a\), using
rationality of the transvection class. The varying
coordinate is zero by Lemma~\ref{U:lem:sylowUnitaryOrd}.
At the other nonunit positions we have
\[
        |y_i|/a\le
       \frac{\tau_{n-1}+1+\tau_l}{q^l T_s}
\]
by averaging \eqref{U:eq:sylowUnitaryBound}. For \(l=0\)
the right side is \((q^{s-1}+q)/(q^s+1)\).
For \(l\ge1\), multiply through by \(q+1\) in
numerator and denominator and use
\[
 \frac{q^{n-1}+1+(q+1)+q^l+1}{q^n+q^l}
 \le \frac1q+\frac{1-1/q+(q+3)/q^l}{q^s}
 \le \frac1q+\frac{3}{q^s}.
\]
This proves \eqref{U:eq:sylowUnitaryScale}.
Finally clear powers of \(R\) in the polynomial test
and apply \eqref{U:eq:moment}, using
\(\gcd(R,d)=1\).
\end{proof}

\subsection{Recovering the signs from one residue field}

\begin{lemma}\label{U:lem:sylowUnitarySigns}
In Lemma~\ref{U:lem:sylowUnitaryPrime} suppose
\begin{equation}\label{U:eq:sylowUnitaryZero}
       M_j:=\sum_{i\in I\cup\{*\}}W_i y_i^j=0
                                      \qquad(0\le j<s).
\end{equation}
Then \(|I|=s\), all \(c_i=\pm1\), and the coordinates
are pairwise distinct. If \(h=1\) or \(q\ge2s-1\),
then
\[
   \{y_i/h:i\in I\}=\{x^{c-j}:j\in\{0\}\cup J\}.
\]
The signed degrees at these coordinates coincide with
those of \(R^0\) in Lemma~\ref{U:lem:sylowUnitaryOrd}.
Irrespective of this extra size condition, if
\(\eta=-1\), both positive and negative coordinates
occur among the nonunit constant positions.
\end{lemma}
\begin{proof}
Only the unit attains \(a\), so the first assertions
follow by Vandermonde inversion and \(\sum c_i^2=s\).
Write \(Z_i=y_i/h\). The constant polynomial calculation
of \Aref{Lemma 16.1} gives
\begin{equation}\label{U:eq:sylowUnitaryProd}
  N_0=\frac{M_s}{h^s d}
    =\frac{C_0\prod_{i\in I\setminus\{0\}}(C_0-Z_i)}{d}
    =\frac{\eta C_0\prod_{i\in I\setminus\{0\}} Z_i}{Q_0}>0 .
\end{equation}
For \(\eta=-1\) the last product over the \(s-1\)
nonunit constants is negative. This proves the
assertion about both signs.

Assume now \(h=1\) or \(q\ge2s-1\). The denominator
of \(N_0\) divides \(h^{s-2}\). Indeed initially it
divides \(h^s\) by \eqref{U:eq:sylowUnitaryInt}. If
\(h=s\), then \(s\mid B\), so some nonunit constant
weight is prime to \(s\) by the degree equation. For
that index \(s\mid y_i\), since \(s\mid D_n,b\),
\(s\nmid R d_i\) and \(\chi_i(u)\in\ZZ\). Use the
last expression of \eqref{U:eq:sylowUnitaryProd} and
\(s\nmid Q_0\).

As \(W_i\equiv1\bmod R\) on \(I\), Newton's identities
and the root \(C_0\) give
\[
       \prod_{i\in I}(T-Z_i)\equiv T^s-C_0^s\pmod R .
\]
The indices in \(J\) represent the nonzero residues
modulo \(s\), and \(x\) has order \(s\) at every
prime of \(R\). Factoring \(T^s-1\) modulo \(R\) as
in \Aref{Lemma 16.2} gives
\(\eta B\equiv s\bmod R,\ Q_0\equiv\eta\bmod R\).
Differentiate the polynomial congruence at \(C_0\).
It follows that \(N_0\equiv1\bmod R\).

We have \(L>1-1/(q^2-1)\ge2/3\), by retaining
only even indices, and
\[
                   0<N_0\le L^{-1}(1+\beta)^{s-1}.
\]
If \(h=1\), this bound is less than \(R\), since
\((3/2)(51/32)^{s-1}<(2^s+1)/3\le T_s\) at \(s=5\)
and thereafter by growth. If \(h=s,\ q\ge2s-1\),
then \(q\ge9,\ \beta\le(1+q^{-3})/q\), so
\(N_0<2\), whereas
\(R/h^{s-2}>(q/s)^{s-1}/(1+1/q)>1\).
Thus \(N_0=1\) in both cases.

The two products now give
\[
        \prod_{i\ne0} Z_i=\eta Q_0/C_0,\qquad
        \prod_{i\ne0}(C_0-Z_i)=B Q_0/C_0 ,
\]
where both products run over the nonunit constant
positions. Write \(C_0=p^F\) and
\(Z_i=\delta_i p^{e_i} h^{b_i}\), with
\(\delta_i=\pm1,\ e_i\ge0,\ b_i\ge-1,\ \sum b_i=0\).
This follows from the first product, with \(b_i=0\)
if \(h=1\). Suppose some \(b_i\ne0\). Then \(h=s\)
and at least two exponents \(b_i\) are nonzero.
Each such factor \(C_0-Z_i\) has nonpositive valuation
at \(s\), whereas the product has valuation
\((s-1)v_s(q+1)\). Thus some \(b_i=0\) has
\(v_s(C_0-Z_i)>v_s(q+1)\).
Put \(e=F-e_i>0\), and \(b'=e\) if \(\delta_i=1\),
\(b'=2e\) otherwise. Then
\[
      v_s(p^{b'}-1)>v_s(p^{2f}-1)
\]
and hence \(s\mid b'/\gcd(b',2f)\) by lifting at the
order of \(p\) modulo \(s\). A primitive prime for
\(p^{b'}-1\) exists by \cite{Zsig}, since \(s\ge5\)
divides \(b'\). It is different from \(s\), divides
\(p^e-\delta_i\), and must divide \(B\) by the second
product. This would give \(b'\mid 2fj\) for some
\(j\in J\), impossible. Hence all \(b_i=0\).

Take a primitive prime \(\ell\) for \(p^{2sf}-1\),
again by \cite{Zsig}. At this prime \(-1=p^{sf}\)
and \(x=p^{(s+1)f}\) has order \(s\). Thus
\(\ell\mid R\). Every \(Z_i\) reduces to a power
of \(x\) by the polynomial congruence. As \(p\)
has order \(2sf\), we have \(e_i=f t_i\) and
\(t_i+1_{\delta_i=-1}\) even. This determines the
sign as well as the base, giving \(Z_i=x^{t_i}\).
Here \(0\le t_i<c\) and the exponents are distinct.
Dividing the two products yields
\[
       \prod_{i\ne0}(x^{c-t_i}-1)
                      =\prod_{j\in J}(x^j-1).
\]
After cancelling common exponents, any smallest
remaining exponent \(b'\) gives a nonzero difference
modulo \(q^{b'+1}\), since it occurs just once.
This proves the asserted set of coordinates.

Finally the signed degrees are unique by the vanishing
moments and the unit weight. The ordinary row
\(R^0-\eta\varrho_\xi\) satisfies the same equations.
Indeed fewer than \(s\) transvections fix a subspace
of codimension less than \(s\), whereas every lift
of a class in the support of the induction difference
has a nontrivial long block with no scalar eigenvalue.
Thus the coefficient sum against each power of the
ordinary class sum through exponent \(s-1\) vanishes.
Use the coordinates of Lemma~\ref{U:lem:sylowUnitaryOrd}
to conclude.
\end{proof}

\subsection{Prime long cycles}

\begin{theorem}\label{U:thm:sylowUnitaryPrime}
Let \(G={}^2A_{n-1}(q)\) be simple, where \(n=s+l\),
\(s\ge5\) is an odd prime and \(l\in\{0,1\}\).
Assume \eqref{U:eq:sylowUnitarySize} and
\[
                    l=1\qquad\text{or}\qquad s\ne q+1 .
\]
Then \(G\) has tensor recognition.
In particular the result holds
for every \(q\ge3\) subject to the displayed condition,
and for \(q=2\) if \(s\ge7\) or \(l=0\).
\end{theorem}
\begin{proof}
The torus is cyclic and
\(D_n=T_s(C_0-1)\). Use \cref{U:lem:sylowUnitaryPrime}.
In this proof the size assumption is needed only for
\eqref{U:eq:lift}. By \eqref{U:eq:bound}, every constituent
of \(X^j\) through \(j=s-1\) has zero eigenvalue on a
fixed column \(V^\ell_\alpha\) with \(\alpha\) of additive
order \(\ell\), provided
\[
             (s+1/2)\frac{a^{s-1}}d
                =(s+1/2)\frac{(h/q)^{s-1}}{q^{2l}L}<1.
\]
For \(h=1\) use \(L>2/3\) and
\((s+1/2)/2^{s-1}<2/3\) for \(s\ge5\).
For \(h=s,\ q\ge2s-1\), use
\((s+1/2)(5/9)^{s-1}<2/3\).
Otherwise \(l=1,\ q=s-1\). The required inequality follows from
\[
    (s+1/2)\left(1+\frac1{s-1}\right)^{s-1}
                         <(s-1)^2(1-1/15).
\]
Indeed use \((5/4)^4\) at five and \(\exp(1)\)
for the power at \(s\ge7\).

Thus \eqref{U:eq:sylowUnitaryZero} holds for this column, and both signs occur off the unit by
Lemma~\ref{U:lem:sylowUnitarySigns}. Indeed the listed
powers of \(x\) include both signs there, and in
the remaining case \(l=1,\ q=s-1\) the even prime
power \(q\ge4\) gives \(s\equiv1\bmod4\) and
\(\eta=-1\). Apply \cref{S:prop:separation} to the transvection class.
We recall why this gives the contradiction. The mixed moments
of the centered scalars and their variances from \eqref{U:eq:variance}
vanish through weight \(s-1\) with weights one and two,
by the constituent vanishing just proved. The dimension
inequality \(2(s-1)-\lceil(s-1)/2\rceil\ge s\)
makes variance a quadratic in the scalar. It is zero at
the unit and the varying lift, so both signs about the latter
force it to be zero everywhere. The ordinary class products
of length less than \(s\) miss the induction difference, by
the fixed-space argument in \cref{U:lem:sylowUnitarySigns}.
The proposition therefore lifts every term of \(R^0\)
individually. One of these terms is Steinberg, from the full
column partition, contradicting simplicity.

For the stated size ranges, if \(q\ge3,\ h=1\) use
\((3^s+1)/4>(s+1)^2\). If \(h=s\) use
\((s-1)^s/s^2>(s+1)^2\). These inequalities hold at
five and increase relative to the right side.
For \(q=2\), when \(H=1\) we have \(R>2n\) since
\(2^s+1>6(s+1)\) for \(s\ge7\), and \(2^s+1>6s\)
for \(s\ge5\). When \(H>1,\ s\ge7\), the integer
\(n\) is divisible by three. Thus \(s\equiv2\bmod3\)
and \(s\ge11\), giving \((2^s+1)/3>(s+1)^2\).
\end{proof}
\section{Shorter unitary cycles and the complementary space}
\label{U:sec:sylowUnitaryCancel}

Use Lemma~\ref{U:lem:sylowUnitaryPrime}, including its
size condition, with
\[
          n\ge9,\qquad s\ge5,\qquad 3\le l<s,\qquad
          s\ne q+1 .
\]
Thus \(h=1\) or \(q\ge2s-1\). In this section an
element \(t'\) of order \(\ell\) is taken on the long
block of length \(s\), and a transvection \(u\) may
be placed on the complementary \(l\)-space. We first
determine the canonical value needed for the latter
placement. Take \(\ell\) to be the largest auxiliary prime,
as in \cref{U:lem:sylowUnitaryPrime}.

\begin{lemma}\label{U:lem:sylowUnitaryPlane}
Let \(n\ge9\), \(s>n/2\) odd and \(l=n-s\ge2\).
At a nonidentity \(t'\in\mathcal P\) on the \(s\)-block,
\[
       \lambda_{X_{t'}}(X)=\chi_X(t')=D_l
                       =T_l(x^{l-1}-1).
\]
\end{lemma}
\begin{proof}
We give the unitary replacement for \Aref{Theorem 18.1}.
For \(G_i=\GU_i(q)\) put \(J_i^n(W)=W\star h_{n-i}\)
with the product of \cref{U:sec:sylowUnitaryData}. Inflate
\(\chi_X\) to \(\SU_n(q)\). Every constituent has level at
most two in the sense of \cite{GLT}, the least tensor power
of the reducible Weil character containing it on the special
group. In fact \cite[Theorem 1.2]{GLT} gives lower bounds
\(q^{3(n-3)}/(2(q+1))\) at levels from three to \(n/2\),
and \(2q^{n^2/4-3}/3\) above. We have \(D_n<q^{2n-2}\)
by its formula. The second bound exceeds this power already
at \(n=9\), and the first does so for \(n\ge10\) since
\(q^{n-7}>2(q+1)\). For \(n=9\) use
\(D_n<q^{2n-2}q/(q+1)\), since
\((1+q^{-n})(1-q^{1-n})<1\), and \(q^{n-7}\ge2q\).

By \cite[Theorem 4.7(i) and Corollary 9.3(ii)]{GLT} each such
level \(i\) constituent comes from a full-group character
with first row of length \(n-i\) on the trivial datum.
Deleting that row gives the input to \(J_i^n\) producing
that term up to sign with multiplicity one, plus lower
levels. Indeed by Pieri a horizontal strip of length
\(n-i\) requires that many columns. With exactly that
number every column gains one box, recovering the original
diagram. Thus there are virtual characters \(W,W'\)
and \(a'\in\ZZ\) with
\[
    \chi_X=\left(J_2^n(W)+J_1^n(W')+a'h_n\right)|_{\SU_n(q)} .
\]
We only need \(W(1)\).

For \(j=n,n-1\) take a prime of order \(j\) on \(x=-q\).
By \cite{Zsig}, use a primitive prime for \(q\) at exponent
\(2j\) for \(j\) odd, \(j\) for \(4\mid j\), and
\(j/2\) for \(j\equiv2\bmod4\). The exceptional exponent
six at base two cannot occur here. The torus of this cycle
length, with a spare line if \(j=n-1\), is cyclic after
the determinant condition and quotient. The corresponding
Sylow subgroup \(P'\) is in it, and every \(1\ne v\in P'\)
has precisely this torus as centralizer. Indeed the eigenvalues
form a single orbit of length \(j\) under \(x\)-th powering,
and the centralizer in the full isometry group on that
block is the cyclic torus of order \(|x^j-1|\) by the
unitary parametrization. The determinant and scalar
arguments of \cref{U:sec:sylowUnitaryData} apply unchanged.

The degree \(D_n\) contains the full order of \(P'\).
By \Aref{Lemma 3.1 and Theorem 6.1}, \(S e_X\) is its
complementary transform and misses the complementary block
of \(X_v\), whose canonical labels are exactly those of
elements of this torus with the indicated primary part,
up to conjugacy. Thus \(\chi_X\) vanishes on these elements.
For \(j=n\) the Hall product cannot distribute the single
primary orbit into the two smaller inputs. Hence \(a'=0\).
For \(j=n-1\) only the extra line can go to a smaller input.
Its eigenvalue can be prescribed arbitrarily by the surjective
determinant of the cycle torus, which kills \(P'\).
Thus \(W'=0\).

The degree factor in \(J_2^a\) for \(a\ge2\) is the Gaussian
polynomial at \(x\), namely \(D_a/(q^2-1)\) by the Hall
formula. This gives \(W(1)=q^2-1\). At \(t'\) the long
primary orbit is again excluded from the rank two input,
leaving just the same degree factor with \(a=l\).
This proves the evaluation.
\end{proof}

\begin{lemma}\label{U:lem:sylowUnitaryError}
Write \(C=\sum_{i\in I}c_i e_i\). Take the varying
position \(*=Y_{\ell,\alpha}\) and put
\[
   z=(D_l-b)/R=h x^{l-1}(x+1-x^l),\qquad
   \Delta=\frac{D_n}{R d}
              \big((F C)(u)-\eta\chi_*(u)\big),\qquad z'=z-\Delta .
\]
Then
\begin{equation}\label{U:eq:sylowUnitaryError}
 q^{l-1} D_l\mid\Delta,\qquad
 M_j+d\big((z')^j-z^j\big)=0\quad(0\le j<s).
\end{equation}
For every \(j\ge0\) the absolute value of the
expression on the right in the second assertion,
before setting it to zero, is at most \(4s a^j\).
\end{lemma}
\begin{proof}
Integrality of \(\Delta\) follows from
\(d\Delta=M_1\) and \eqref{U:eq:sylowUnitaryInt}.
It is independent of the charge since
\(\chi_*(u)=Bb/D_n\). For a charge \(\alpha\)
prime to \(\ell\), the active simple
\(J_\alpha=f^\ell_{\alpha,t'}\) has degree \(d\)
and
\[
 \lambda_{J_\alpha}(X)=D_l-R\Delta
       =-D_l\sum_{[w]\ne[1]}\chi_{J_\alpha}(wu),
\]
where \([w]\) runs through nonidentity normalizer
orbits in \(P_\ell\). For clarity, \(M_j=\sum_i W_i y_i^j\)
as in \eqref{U:eq:sylowUnitaryZero}, with no assumption on
vanishing here. The first equality uses
\Aref{(11.6)} and
Lemma~\ref{U:lem:sylowUnitaryPlane}. For the second
use the vanishing section sum of
the proof of \Aref{Theorem 19.3}. Indeed the
centralizer of \(u\) contains this Sylow subgroup
and realizes its normalizer action by correcting
the determinant on the long block. The classes
of \(wu\) have size \(d D_l\), as the torus factor
permits arbitrary determinant on the complementary
unitary group.

As in \Aref{(19.11)} we have
\[
             \chi_{J_\alpha}(w)=
               \sum_{\gamma\in\Gamma_\ell}
                   \xi_\ell(w)^{\alpha\gamma}\qquad(w\ne1).
\]
The proof there uses only the digit formula, the
charge-independent difference in \Aref{(11.6)}
after subtracting the indicated orbit sum, and
disjointness of two charge orbits modulo \(\ell\).
Here the difference is independent by
Lemma~\ref{U:lem:sylowUnitaryOrd}, since the sign
\(\eta\) occurs twice. In the restriction of
\(\chi_{J_\alpha}\) to the commuting long block and
special unitary complement, split into eigenspaces
of \(w\). Each eigenspace gives an ordinary character
on the complement. The second assertion of
Lemma~\ref{U:lem:sylowUnitaryContent} applies there
also on restriction. To see the divisibility without
dividing by a splitting number, use the preimage of
\(T\), which maps onto \(G_l\) with central kernel
the norm-one part of the long torus. On each
irreducible summand of the preimage, extend its
kernel character to the full cyclic torus and twist
it off. The remaining representation factors through
\(G_l\), and the twist is trivial on \(u\). It follows
that
\[
                  \chi_{J_\alpha}(wu)\equiv
                    \chi_{J_\alpha}(w)\pmod{q^{l-1}}.
\]
Summing the right side over all nonidentity orbit
representatives gives \(-1\). The
section identity gives \(D_l q^{l-1}\mid R\Delta\).
Since the left side is prime to \(R\), this proves
the divisibility.

Now take \(\alpha\) of additive order \(\ell\).
Write \(f=f^\ell_{\alpha,t'}\), still of degree \(d\)
with \(\lambda_f(X)=D_l-R\Delta\), whether active
or inactive. Use the same
\[
                 \mathcal E=V^\ell_\alpha+f-e_{X_{t'}}
\]
as in \Aref{(11.8)}. Its eigenvalues
are bounded in absolute value by \(4s\), by the
same digit proof for an odd normalizer quotient.
By symmetry, evaluating against
\(((X-b\mathbf1)/R)^j\) gives
\begin{equation}\label{U:eq:sylowUnitaryR}
       |M_j+d((z')^j-z^j)|\le4s a^j
\end{equation}
because \(b\le0\) and \(D_n-b=R a\).
The left side is a multiple of \(d\). For \(j<s\)
the ratio of the bound to \(d\) is at most
\[
           6s(h/q)^{s-1}/q^{2l}<1,
\]
using \(h/q\le5/9,\ q\ge2,\ l\ge3\).
\end{proof}

\begin{theorem}\label{U:thm:sylowUnitaryCancel}
Under the hypotheses of this section \(\Delta=0\).
Consequently every signed degree and every transvection
coordinate is the one specified in
Lemma~\ref{U:lem:sylowUnitarySigns}.
\end{theorem}
\begin{proof}
The \(s+1\) coordinates are distinct, with all
\(c_i=\pm1\). Indeed take the polynomial with simple
roots at all distinct coordinates except \(a\).
Its value at \(a\) is positive and divisible by \(d\)
by \eqref{U:eq:sylowUnitaryInt}. If there are at most
\(s-1\) roots then the ratio to \(d\) is at most
\[
       \frac{((1+\beta)h/q)^{s-1}}{q^{2l} L}<1
\]
by \eqref{U:eq:sylowUnitaryScale}, since \(\beta<3/5\).
Use \(\sum c_i^2=s\) for the conclusion. As in the
proof of \Aref{Lemma 20.1}, we have
\(d_i\le d/s\) since \(d/(c_i d_i)\equiv s\bmod R\)
is integral.

Assume \(D'=|\Delta|>0\). The points \(z,z'\)
satisfy \(|z|,|z'|\le\beta a\). For \(z\) this
follows from its formula, and for \(z'\) use the
active simple of the preceding proof, which has
no trivial constituent after forgetting.
For \(w=z,z'\) put
\(P_w=\prod_{i\in I\setminus\{0\}}\max(1,|w-y_i|)\).
We claim
\begin{equation}\label{U:eq:sylowUnitaryCost}
       \frac{|w\Delta|P_w}{a h^s}
                           <2(8/5)^s+6s^2.
\end{equation}
Use the polynomial
\(P(T)=T(T-w')\prod_{i\ne0,\,y_i\ne w}(T-y_i)\)
on the constant positions, where \(w'\) is the other
extra point. We may take \(w\ne0\). Evaluate with the
weights of \eqref{U:eq:sylowUnitaryR}, including the extra
weights \(d,-d\) at \(z',z\). Only \(w,a\) contribute.
The net weight at \(w\) has absolute value at least
\(d(1-1/s)\), and \(|P(w)|=|w\Delta|P_w\).
At \(a\) the product is bounded by
\(a^{s+1}(1+\beta)^s\), including any coincidence.
Only the two highest possible powers \(s+1,s\)
need be estimated by \eqref{U:eq:sylowUnitaryR}, giving
at most \(4s a^{s+1}(1+s\beta)\). Thus the ratio in
\eqref{U:eq:sylowUnitaryCost} is at most
\[
        \frac{s}{(s-1)L}
             \big((1+\beta)^s+4s(1+s\beta)\big).
\]
This is smaller than the asserted bound by \(s\ge5\),
\(\beta\le19/32,\ L>2/3\).

We now use both points. We have
\[
      D'\ge q^{l-1}D_l\ge q^{3l-3}/2,\qquad
      \tfrac78 h q^{2l-1}\le z\le\tfrac98 h q^{2l-1},
                    \qquad z\le 4D'/5 .
\]
For the first estimate use the formula for \(D_l\),
retaining the factor \(1-q^{1-l}\) for odd \(l\)
or \(1-q^{-l}\) for even \(l\), then dividing by
\(1+1/q\). For the second use \((q-1)/q^l\le1/8\).
The last follows for \(l\ge4\) since
\(9h/(4q^{l-2})\le4/5\). For \(l=3\) use
\[
       \frac{z}{q^{l-1}D_l}
       =\frac{h(q^3-q+1)}{(q^3+1)(q-1)}\le4/5 ,
\]
using \(h=1\) or \(q\ge2s-1,\ h=s\).
Consequently \(|z'|\ge D'/5\).
The integral distances give \(P_zP_{z'}\ge(D'-1)^{s-1}\)
as in \Aref{Theorem 20.2}. Since \(D'\ge32\),
multiplying the two left sides of \eqref{U:eq:sylowUnitaryCost}
gives a lower bound
\[
 \frac{7}{40\cdot 2^{s+2}}
       \left(\frac{31}{32}\right)^{s-1}
       \frac{q^{(3l-5)s+4l-5}}{h^{2s+1}}
       \ \ge\ \frac{7\cdot2^{3s+5}}{40}
                  \left(\frac{31}{32}\right)^{s-1}.
\]
Indeed \(q^{4s+7}/h^{2s+1}\ge 2^{4s+7}\), using
\(q\ge9\) when \(h>1\). This exceeds
\(\big(2(8/5)^s+6s^2\big)^2\) at \(s=5\) and
thereafter by growth. The contradiction proves
\(\Delta=0\). Now apply Lemma~\ref{U:lem:sylowUnitarySigns}.
\end{proof}
\section{A mixed moment identity for shorter unitary cycles}
\label{U:sec:sylowUnitaryVariance}

Keep the hypotheses of Section~\ref{U:sec:sylowUnitaryCancel}.
The size condition in the next theorem is independent of
the number of prime divisors of the auxiliary order.
It allows the long cycle and its complement to have
comparable dimensions.

\begin{theorem}\label{U:thm:sylowUnitaryVariance}
If
\begin{equation}\label{U:eq:sylowUnitaryMixedSize}
                  12s h^{s-4}<q^{4l},
\end{equation}
in particular if \(s\le4l\), every constant position
for the shorter cycle forgets to the corresponding
single unipotent irreducible of
Lemma~\ref{U:lem:sylowUnitaryOrd}. These lifts have
twist one. Thus \(F C=R^0\) and
\(F V^\ell_\alpha=\operatorname{Ind}_T^G(1-\xi_\ell^\alpha)\)
for the chosen prime and every nonzero charge.
\end{theorem}
\begin{proof}
For the sufficient condition \(s\le4l\), if \(h=1\)
use \(12s\le48l<2^{4l}\) for \(l\ge3\), and
if \(h=s\) use \(12s<q^4\) since \(q\ge2s-1\).

Index the constant positions by \(0,\ldots,s-1\)
in order of decreasing absolute coordinate, using
Theorem~\ref{U:thm:sylowUnitaryCancel}. Thus
\[
       Z_i=y_i/h=x^{c-j_i},\qquad
       0=j_0<j_1<\cdots<j_{s-1},\qquad
       \{j_i:i>0\}=J .
\]
The varying lift is indexed by \(*\), with
\(y_*=Z_*=0\). The constant polynomial calculation
of \eqref{U:eq:sylowUnitaryProd} gives
\[
       W_i\prod_{k\ne i}(Z_i-Z_k)=d
                         \qquad(i=0,\ldots,s-1,*).
\]
All products here include the varying position
unless otherwise specified.

\medskip\noindent\textit{Two small degrees.}
The first nonunit position forgets to its single
ordinary unipotent character. For \(s\ge7\) the same
holds at the first nonunit position of positive
signed weight, whose index \(m\) is either two or
three. Here are the degree and sign checks. For
\(i\in I\), comparison with the derivative at zero
gives
\[
 d_i=\frac{B q^{-u_i}}{L_i},\qquad
    u_i=\sum_{k\in I,\ k>i}(j_k-j_i),\qquad
    L_i=\prod_{k\in I,\ k\ne i}(1-x^{-|j_i-j_k|}).
\]
Each absolute difference occurs at most twice.
Keeping even factors for a lower bound and odd
factors for an upper bound gives
\[
          4/9<L_i<(3/2)^2\exp(1/3),
\]
since \(\sum_{j\ge3,\ j\ {\rm odd}}2^{-j}=1/6\).
The ratio of the bounds is less than eight.
For \(i=1\), and for \(i=2,3\) when \(s\ge7\),
\(u_i\ge6\) and \(u_i-u_{i+1}\ge s-1-i\ge3\).
Hence each such degree is less than \(B\) and
less than every subsequent constant degree, using
monotonicity of \(u_i\). The sign of \(W_i\) is
\[
                    (-1)^{i+(s-i)j_i+\sum_{k<i} j_k},
\]
by comparing the signs of the differences.
Thus \(W_1<0\) and the signs of \(W_2,W_3\) are
opposite. In the pairing of
\cref{S:prop:common} a term with the
appropriate sign must occur. The varying irreducible
is too large and the trivial character is absent.
The least available degree with that sign already
exhausts the position. This proves the assertions.

\medskip\noindent\textit{Cancellation at the extra point.}
Use \(B_2=J(K^2)-X^2\) in \eqref{U:eq:variance}
for the transvection class sum \(K\). Write
\(\delta_i=\lambda_i(B_2)\). These variances are
nonnegative rational integers and vanish at
\(0,*,1\) and also at \(m\) if \(s\ge7\).
Retain \(\mathcal E=V^\ell_\alpha+f-e_{X_{t'}}\) from
\eqref{U:eq:sylowUnitaryR}, with the charge of additive
order \(\ell\). The two extra positions now have
the \emph{same} coordinate \(z\) since \(\Delta=0\).
For all integers \(j\ge0\),
\[
 \left|\sum_i W_i \delta_i y_i^j+
 d\big(\lambda_f(B_2)-\lambda_{X_{t'}}(B_2)\big) z^j\right|
                          \le 8s D_n^2 a^j .
\]
This is the estimate of \eqref{U:eq:sylowUnitaryR} with
the extra test \(B_2\), whose two positive parts
before subtraction both have degree \(D_n^2\).
By \eqref{U:eq:sylowUnitaryInt} the expression on the
left is divisible by \(d\). Since \(D_n\le T_s C_0\),
at \(j=s-4\) the ratio of the upper bound to \(d\)
is at most
\[
       \frac{8s T_s^2 h^{s-4}}{L C_0^2}
                              < 12s h^{s-4}/q^{4l}<1 .
\]
Thus we have vanishing through \(M=s-4\). If \(s=5\)
then \(l=4\) and \eqref{U:eq:sylowUnitarySize} forces
\(q\ge3\). We get vanishing through \(M=s-3\)
since the analogous ratio is at most
\(60 h^2/q^4<1\), using \(q\ge9\) when \(h=5\).

Subtract \(z\) times each moment from the next.
This eliminates the unknown difference of the two
extra variances and gives
\[
            \sum_i W_i \delta_i(y_i-z)y_i^j=0
                              \qquad(0\le j<M).
\]
Consequently \(\delta_i(y_i-z)\) is the evaluation of
a polynomial of degree at most \(s-M\) in \(y_i\).
Indeed evaluations through this degree satisfy the
display by \eqref{U:eq:sylowUnitaryZero}, and have the
required dimension \(s+1-M\) by Vandermonde inversion.

\medskip\noindent\textit{Opposite signs at the last two points.}
For \(s\ge7\) this polynomial is a multiple of
\[
             T(T-a)(T-y_1)(T-y_m),
\]
and for \(s=5\) it is a multiple of the same product
with the last factor omitted. The last two positions
\(s-2,s-1\) have indices \(j=n-1,n\), both greater
than \(s\). Their coordinates have opposite signs,
with absolute values strictly smaller than those of
every nonzero root displayed. They also have absolute
values less than \(z\), since
\[
          h q^{2l-2}< z < h q^{2l}
\]
by the formula in Lemma~\ref{U:lem:sylowUnitaryError}.
Therefore the polynomial would give opposite signs
of the variances at these positions unless identically
zero. No coordinate is \(z\), since the index \(s\)
is absent. This proves that every variance vanishes.
The ordinary pairing now forces the unipotent
irreducible of the matching coordinate into each row,
and it already has the full degree of the row. The
twists are one by the principal local array. This
proves both identities for the chosen prime.
\end{proof}

\subsection{A complement of dimension two}
We first include a variant for a complement of dimension
two. It will allow freedom in choosing a prime near the
upper end of an interval.

\begin{lemma}\label{U:lem:sylowUnitaryTwo}
The conclusion of Theorem~\ref{U:thm:sylowUnitaryVariance}
also holds for \(l=2,\ s\ge7,\ h=1,\ q\ge4\) under
\eqref{U:eq:sylowUnitarySize} and
\eqref{U:eq:sylowUnitaryMixedSize}.
\end{lemma}
\begin{proof}
Lemma~\ref{U:lem:sylowUnitaryError} holds with the same
proof. In the section calculation all transvections on
the complement are conjugate under the full \(G_2\).
The determinant correction takes place on the long
block. For the divisibility in that proof use the
preimage with its projection onto \(G_2\), as there,
so no assertion about conjugacy in the special group
of degree two is needed. The ratio estimate
\(6s(h/q)^{s-1}/q^{2l}<1\) still holds. The proof
of Theorem~\ref{U:thm:sylowUnitaryCancel} through
\eqref{U:eq:sylowUnitaryCost} likewise applies.

Suppose \(\Delta\ne0\). We have
\[
     z=q(q^2+q-1),\quad D'=|\Delta|\ge q(q^2-1),
                \quad a=C_0=q^{s+3}.
\]
As in \Aref{(20.2)}, put
\(m_0=a\prod_{i\in I\setminus\{0\}}(a-y_i)/d\).
This is a positive integer and
\(m_0\le(1+\beta)^{s-1}/L<a/2\).
Indeed multiplying \(\sum_i W_i/(T-y_i)\) by
\(\prod_i(T-y_i)/d\), now including \(*\), gives
a polynomial with integer coefficients by expansion
at infinity and \eqref{U:eq:sylowUnitaryInt}. Its value
at \(a\) is \(m_0\), so its value at zero has absolute
value at least \(m_0\). Consequently
\[
                    \prod_{i\in I\setminus\{0\}}|y_i|
                                  \ge Q_0/a .
\]
Some \(|y_i|\) in this product exceeds \(2z\), since
\(Q_0/a>(2z)^{s-1}\) by
\(q^{s(s-5)/2}>(5/2)^{s-1}\).
Use \(|z-y_i|\ge|y_i|/2\) there, and on every other
factor \(\max(1,|z-y_i|)\ge|y_i|/(1+z)\).
Thus
\[
    \frac{|z\Delta|P_z}{a}\ge
            \frac{z D' Q_0}{2a^2(1+z)^{s-2}}
          >\frac{15}{32}
                \frac{4^{(s^2-7s+12)/2}}{(5/4)^{s-2}}.
\]
The last bound exceeds \(2(8/5)^s+6s^2\) at \(s=7\)
and thereafter by growth. This contradicts
\eqref{U:eq:sylowUnitaryCost}. Hence \(\Delta=0\).
The proof of Theorem~\ref{U:thm:sylowUnitaryVariance}
for \(s\ge7\) uses only the last two indices above
\(s\), and \(q^2<z<q^4\) supplies its sign test.
\end{proof}
\section{Transfer to an odd long cycle}\label{U:sec:sylowUnitaryTransfer}

Write \(n=r+\epsilon\), \(r\ge9\) odd, \(\epsilon=0,1\).
Use \eqref{U:eq:sylowUnitaryData} with \(s=r,\ l=\epsilon\),
without a primality condition on \(r\). In particular
\(R=\prod_{\ord_\ell(x)=r}(q^r+1)_\ell\) and \(T\) is cyclic.
Call a prime \(n/2<s\le n-2\) admissible if
\cref{U:thm:sylowUnitaryVariance} or \cref{U:lem:sylowUnitaryTwo}
applies with \(l=n-s\) and the auxiliary order at \(s\).

\begin{theorem}\label{U:thm:sylowUnitaryTransfer}
Suppose \(R>n^2\), or \(q=2,\ H=1,\ R>3n/2\).
Let \(2\le j\le K<r\) satisfy
\[
      2K-\lceil K/j\rceil\ge r,\qquad 2K\ge r+j-2,
                \qquad (r+1/2)(D_n/R)^K<d .
\]
If there are at least \(j-1\) admissible primes
then there is tensor recognition.
\end{theorem}
\begin{proof}
Every prime in \(R\) is one modulo \(2r\). Use
\cref{U:lem:dual} and \eqref{U:eq:lift} at the largest such
prime \(\ell\), with charge \(\alpha\) of additive order
\(\ell\). We obtain
\[
 Z=V^\ell_\alpha=\sum_{i\in I}c_i e_i-\eta e_{Y_*},
       \qquad \sum_{i\in I}c_i\chi_i=R^0,\qquad
                       \chi_{Y_*}=\varrho_{\ell,\alpha}.
\]
Set \(W_i=c_i d_i\), \(W_*=-\eta B\). Use \(X=X_u\)
and the variance test \(B_2\) in \eqref{U:eq:variance}
with the transvection class. Put
\[
       Z_i=(\lambda_i(X)-b)/T_r,\qquad
                       \delta_i=\lambda_i(B_2).
\]
Both coordinates are zero at the varying position, and
\(Z_0=q^c,\ \delta_0=0\).
If \(\delta_i=0,\ Z_i\ne0\), then \(Z_i=x^{c-j'}\)
for some \(j'\in\{0\}\cup J\). Indeed the pairing with
\(D_{\ell,\alpha}\) forces a term of \(R^0\) in this
position since all constituents have the same scalar,
different from \(b\). Use \cref{U:lem:sylowUnitaryOrd}.
These powers reduce to distinct \(r\)-th roots at \(\ell\),
since \(\{0\}\cup J\) is a complete residue system.
All \(Z_i\) are integral at \(\ell\) by \eqref{U:eq:cong}
and \((T_r)_\ell=R_\ell\).

For an admissible prime \(s\), put \(l=n-s\) and take
a shorter column \(Z'\) at its chosen prime \(\nu\).
The columns \(Z,Z'\) are orthogonal by the local argument
of \Aref{Lemma 22.4}. In fact the spectral support of \(Z\)
has degrees divisible by \(d\), thus by the full Sylow order
at \(\nu\), since the long torus has order prime to \(\nu\).
The local group at \(\nu\) therefore fixes \(S Z\) and
also \(Z\) by \Aref{Lemma 3.1}. The latter is orthogonal
to the canonical labels of the nonidentity \(\nu\)-elements,
whose local translates span a space containing \(Z'\).

The two ordinary rows share exactly two unipotent terms,
by the rim hook comparison of \Aref{Lemma 22.4}. The labels
are unchanged by the sign convention of
\cref{U:lem:sylowUnitaryContent}. They are the unit and
\[
          (l,1^s)\quad\text{if }\epsilon=0,\qquad
          (l,2,1^{s-2})\quad\text{if }\epsilon=1 .
\]
Every other shorter term has degree divisible by \(\ell\).
Indeed it vanishes at an element of order \(\ell\) on the
long torus. For the unipotents use the power sum expansion,
since at this regular element only cycle type
\((r,1^\epsilon)\) can contribute. For the varying term
no distribution of the long primary orbit between ranks
\(s,l\) is possible. Reduce at \(\ell\) to get the degree
claim. All labels in \(Z\) have degree prime to \(\ell\)
by the principal block result \Aref{Theorem 8.2}.
Every term of \(Z'\) is an individual lift and the unit
contributes one to the column pairing. The lift of the
common nontrivial partition must therefore belong to
\(Z\) and is constant there. It gives
\(Z_i=x^{c-s},\ \delta_i=0\).

Since \(D_n=T_r(q^c-1)\) and \(R\mid T_r\),
\eqref{U:eq:bound} applies through order \(K\). Every simple
constituent of \(X^a B_2^b\) with \(a+2b\le K\), after
expansion into positive and negative parts, occurs in
\(X^{a+2b}\), by \eqref{U:eq:variance} and the class product
property. Thus all moments \(\sum_i W_i Z_i^a\delta_i^b\)
through this weight vanish by \eqref{U:eq:moment}.
There is no nonempty proper zero subsum, since the constant
weights reduce to \(c_i^2\) of sum \(r<\ell\) and all
weights sum to zero. Each admissible prime gives a different
coordinate at zero variance in addition to the unit and star.

Apply \Aref{Lemma 22.3}. This lemma states that under the
two displayed dimension inequalities, the vanishing moments
and residue conditions just checked, \(j+1\) distinct
coordinates at zero variance force zero variance throughout.
Now each \(\chi_i\) on \(I\) has only one scalar. The \(r\)
terms of \(R^0\) have distinct scalars and must occur among
at most \(r\) positions. Thus each term has a unique position,
and no further constituent can cancel across two positions.
This gives the individual Steinberg lift, a contradiction.
\end{proof}
\section{A uniform range in twisted type \texorpdfstring{\(A\)}{A}}
\label{U:sec:sylowUnitaryArithmetic}

We verify the transfer hypotheses by choosing the
number of shorter cycles and the moment order together.
All arithmetic arguments concern inequalities and
prime divisors, independently of character tables.

\begin{lemma}\label{U:lem:sylowUnitaryPrimes}
Let \(n=r+\epsilon\ge9\), with \(r\) odd composite
and \(\epsilon\in\{0,1\}\). Assume \(n\ge10\) or \(q\ge3\).
Put \(\nu=\omega(r)\) and \(j=\max(2,\nu)\).
Then there are at least \(j-1\) admissible primes
in the sense of Theorem~\ref{U:thm:sylowUnitaryTransfer}.
The conclusion also holds with \(j=2\) when
\(n=r=q+1\ge9\) is prime.
\end{lemma}
\begin{proof}
We specify the arithmetic of the shorter orders first.
For a prime \(n/2<s\le n-3\), set \(l=n-s\) and
\(h=\gcd(s,q+1)\). For \(s\ge11\) the size test
\eqref{U:eq:sylowUnitarySize} is automatic, since
\[
         (2^s+1)/3>(2s-1)^2,\qquad
                  (s-1)^s/s^2>(2s-1)^2
\]
when \(h=1\) and \(h=s\), respectively.
The second bound uses \(q\ge s-1\).
For \(s\ge7,\ q\ge3\) use \((3^s+1)/4\) instead
of the first left side. Each comparison holds at
the lower endpoint and persists by growth.

If \(n=r=q+1\) is prime, \(q\) is a power of two
and \(n\ge17\), since the exponent giving a prime
of this form must be a power of two. Ramanujan's
bound \cite[Theorem 1]{Sondow} gives at least three
primes in \((n/2,n]\). Removing \(n,n-2\) leaves
a prime with \(h=1\), and
\(12s<q^{4l}\) follows from \(q=n-1\).

Suppose henceforth that \(r\) is composite, so neither
\(n\) nor \(n-1\) is prime. For \(9\le n<22\)
we need just one prime. The inequalities
\(n/2<s\le\min(n-3,4n/5)\) are covered by the
three overlapping or adjacent integer intervals
\[
           [9,10),\quad [10,14),\quad [14,22)
                  \qquad\text{using }s=5,7,11
                  \text{ respectively}.
\]
For \(s=7,\ q=2\), compositeness of \(r\) in its
interval gives \(3\nmid n\) and \(43>2n\).
For \(s=5\) the size hypothesis here gives \(q\ge3\).
If \(q=3\) then \(H=1\) and \(T_s>2n\), and if
\(q\ge5\) then \(T_s/h>n^2\), using \(q\ge9\)
when \(h=5\). The only possibility \(s=q+1\) in
these three choices has \(s=5\), as neither six nor
ten is a prime power. In this event use the next
prime \(7\) and Lemma~\ref{U:lem:sylowUnitaryTwo}, since
\(h=1,\ (q^7+1)/(q+1)>n^2,\ 84<q^8\).
This proves the small interval assertion.

Let \(n\ge22\) and let \(t\) count the primes in
\((n/2,n]\) dividing \(q+1\). We bound the number
of primes lost from this interval by
\begin{equation}\label{U:eq:sylowUnitaryLost}
                       1+\sqrt{n/6}.
\end{equation}
We allow a loss of one for \(n-2\). If \(t=0\),
the only other failures require
\(l\le\log(12n)/(4\log 2)\) by
\eqref{U:eq:sylowUnitaryMixedSize}. All such \(l\)
are at least three and have the same parity, so their
number is at most
\(\log(12n)/(8\log2)<\sqrt{n/6}\).
If \(t>0\), then
\[
             q\ge ((n-1)/2)^t\ge n^{3t/4}.
\]
Indeed the product of the \(t\) primes divides \(q+1\).
Thus primes with \(h=1\) all pass the mixed moment
test. If \(t=1\), at most one more prime is lost.
If \(t\ge2\), the exception \(q+1=s\) is impossible,
and a failure requires
\[
          n^{3tl}\le q^{4l}\le 12s^{s-3}<n^n .
\]
Hence \(l<n/(3t)\). The number of failures other
than \(n-2\) is at most
\(\min(t,n/(6t))\le\sqrt{n/6}\), by parity again.
This proves \eqref{U:eq:sylowUnitaryLost}.

For \(22\le n<29\) at most two primes in total
are lost, since for \(t\ge2\) we have \(l<n/6<5\)
for an additional failure. Ramanujan's bounds
\(3,4,5\) at \(17,29,41\), respectively, give a
remaining prime through \(n<96\), as needed because
three distinct odd factors require \(r\ge105\).
For \(n\ge96\) use
\(k'=\lceil5\sqrt n/8\rceil\). By
\cite[Theorem 2]{Sondow} the \(k'\)-th Ramanujan
prime is less than \(4k'\log(4k')<n\).
Indeed for \(u=\sqrt n\ge\sqrt{96}\) one has
\((5u/2+4)\log(5u/2+4)<u^2\) at the lower endpoint
and then by logarithmic differentiation.
Thus more than
\[
                       (5/8-1/\sqrt6)\sqrt n-1
\]
primes can be retained, with a weak inequality also
sufficient. This exceeds one, hence gives at least
two primes. For \(\nu\ge3\) it exceeds \(\nu-2\)
by \(n\ge105\cdot3^{\nu-3}\), starting at \(\nu=3\)
and increasing faster than the required bound.
\end{proof}

\begin{lemma}\label{U:lem:sylowUnitaryArithmetic}
Under the assumptions of Lemma~\ref{U:lem:sylowUnitaryPrimes},
including the prime alternative there, the other
hypotheses of Theorem~\ref{U:thm:sylowUnitaryTransfer}
hold with \(K=\lceil rj/(2j-1)\rceil\).
\end{lemma}
\begin{proof}
As in the proof of \Aref{Lemma 23.1}, the
choice gives \(2K-\lceil K/j\rceil\ge r\).
Also \(2\le j\le K<r\) and \(2K\ge r+j-2\) since
\(r/(2j-1)\ge j-2\), using the same lower bound for
\(r\) when \(\nu\ge3\).

\medskip\noindent\textit{Primitive part.}
Write \(g=\varphi(r)\) and \(e=\Phi_r(-q)/R\).
Again \(e=1\) or \(e=P\), the largest prime in \(r\),
in which case \(r=P^a\operatorname{ord}_P(-q)\).
The lifting argument uses the base \(-q\). We have
\begin{equation}\label{U:eq:sylowUnitaryPhi}
        \Phi_r(-q)>q^g/(1+q^{-1}),
      \qquad \mu(r)=1\ \Longrightarrow\ \Phi_r(-q)>q^g .
\end{equation}
In the M\"obius product all factors after removing
\(q^g\) are \(1+q^{-d'}\) for odd \(d'\), or their
reciprocals. The product for all odd \(d'>D\) with
\(D\ge1\) odd is at most
\(\exp(q^{-D}/(q^2-1))<1+q^{-D}\).
This proves both bounds if \(1+q^{-1}\) is absent
from the denominator. If it is present then the
factor at the smallest prime \(D\) dividing \(r\)
is in the numerator and dominates all other
denominator factors, as required.

For composite \(r\) and \(q\ge3\), use
\(g\ge2\sqrt r,\ e\le r/3\) as in
\Aref{(23.1)} to obtain \(R>(r+1)^2\).
For \(r=q+1\) prime this follows from
\(R=(q^r+1)/r^2\). Suppose \(q=2\).
For prime powers \(r\ge25\) use
\(g\ge2r/3,\ e\le\sqrt r\) in \eqref{U:eq:sylowUnitaryPhi}.
The only smaller odd composite prime power is \(3^2\).
Here \(n\ge10\) forces \(\epsilon=1,\ H=1\) and
\(R=(2^6-2^3+1)/3>3n/2\).
For \(\nu=2\) we have \(g\ge8r/15\).
If \(r\) is squarefree and \(e=1\) then
\(R>2^{8r/15}\ge(r+1)^2\) for \(r\ge15\).
Otherwise \(r\ge33\). Indeed if \(e>1\) then
\(P\ge7\) since an odd prime divides \(P-1\),
and \(-2\) has even order modulo seven. In the
nonsquarefree case \(r\ge45\). Thus
\(R>2\cdot2^{8r/15}/r>(r+1)^2\).
For \(\nu\ge3\), use
\(2\cdot2^{2\sqrt r}/r>(r+1)^2\) for \(r\ge105\).
All comparisons persist beyond the stated lower
endpoints by logarithmic differentiation.

\medskip\noindent\textit{The moment estimate.}
Put \(a=n-1\). By \eqref{U:eq:sylowUnitaryPhi} and the
transvection formula,
\[
       D_n/R<e q^{2a-g}(1+q^{-a}),\qquad
              d=q^{r(r-1+2\epsilon)}L .
\]
We have \((1+q^{-a})^K<16/15\) since
\(K/2^a\le(r-1)/2^{r-1}\le1/32\).
If \(\epsilon=0\) then
\(L>(1+1/q)(1-1/(q^2-1))\ge1\), by retaining
the first factor and all even factors. For \(\epsilon=1\)
we have \(q^{2(r-K)}L>1\). Thus it suffices that
\begin{equation}\label{U:eq:sylowUnitaryCut}
        (q^b/e)^K>\tfrac{16}{15}(r+1/2),\qquad
                 b=g-\frac{(2K-r)(r-1)}K .
\end{equation}
In general \(b\ge g-(r-1)/j-4\), by
\(K<rj/(2j-1)+1\) and \(K\ge r/2\).
More explicitly, the excess of \(2-r/K\) over \(1/j\)
is \(((2j-1)K-rj)/(jK)\).
For \(j=2\) this costs less than \(3/2\) in \(b\),
and costs nothing when \(3\mid r\).

If \(r\) is a power of three then \(b=r/6+1/2\)
and \(e\le3\). For \(q\ge3\) the base is at least
three. At \(q=2,\ r\ge27\) it exceeds three.
For \(q=2,\ r=9\) the base is at least \(4/3\) and
\(\epsilon=1\), so retain \(2^{2(r-K)}L>(2/3)2^6\)
on the left of \eqref{U:eq:sylowUnitaryCut}.
For any other composite prime power \(r\ge25\) use
\(g\ge4r/5,\ e\le\sqrt r\), so
\(q^b/e>2^{3r/10-1}/\sqrt r>3\).
For the prime alternative \(r=q+1\ge17\),
\(g=r-1,\ e=r\), again giving a base greater than three.
In these comparisons \(K\ge2r/3\).

For \(\nu=2,\ 3\nmid r\), we have \(r\ge35\),
\(g\ge24r/35,\ e\le r/5\), so
\(q^b/e>5\cdot2^{13r/70-1}/r>3\).
For \(\nu=2,\ 3\mid r\), we have \(b\ge r/30+1/2\)
and \(K=2r/3\). Thus \(e=1\) suffices at \(r\ge15\).
If \(e=P>1\), then \(\ord_P(-q)\) is a positive
power of three greater than one. In particular \(P\ge7\),
\(r\ge21\), \(g\ge4r/7\), \(b\ge r/14+1/2\).
For \(q\ge3\) this gives
\[
       q^b/e\ \ge\ 3\cdot3^{r/14+1/2}/r
            \ \ge\ 9/7,\qquad
       (9/7)^{2r/3}>\tfrac{16}{15}(r+1/2)
                     \quad(r\ge21).
\]
For \(q=2\) the order cannot be three since
\((-2)^3-1=-9\). Thus \(9\mid P-1,\ P\ge19\)
and \(r\ge171\), giving \(3\cdot2^{r/14+1/2}/r>3\).

For \(\nu\ge3\), the \(i\)-th smallest prime dividing
\(r\) is at least \(i+2\). Hence \(g\ge2r/(\nu+2)\)
and \(b\ge r/(5\nu)-2\). For \(\nu=3\) the rounding
cost is less than \(4(r-1)/(3K)<20/9\), so use also
the \(1/3\) saved in \((r-1)/3\). For \(\nu\ge4\)
the margin
\[
 r\left(\frac2{\nu+2}-\frac1\nu-\frac1{5\nu}\right)
     =\frac{4r(\nu-3)}{5\nu(\nu+2)}>2
\]
absorbs the extra cost by \(r\ge105\cdot3^{\nu-3}\).
Since \(e\le r/15\),
\[
              q^b/e\ \ge\ \frac{15}{r}2^{r/(5\nu)-2}>4 .
\]
Indeed start at \(r=105,\ \nu=3\), increase \(r\)
with \(\nu\) fixed, and note that replacing
\((r,\nu)\) by \((3r,\nu+1)\) more than compensates
for tripling the denominator. Now \(K>r/2\) suffices.
All exponential comparisons above increase relative
to the stated polynomial bounds beyond the given lower
endpoints, by logarithmic differentiation.
\end{proof}

\begin{theorem}\label{U:thm:sylowUnitaryRange}
Tensor recognition holds for \(\PSU_n(q)\) when \(n\ge10\)
and also when \(n\ge9,\ q\ge3\).
\end{theorem}
\begin{proof}
Choose the odd \(r\) among \(n,n-1\). If \(r\) is prime,
use \cref{U:thm:sylowUnitaryPrime} unless \(n=r=q+1\).
In that situation and for composite \(r\) apply
\cref{U:thm:sylowUnitaryTransfer} using
\cref{U:lem:sylowUnitaryPrimes,U:lem:sylowUnitaryArithmetic}.
\end{proof}
\section{The three-cycle}\label{U:sec:sylowUnitaryThree}

\begin{theorem}\label{U:thm:sylowUnitaryThree}
Tensor recognition holds for \(G=\PSU_n(q)\) when
\(n=3,4\) and \(q\ge3\).
\end{theorem}
\begin{proof}
Take \(s=3,\ l=n-3\) in \cref{U:sec:sylowUnitaryData}, so
\[
 T_3=q^2-q+1=hR,\qquad h=\gcd(3,q+1),\qquad
                         D_n=hR(C_0-1).
\]
Each prime in \(R\) is one modulo six. In particular
\(R\ge7\) since \(h=3\) requires \(q\ge5\).
The torus is cyclic. In the column shape of
\eqref{S:eq:shape} write \(N'\) for the sum of the \(k_\ell\).
It is even and at least two. There is no shift after
a possible interchange when \(N'=2\). Indeed the squared
norm \(3-N'b^2-2b\) of the constants includes the unit.
For \(N'\ge4\) a nonzero shift would require \(N'=4\),
\(b=-1\) and no constant term besides the unit, impossible
by the degree equation. Thus the constant positions are
the unit and two others, all coefficients signs, and
there is one varying entry per column. The two nonunit
constant degrees divide \(d\) by the divisibility argument
in the proof of \cref{S:prop:lift}, which for cyclic
\(T\) precedes the use of the condition at \(p\).

\stage{A lower bound}
By \Aref{Corollary 13.4} every nonunit position has degree
at least \(U=R(d/6)^{1/3}\). Here \(6\le d\) and
\(U\le d\) follow from \(R<q^2,\ d\ge (7/8)q^6\).
We claim
\[
 B/U<3\quad(l=0\text{ or }h=1),\qquad
                 B/U<13/2\quad(l=1,\ h=3).
\]
Indeed \((B/U)^3=6 B^2/(R^3 Q_0)\).
For \(l=0\), \(B=(q+1)(q^2-1)<(4/3)q^3,\ Q_0=q^3\).
Use \(T_3/q^2\ge7/9,\ h/q\le3/5\).
For \(l=1\), \(B=(q^2-1)(q^4-1)<q^6=Q_0\).
Use again \(T_3/q^2\ge7/9\) if \(h=1\), and
\(T_3/q^2\ge21/25\) when \(h=3\), since then \(q\ge5\).
In the last case \(6(25/7)^3<(13/2)^3\).

A constant nonunit degree prime to \(p\) must divide \(B\)
and have \(B/d_i\equiv\pm3\bmod R\) since
\(\eta B\equiv3\bmod R\). This excludes it in the first
range. For \(l=1,h=3,\ q\ge8\) the conclusion follows from
\cref{U:lem:dual}, since \(R>16\). It remains to check
\(l=1,\ h=3,\ q=5\). Here \(R=7,\ \eta=1\).
A nonunit constant signed weight of degree prime to five
is \(B/3\) or \(-B/4\), by the second bound and its
residue one modulo seven. They are respectively two
and one modulo five, since \(B\equiv1\bmod5\).
If the varying degree were divisible by five, the degree
sum including the unit would force both weights to be
\(B/3\). The varying degree would equal \(1+2B/3\).
It is prime to \(B\) since \(9\mid B=24\cdot624\).
It divides \(d\) by the same cyclic divisibility argument,
so is a power of five, impossible in a simple center.
In every case the varying degree is therefore prime to
\(p\), using the signed degree sum when both constants
are divisible by \(p\). Thus \eqref{U:eq:lift} holds by
\cref{S:prop:lift} and \cref{U:lem:sylowUnitaryOrd}.

\stage{The square}
The transvection \(X=X_u\) has degree \(D_n<d\).
Take a column \(Z\) of additive prime-order charge
as in \eqref{U:eq:bound}. We show that \(X^2\) misses
its nonzero spectrum. For \(l=1\) we have
\[
   \frac{7 D_n^2}{2R^2 d}<\frac{7 h^2}{2q^4 L}<1,\qquad
                 L=(1-q^{-2})(1-q^{-4})>7/8 .
\]
For \(l=0\) the left side is exactly
\((7/2)h^2(q-1)/q^3\). This is less than one for
\(h=1\) and for \(h=3,\ q\ge6\).
At \(h=3,\ q=5\) it equals \(126/125\).
On a nondegenerate plane use \(\SU_2(q)\simeq\SL_2(q)\).
For \(t\in\FF_q^\times\) of order four, opposite elementary
transvections with parameters \(1,t+t^{-1}-2\) have product
of eigenvalues \(t,t^{-1}\). Extend by the identity to get
\(g'\). Its centralizer in the quotient has order
\((q^2-1)/H\) by the paired eigenlines and the fixed line.
A nontrivial scalar cannot permute the spectrum, since
its order would divide both three and four.
Thus \(X_{g'}\subset X^2\) by \Aref{Proposition 22.1}, and
\[
        \lambda_{X_{g'}}(Z)=0,\qquad
          d_{X_{g'}}/d=T_3/(q^2-1)=7/8 .
\]
The first equality uses the ordinary induction difference,
since the class has order prime to \(R\).
Subtracting this contribution in \eqref{U:eq:bound} gives
\(126/125-1/16<1\). This proves the desired vanishing.
\stage{Two coordinates}
Use the coordinates \(y_i\) and weights \(W_i\) of
Lemma~\ref{U:lem:sylowUnitaryPrime}. As there, integrality
and \eqref{U:eq:sylowUnitaryInt} follow from the column
congruence and spectral support. The first three moments
vanish by the preceding argument. Both nonunit constants
satisfy \(|y_i|\le(4/9)hC_0\). Indeed for \(l=1\)
use \(1/q+3/q^3\) as in \eqref{U:eq:sylowUnitaryScale}.
For \(l=0\), a nontrivial restriction has
\(|S_\rho|\le q\), since the row lengths are at most
two with total at most three. Thus use \(q/T_3\le3/7\).
In particular the unit coordinate is unique.

Put \(Z_i=y_i/h\) for the two nonunit constants.
The Vandermonde argument and \eqref{U:eq:sylowUnitaryProd}
in Lemma~\ref{U:lem:sylowUnitarySigns} give
\[
   N_0=\frac{C_0(C_0-Z_1)(C_0-Z_2)}{d}
     =\frac{\eta C_0 Z_1 Z_2}{Q_0}>0 .
\]
As in that proof \(hN_0\) is an integer and
\(N_0\equiv1\bmod R\). The denominator argument uses
\(3\mid B\) when \(h=3\), and Newton's identities
only require the primes of \(R\) to exceed three.
Here \(L>7/8\) in both cases, so
\[
       N_0<(8/7)(13/9)^2<1+R/h .
\]
Consequently \(N_0=1\). The product and sum determine
\(\{Z_1,Z_2\}=\{x^{c-j}:j\in J\}\), since these two
powers satisfy both products by
\eqref{U:eq:sylowUnitaryData}. In particular the coordinate
other than \(1\) is \(-q\) for \(l=0\) and \(q^2\)
for \(l=1\). Eliminating the coordinate \(1\) from
the first two positive moments gives the absolute degree
at that other coordinate \(z\) as
\[
 \frac{C_0(C_0-1)}{|z(z-1)|}
       =\begin{cases}
           q(q-1)&l=0,\\
           q^2(q^2+1)&l=1 .
         \end{cases}
\]
The ratios of \(B\) to these degrees are respectively
\((q+1)^2/q\) and \((q^2-1)^2/q^2\), greater than
three for \(l=0\) and greater than \(13/2\) for \(l=1\).
This contradicts the corresponding lower bound.
\end{proof}
\section{Two small dimensions over the two-element field}

\begin{lemma}\label{U:lem:four}
Tensor recognition holds for \(\PSU_4(2)\).
\end{lemma}
\begin{proof}
The group has order \(2^6\cdot3^4\cdot5\).
A full cycle gives the self-centralizing torus of order
\((2^4-1)/(2+1)=5\) in the special group, since \(-2\)
has order four modulo five. Its normalizer acts by all
four powers, using the determinant correction on the torus.
By \cref{S:thm:transitive} there is a column of degree zero
containing the unit once, with all degrees prime to five.
Simple degrees in the center divide \(|G|\) by modular
integrality as in \Aref{\S3}. Every nonunit term would
have degree divisible by both two and three, by simplicity.
This contradicts the degree sum.
\end{proof}

\begin{lemma}\label{U:lem:six}
Tensor recognition holds for \(\PSU_6(2)\).
\end{lemma}
\begin{proof}
Use \(s=5,\ l=1\), so \(R=11,\ h=1\), \(a=64\)
and \(D_n=R(a-1)\). The torus is cyclic of order \(R\).
Here \eqref{U:eq:sylowUnitarySize} has not been assumed.
The moment bound \eqref{U:eq:bound} through order four
holds just as in \cref{U:thm:sylowUnitaryPrime}, before
the varying lift is identified. For the constant rows
and the combined varying row of \cref{S:prop:moments} use
\[
       t_i=(D_n-\lambda_i(X))/R,\qquad
       d=a^5(1-2^{-2})(1+2^{-3})(1-2^{-4})(1-2^{-6}).
\]
The \(t_i\) are integers by that proposition.
We show \(36<t_i<3a/2\) off the unit.

In the notation of \cref{U:lem:sylowUnitaryContent}, every
nontrivial ordinary irreducible of the quotient satisfies
\(-7\le S_\rho<12\). If every row has length at most four,
the convexity bound there gives
\(|S_\rho|\le\tau_4+2=7\), by moving boxes up to length
four and leaving at most two singletons or one row of length
two. A row of length five contributes \(11\).
Equality with \(12\) would require a singleton on a different
linear datum. The two linear parameters \(\alpha,\gamma\)
on the scalar group of order three satisfy \(\alpha^5\gamma=1\)
by trivial scalar action, forcing equality. Here the whole
scalar group lies in the special group. A row of length
six is excluded. Since no other row of the column contains
the trivial constituent, the interval follows by averaging
\[
       t_i=a-\frac{a}{2R}(1-\overline S_i)
\]
where the bar denotes a mean with degree weights.
In particular \(t_0=0\) is unique.

Apply \cref{S:lem:endpoint} to \(t_i\). The degree divisibility
of the fifth moment follows from \eqref{U:eq:moment} and
\((R,d)=1\). Thus we have six distinct coordinates and
the column is given by signs, with a single varying entry.
As in the Newton argument of \cref{P:thm:residues},
using \(d\equiv5\bmod R\) and \(t_0=0\), we have
\[
     N_0=\frac1d\prod_{i\ne0}t_i\in\ZZ_{>0},\qquad
     N_0\equiv t_*^5,\quad
     (t_i-t_*)^5\equiv(-t_*)^5\quad(i\in I)\pmod R.
\]
The interval gives \(N_0<(3a/2)^5/d<10\).
Fifth powers modulo eleven are \(0,\pm1\). Hence \(N_0=1\).

For \(d_i\) odd, the identity
\(d_i t_i=(a-1)(d_i-\chi_i(u))\)
gives \(a/2\mid t_i\) by \eqref{U:eq:sylowUnitaryDiff}.
Indeed in a restriction from the full group the constituents
have equal transvection values, and the splitting number
divides the odd integer \(q+1\). If a nonunit constant
degree is odd, its coordinate is therefore \(a\).
Then \(w=a/t_*\) and \(1-w\) are nonzero squares modulo
eleven. Thus \(w=3\) or \(9\). For completeness, with
\(z=w(1-w)\) we have
\(2=w^5+(1-w)^5=1-5z+5z^2\), giving
\((z-5)(z+4)=0\). The second option has nonsquare
discriminant \(6=-5\) modulo eleven, leaving the stated roots.

The odd part of \(\prod_{i\ne0}t_i=d\) is \(3^6\cdot5\cdot7\).
Among the other four coordinates off the unit at least two
therefore have odd part a power of three. Odd part one is
impossible by distinctness. Odd parts \(3,9\) would give
\(t_i/a=3/4,9/8\) respectively by the open interval.
In both instances \(1-t_i/t_*\) is a nonsquare, namely
\(-4\) or \(-3\) in the first case and \(-1\) or \(-5\)
in the second. Yet it must be zero or a fifth root of unity.
Hence those two odd parts are both at least \(27\) and
their product divides \(3^6\). Both must equal \(27\),
which allows just one multiple by a power of two in the
interval. This contradiction proves that every nonunit
constant degree is even. Thus \eqref{U:eq:lift} holds.
The proof of \cref{U:thm:sylowUnitaryPrime} now applies
from the moment bound onward.
\end{proof}
\section{The even cycle with an extra line}
\label{U:sec:sylowUnitaryEnd}

The remaining two groups have a common cycle description.
We use the two-prime argument of \cref{P:sec:companion} so that the
auxiliary order can be smaller than the square of the dimension.

\begin{lemma}\label{U:lem:sylowUnitaryEvenEnd}
Let \(r\) be a power of two at least four, \(n=r+1\),
and let \(q\) be a prime power with \(q^r=2^8\).
Then there is tensor recognition for \(\PSU_n(q)\).
\end{lemma}
\begin{proof}
Here \(r\mid8,\ q=2^{8/r}\) and \(q+1\mid n\).
Use the torus \(T\) with an \(r\)-cycle and a line.
Put
\[
  x=-q,\quad C=q^n,\quad
  R=q^{r/2}+1=17,\quad m=\frac{q^{r/2}-1}{q+1}
      =1+\frac r2,\quad t=|T|=\frac{q^r-1}{q+1}=Rm .
\]
Thus \(m\) is an odd prime. The orders of \(x\) modulo
\(R,m\) are \(r,r/2\), respectively. For the second use
\(x^{r/4}\equiv-1\bmod m\). The eigenvalues of a nontrivial
\(R\)-element on the long block form one orbit of length
\(r\) under \(x\)-th powering. As in the torus calculation
of \cref{U:lem:sylowUnitaryPlane}, its common centralizer is
\(T\), cyclic with normalizer action generated by \(x\).
This action is transitive on the complement of order \(m\)
off the identity. We have
\[
 \begin{gathered}
    J=\{2,\ldots,r-1,r+1\},\qquad
    Q=|G|_2=C^{r/2},\quad B=\prod_{j\in J}|x^j-1|,\\
    d=[G:T]=Q B=C^r L,\qquad
                     L=\prod_{j\in J}(1-x^{-j}).
 \end{gathered}
\]
Only index \(r/2\) contributes at \(m\) to \(B\), and
its factor is \(15\). Thus \((d)_m=m\). Moreover
\begin{equation}\label{U:eq:sylowUnitaryLastL}
                 1-\frac1{q^2-1}<L<1 .
\end{equation}
For the lower bound retain just the even factors. For
the upper bound use index two and the odd indices, with
\(\sum_{j\ge3,\ j\ {\rm odd}}q^{-j}=1/(q(q^2-1))<q^{-2}\).

\stage{The ordinary characters}
For a nontrivial charge of order \(R\) the ordinary
difference has the form \(R^0-\varrho_\alpha\), where
\(R^0=P_r(1)\star h_1\), and
\(\varrho_\alpha=P_r(\xi^\alpha)\star h_1\) is an
irreducible of degree \(B\), distinct for distinct
charge orbits. The proof of \cref{U:lem:sylowUnitaryOrd}
works also here. The Hall product uses the orbit of
length \(r\) under \(x\)-th powering, with no need
for irreducibility over \(\FF_{q^2}\). A nontrivial
determinant twist cannot preserve or relate these data,
and the long orbit distributes only into the cycle input.
Its degree sign is positive since \(\sum_{j\in J}j=r(r+1)/2\)
is even. The only linear datum of the varying character
is the singleton, giving scalar \(x^{n-1}-T_n=t\).
The full column partition occurs with a sign in \(R^0\).
Even before the varying lift is known, a varying degree
is at least \(B\). Indeed subtract the ordinary pairings
of two columns at a varying row where their coefficients
differ by one. Its image must contain one of the two
varying irreducibles.

\stage{First occurrence}
Let \(X\) be the canonical transvection label,
\(D_n=d_X=(C+1)t<d\), and \(k=(R-1)/r\).
By \eqref{P:eq:Cvals} at \(x=0\), the nonzero spectral
support of the column is precisely \(E\) of Part II, since
\(R\) is prime. In \eqref{U:eq:bound} use the exact factor \(R/k\).
Every power through \(r-2\) misses \(E\), since
\[
 \frac Rk\frac{(D_n/R)^{r-2}}d
   =\frac Rk\frac{m^{r-2}(1+1/C)^{r-2}}{C^2 L}
   <1
\]
by \((17/2)5^6(1+1/512)^6<(2/3)512^2\).
Here \(r-2\ge r/2\) and the eigenvalues are rational
integers by rationality of the class.
By \cref{P:thm:companion} a first occurrence at \(r-1\)
would require
\[
       1\le\frac Rk\frac{(D_n/R)^{r-1}}{d m^{r-2}}
                =\frac Rk\frac{m(1+1/C)^{r-1}}{C L}<1 .
\]
Hence \(X^j\) misses \(E\) for \(1\le j<r\).

\stage{The two-prime product}
Use the integers \(g_i=(D_n-\lambda_i(X))/t\)
on the constant positions \(I\) and the varying one
\(*\). These are positive off the unit by simplicity.
By \cref{P:thm:companion,P:thm:residues} all column coefficients
on the support are signs, there are \(r\) constant
positions and one varying position, and
\[
    N_0=d^{-1}\prod_{i\ne0}g_i\in\ZZ_{>0},\qquad
    N_0\equiv g_*^r\bmod17,\qquad
                 \sum_{i\in I}g_i\le r g_* .
\]
The last inequality is positivity of the transition
multiplicity between two distinct nontrivial orbits
at the prime \(17\). By the arithmetic-geometric mean
inequality on the \(r-1\) nonunit constants we get
\begin{equation}\label{U:eq:sylowUnitaryLastR}
  0<N_0\le\left(\frac r{r-1}\right)^{r-1}
              \frac{(g_*/C)^r}{L}.
\end{equation}
For any nonunit position, by
Lemma~\ref{U:lem:sylowUnitaryContent},
\[
           \frac{g_i}{C}
                   =1+\frac{1-\overline S_i}{q t},
\]
where \(\overline S_i\) is the mean of \(S_\rho\)
over the ordinary constituents with degree weights.
No nonunit position contains the trivial character,
by the canonical separation in the principal block.
For \(q\ge4\), the bound \(|S_\rho|\le t+1\)
gives \(g_*/C\le1+53/(4\cdot51)<13/10\).
Here \(r=4\), and
\((4/3)^3(13/10)^4(15/14)<8\).
The fourth powers modulo \(17\) are \(0,\pm1,\pm4\), so \(N_0\) is \(1\) or \(4\), prime to \(m=3\).

For \(q=2\) use the degree bound \(d_*\ge B\)
proved above. In the
content formula, unless a linear datum has a row of
length \(n-1\), one has \(S_\rho\ge-24\). Indeed a row
of length \(n-2=7\) contributes positively with at most
two boxes left. With rows of length at most six use
\(\tau_6+\tau_3=24\), by convexity as in
Lemma~\ref{U:lem:sylowUnitaryContent}. A row of length
\(n-1\) and a separate linear singleton with respective
parameters \(\alpha,\gamma\) would require
\(\alpha^{n-1}\gamma=1\) by the triviality of the scalar
action. This would give \(\gamma=\alpha\), since
\(q+1\mid n\). Hence the only possible exception is the
single unipotent character \(\rho_1\) at \((n-1,1)\),
up to determinant twists before restriction. Its
degree is \(q t=170\).

For precision, the multiplicity of \(\rho_1\) in any
forgetful character is at most \(\sqrt{k(G)}\rho_1(1)\),
where \(k(G)\) counts conjugacy classes. This follows
by squaring and summing the multiplicities over all
central simples. By \eqref{S:eq:can} and unitarity the sum is
\(\sum_{[g]}|\rho_1(g)|^2\). The ordinary unitary parametrization
\cite[Section 2]{TV} gives
\[
                    k(G)\le(q+1)2^{n-1}q^{2n}<2^{28}.
\]
Indeed the full-group classes are specified by rational
canonical data over \(\mathbb F_{q^2}\), subject to the
unitary condition. Bound their number by choosing
the ordered degrees and coefficients of the invariant
factors and allow splitting by the determinant index.
Consequently the exceptional character has weight
at most \(2^{14}\cdot170^2/B<1/32\), since
\(B>(2/3)2^{36}\). Using also
\(|S_\rho|\le t+1\), we obtain
\[
          g_*/C\le 1+\frac{25+87/32}{170}<7/6.
\]
In this case \(r=8\) so \eqref{U:eq:sylowUnitaryLastR}
gives \(N_0<(3/2)\exp(1)(7/6)^8<16\).
An eighth power modulo \(17\) is \(0,1\) or \(-1\),
and therefore \(N_0=1\). This finishes the proof of
\(m\nmid N_0\).

\stage{The dual parameter and the variance}
Since \(m\nmid N_0\), \cref{P:thm:residues} puts every
constant position in the principal block also at \(m\),
with \(\lambda_i(X_h)\equiv |h^G|\bmod Rm\) for every
class. We have \(Rm=255/(q+1)>n^2\).
The root argument of \cref{U:lem:dual} with modulus \(Rm\)
shows that every nonunit constant has even degree. Here one
uses only the canonical tests in the orbit argument.
Consequently \eqref{U:eq:lift} applies and the varying position
has scalar \(t\) as above. Thus \(g_*=C\).
The product bound is now \(N_0\le\exp(1)/L<5\), and
\(N_0\equiv1\bmod17\) since \(C^r\equiv1\bmod17\).
Thus \(N_0=1\).

Set \(y_i=C-g_i=(\lambda_i(X)-t)/t\). In the signed product
formula, obtained by evaluating
\(\prod_{j\ne i}(Y-y_j)\) against the moments of the column
as in \cref{S:lem:endpoint}, we have
\[
        W_i\prod_{j\ne i}(y_i-y_j)=d .
\]
Indeed the moments through \(r-1\) vanish and the product
at the unit is \(dN_0=d\).
At the varying position \(W_*=-B,\ y_*=0\), so
\(\prod_{i\in I} y_i<0\) since \(r\) is even.
At least one nonunit constant is also positive.
Otherwise the \(r-1\) factors \(C-y_i\) on the nonunit
constants are all greater than \(C\), contradicting
\(\prod_{i\ne0}g_i=d=C^rL<C^r\).

Use \cref{S:prop:separation} as in \cref{U:thm:sylowUnitaryPrime}.
A product of fewer than \(r\) transvections fixes a subspace
of codimension less than \(r\), whereas on the support of
the induction difference the long orbit contains no scalar
eigenvalue, even after multiplying by a scalar. The constituent
condition holds through \(r-1\) and
\(2(r-1)-\lceil(r-1)/2\rceil\ge r\).
Both signs have just been proved, so the resulting Steinberg
lift contradicts simplicity.
\end{proof}

\begin{proof}[Proof of the main theorem]
Use \cref{U:thm:sylowUnitaryRange} for \(n\ge10\)
and for \(n=9,\ q\ge3\). For \(n=3,4\) use
\cref{U:thm:sylowUnitaryThree} and \cref{U:lem:four},
since \(\PSU_3(2)\) is not simple.
In dimensions five through eight the odd length among
\(n,n-1\) is prime. Use \cref{U:thm:sylowUnitaryPrime}
and \cref{U:lem:six} except when \(n=q+1\) is an odd
prime in this interval, which gives \(n=5,\ q=4\).
This and \(n=9,\ q=2\) satisfy \(q^{n-1}=2^8\)
with \(n-1\) a power of two. Both are covered by
\cref{U:lem:sylowUnitaryEvenEnd}.
\end{proof}
\clearpage
\phantomsection
\addcontentsline{toc}{section}{Acknowledgments}
\section*{Acknowledgments}
The National Natural Science Foundation of China supported this work
(Grant~12471031).
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\fontsize{10.25}{12.4}\selectfont
\raggedright

\endgroup
\par\medskip
{\small\noindent\textsc{Beijing Institute of Mathematical Sciences and
Applications, Huairou District, Beijing 101408, China}\par
\noindent\emph{Email address:}
\href{mailto:sebastienpalcoux@gmail.com}{\nolinkurl{sebastienpalcoux@gmail.com}}\par}
\end{document}